\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,includefoot,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,decorations.markings,calc}

\definecolor{ink}{RGB}{25,63,92}
\definecolor{crimson}{RGB}{158,34,42}
\definecolor{tealaccent}{RGB}{18,108,102}
\definecolor{softfill}{RGB}{236,243,248}
\definecolor{warnfill}{RGB}{252,240,240}

\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,unicode]{hyperref}
\hypersetup{
  pdftitle={Bounds below 1/π² and 1/π for Lattice Transference and Gaussian Smoothing in High Dimensions},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Strict asymptotic and dimension-explicit lattice transference, covering, smoothing, Hermite, Rankin, and kissing bounds},
  pdfkeywords={geometry of numbers, lattice transference, covering radius, successive minima, kissing number, inhomogeneous Kronecker, Rankin invariants, smoothing parameter, Mellin transform, Poisson summation, Airy function}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{addition}{Theorem}

\theoremstyle{remark}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\Bi}{Bi}
\DeclareMathOperator{\BetaOp}{Beta}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\FT}{\mathscr{F}}
\newcommand{\MT}{\mathcal{M}}

\allowdisplaybreaks[1]
\title{Bounds below $1/\pi^2$ and $1/\pi$ for Lattice Transference\\and Gaussian Smoothing in High Dimensions}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 23, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every full-rank Euclidean lattice $L$ of dimension $n\ge 3\cdot10^9$,
the covering product $\mu(L)\lambda_1(L^*)$ and all complementary products
$\lambda_j(L)\lambda_{n-j+1}(L^*)$ are less than
$n(\pi^{-2}-0.00010504)$. For a point outside $L$ we obtain the same
bound on its distance to $L$ times the length of a dual vector whose
phase is more than $1/3-e^{-n/10^9}/200$ from an integer. The limiting
phase $1/3$ is optimal. We also prove
$\eta_\delta(L)\lambda_1(L^*)<\sqrt n(\pi^{-1}-0.000165)$ for
$\delta\ge e^{-0.0000385 n}$ and give a bound for every positive error.
The proof compares two tilted Poisson integrals on a finite contour,
including the range where one saddle crosses the edge of the strip.
For a related continuous Fourier integral problem we determine the sharp
Airy correction and the limiting distribution of log radius for all
near minimizers.
\end{abstract}

%======================================================================
\section{Introduction and Main Results}\label{sec:intro}
%======================================================================

A large hole in a lattice forces a short vector in the dual lattice.
How short can one take it if it must also detect the position of the
hole? There is a simple restriction on the answer. If $3t\in L$ but
$t\notin L$, every dual phase $\langle w,t\rangle$ lies within $1/3$
of an integer. We approach this obstruction uniformly in $t$ at the
same length scale that bounds all complementary successive minima.

Let $L\subset\R^n$ be a full-rank Euclidean lattice with dual lattice $L^*=\{w\in\R^n:\langle w,L\rangle\subseteq\Z\}$ and covolume $\det L$. Write $\lambda_j(L)$ ($1\le j\le n$) for the successive minima of $L$ with respect to the closed Euclidean unit ball, $\mu(L)=\max_{t\in\R^n}\dist(t,L)$ for its covering radius, and
\[
 \eta_\delta(L)=\inf\Bigl\{s>0:\sum_{0\ne w\in L^*}e^{-\pi s^2|w|^2}\le\delta\Bigr\}\qquad(\delta>0)
\]
for its discrete Gaussian smoothing parameter~\cite{MR07}.

Let $d_k(L)=\min\{\det S:S\subset L,\ \operatorname{rank}(S)=k\}$ denote the minimal covolume of a rank-$k$ sublattice of $L$ measured in its span, let $V_n$ be the volume of the Euclidean unit ball, let $\gamma_n=\sup_L \lambda_1(L)^2/(\det L)^{2/n}$ be the Hermite constant, and let $\gamma_{n,k}=\sup_L d_k(L)^2/(\det L)^{2k/n}$ ($1\le k\le n-1$) be Rankin's $k$-dimensional invariant~\cite{R53}. For a full-rank lattice $L'\subset\R^n$ with shortest vector length $\lambda=\lambda_1(L')$, any translate $z\in\R^n$, and $t\ge 1$, set
\[
 N_{L'}(t)=\#\{v\in L':0<|v|\le t\lambda\},\qquad
 N_{L'+z}^{\mathrm{all}}(t)=\#\{v\in L'+z:|v|\le t\lambda\},
\]
so that the lattice kissing number is $\tau_{\mathrm{lat}}(n)=\sup_{L'}N_{L'}(1)$. Throughout, we use the half-dimension and benchmark constants
\[
 m=\frac{n}{2},\qquad T=\frac{\pi}{2},\qquad p=\frac{1}{T}=\frac{2}{\pi},
\]
and define the combined normalized transference constant
\[
 T_n^{\mathrm{full}}:=\sup_L\frac{1}{n}\max\left\{\mu(L)\lambda_1(L^*),\ \max_{1\le j\le n}\lambda_j(L)\lambda_{n-j+1}(L^*)\right\},
\]
where all suprema over lattices range over full-rank lattices in $\R^n$.

Banaszczyk's theorems~\cite[Thms.~2.1--2.3 and p.~633]{B93} give
the all-rank bounds $n$ for the paired products and $n/2$ for the
covering product, and the asymptotic bound
$(1+O(n^{-1/2}))n/(2\pi)$ for both. His inhomogeneous theorem gives a
dual vector with product at most $n$ and cosine at most $0.1$.
Aggarwal and Stephens-Davidowitz~\cite[Thm.~1.2]{ASD19} lowered the
asymptotic covering coefficient to $0.1275$ by using lattice point
counts. Wu and Peng~\cite[Thm.~1]{WP26} obtained $1/\pi^2$ for
covering and for the pair $\lambda_n(L)\lambda_1(L^*)$, and $1/\pi$
for smoothing at fixed error. Their spanning argument leaves the
intermediate pairs untreated.

The obstruction to adapting the Hermite bound of~\cite{PW26} is
geometric. A translate can avoid a large ball even when it contains
pairs arbitrarily close together. For example, take
$L=h\Z\oplus\Z$ and $t=(0,1/2)$. The distance to $L$ is $1/2$ for
every $h>0$. The same example with $h<1$ has $\lambda_2(L)=1$
and $\lambda_1(L)=h$. We compare the mass on \emph{both} sides of
Poisson summation, uniformly over translates. This yields a strict
improvement already for $n\ge 2\cdot10^7$.

The constants also have a continuous interpretation. The
Cohn--Elkies linear program~\cite{CE03,TenAdv26} singles out the
scale $\sqrt n/\pi$. We determine the cost of that scale for a
different problem, in which the full absolute Fourier integral is
charged. The first Airy zero governs the correction, as in Lewis's
work on exterior sign conditions~\cite{L26}. The correction here also
determines the radial law of asymptotically optimal functions.

\subsection{Main theorems}\label{subsec:theorems}

\begin{theorem}[Transference and smoothing]\label{thm:main}
Choose any row of Table~\ref{tab:main-rows} and set $q=p-\tau$ and $r_*=\sqrt{mq/\pi}$. For every dimension $n\ge n_{\min}$ (even or odd), every full-rank lattice $L\subset\R^n$, and every $\delta\ge e^{-0.0000385 n}$,
\begin{equation}\label{eq:thm1-bounds}
 \boxed{\displaystyle
 T_n^{\mathrm{full}}\le\frac{q}{2\pi}=\frac{1}{\pi^2}-\frac{\tau}{2\pi},
 \qquad
 \sup_L\frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}\le\sqrt{\frac{q}{2\pi}}<\frac{1}{\pi}-\frac{\tau}{4}.}
\end{equation}
Moreover, for every $t\in\R^n\setminus L$ there exists a nonzero dual vector $w\in L^*\setminus\{0\}$ satisfying both
\begin{equation}\label{eq:thm1-phase}
 \dist(\langle w,t\rangle,\Z)>\frac{1}{4}\qquad\text{and}\qquad \dist(t,L)|w|<r_*^2=\frac{nq}{2\pi}.
\end{equation}
In particular, for every $n\ge 2\times 10^7$ we have $T_n^{\mathrm{full}}<\pi^{-2}-1.114\times 10^{-5}$, and for every $n\ge 3\times 10^9$ we have
\[
 T_n^{\mathrm{full}}<\frac{1}{\pi^2}-0.00010504,\qquad
 \sup_L\frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}<\frac{1}{\pi}-0.000165\quad(\delta\ge e^{-0.0000385 n}).
\]
\end{theorem}

\begin{addition}[Phase separation]\label{thm:third}
For each row of Table~\ref{tab:main-rows} put $q=2/\pi-\tau$. For every $n\ge n_{\min}$,
every full-rank $L\subset\R^n$ and every $t\notin L$, there is a
$w\in L^*\setminus\{0\}$ such that
\begin{equation}\label{eq:third}
 \dist(\langle w,t\rangle,\Z)>\frac13-\frac{e^{-n/10^9}}{200},
 \qquad \dist(t,L)|w|<\frac{nq}{2\pi}.
\end{equation}
If $Nt\in L$ for some integer $1\le N\le (200/3)e^{n/10^9}$,
the same witness has phase distance at least $1/3$.
\end{addition}

Indeed, a multiple of $1/N$ strictly below $1/3$ falls short by at
least $1/(3N)$. Together with the example of order three this
identifies the optimal limiting separation.

\begin{table}[ht]
\centering
\caption{Explicit dimension thresholds $n_{\min}=2m_{\min}$ and strict shifts $\tau$ for Theorem~\ref{thm:main} and Corollary~\ref{cor:geometric}, with outward-rounded upper bounds on $T_n^{\mathrm{full}}$ and Hermite $\gamma_n/n$.}\label{tab:main-rows}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n_{\min}$ & $10^6\tau$ & $T_n^{\mathrm{full}}\le q/(2\pi)$ & Saving $\pi^{-2}-q/(2\pi)$ & Hermite $\gamma_n/n\le\bar q/(2\pi)$ \\
\midrule
$20{,}000{,}000$ & $70$ & $0.1013100428$ & $>1.114\times 10^{-5}$ & $0.1013022423$ \\
$26{,}000{,}000$ & $140$ & $0.1012989020$ & $>2.228\times 10^{-5}$ & $0.1012911024$ \\
$40{,}000{,}000$ & $300$ & $0.1012734372$ & $>4.774\times 10^{-5}$ & $0.1012656395$ \\
$100{,}000{,}000$ & $470$ & $0.1012463809$ & $>7.480\times 10^{-5}$ & $0.1012385852$ \\
$300{,}000{,}000$ & $570$ & $0.1012304654$ & $>9.071\times 10^{-5}$ & $0.1012226710$ \\
$1{,}000{,}000{,}000$ & $630$ & $0.1012209161$ & $>1.002\times 10^{-4}$ & $0.1012131224$ \\
$3{,}000{,}000{,}000$ & $660$ & $0.1012161414$ & $>1.0504\times 10^{-4}$ & $0.1012083481$ \\
\bottomrule
\end{tabular}
\end{table}

The Gaussian estimate proved in Section~\ref{sec:comparison} yields an exponential margin $e^{-0.000077 m}$ beyond the cutoff $r_*$, which gives bounds on the Hermite constant, Rankin invariants for all intermediate dimensions, lattice kissing and translated ball counts, and Gaussian smoothing across every error regime $\delta>0$.

\begin{corollary}[Hermite, all-$k$ Rankin invariants, ball counts, and all-regimes smoothing]\label{cor:geometric}
Choose any row of Table~\ref{tab:main-rows}, set $q=p-\tau$, $s_0=0.000077$, and $\bar q=q e^{-s_0}$. For every $n\ge n_{\min}$:
\begin{enumerate}
\item[(a)] \emph{Hermite constant and ball counts.} Uniformly over all full-rank lattices $L'\subset\R^n$, all $z\in\R^n$, and all $t\ge 1$,
\begin{equation}\label{eq:cor-hermite-counts}
 \boxed{\begin{aligned}
 \frac{\gamma_n}{n}&\le\frac{\bar q}{2\pi}=\frac{q}{2\pi}e^{-0.000077},\\
 \sup_{L',\,t\ge 1}\frac{N_{L'}(t)^{1/n}}{t}&\le\sqrt{e\bar q}=\sqrt{eq}\,e^{-0.0000385},\\
 \sup_{L',\,z,\,t\ge 1}\frac{N_{L'+z}^{\mathrm{all}}(t)^{1/n}}{t}&\le\sqrt{eq}\,e^{-0.000028}.
 \end{aligned}}
\end{equation}
In particular, $\gamma_n/n<\pi^{-2}-1.89\times 10^{-5}$ for $n\ge 2\times 10^7$, and for $n\ge 3\times 10^9$:
\[
 \frac{\gamma_n}{n}<0.1012083481<\frac{1}{\pi^2}-0.0001128,\qquad
 \tau_{\mathrm{lat}}(n)^{1/n}<\sqrt{\frac{2e}{\pi}}-0.00073,
\]
while the translated count base satisfies $N_{L'+z}^{\mathrm{all}}(t)^{1/n}/t<\sqrt{2e/\pi}-0.000718$.

\item[(b)] \emph{All-regimes Gaussian smoothing.} Define $\gamma=\frac{1}{n}\log(1/\delta)$ and $U(v)=e^v$ for $v\le 0$, $U(v)=1+v$ for $v\ge 0$. For every $\delta>0$ and every full-rank lattice $L\subset\R^n$,
\begin{equation}\label{eq:cor-smoothing-curve}
 \boxed{\displaystyle
 \frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}\le\sqrt{\frac{U(\log\bar q+2\gamma)}{2\pi}}.}
\end{equation}
Since $U$ is strictly increasing, \eqref{eq:cor-smoothing-curve} strictly improves the benchmark curve with $p$ in place of $\bar q$ at every $\gamma\in\R$. Using Row~7 ($n\ge 3\times 10^9$): for any sequence $\delta_n>0$ with $\log(1/\delta_n)=o(n)$, $\limsup_{n\to\infty}\sup_L\eta_{\delta_n}(L)\lambda_1(L^*)/\sqrt{n}\le\sqrt{\bar q/(2\pi)}<0.3181325951<\pi^{-1}-0.00017729$; and for every $n\ge 3\times 10^9$ at $\delta=2^{-n}$, the upper bound is $<0.5547446106$ (compared to the classical bound $1$ of~\cite[Lemma~3.2]{MR07}), saving $>0.00015981$ over the benchmark $p$-curve.

\item[(c)] \emph{Minkowski dual product, determinant transference, and all-$k$ Rankin invariants.} For every full-rank lattice $L\subset\R^n$ and every $1\le k\le n$,
\begin{equation}\label{eq:cor-mink-det}
 \max\left\{\Bigl(\prod_{j=1}^n\lambda_j(L)\lambda_j(L^*)\Bigr)^{1/n},\ d_k(L)^{1/k}\lambda_{n-k+1}(L^*)\right\}\le\frac{nq}{2\pi}.
\end{equation}
For every $1\le k\le n-1$ with $n-k+1\ge n_{\min}$,
\begin{equation}\label{eq:cor-rankin-half}
 (d_k(L)d_k(L^*))^{1/k}\le\gamma_{n,k}^{1/k}\le\prod_{j=0}^{k-1}\left(\frac{(n-j)\bar q}{2\pi}\right)^{\frac{n-k}{k(n-j-1)}}\le\frac{n\bar q}{2\pi}.
\end{equation}
Moreover, whenever $n\ge 2n_{\min}-2$ (in particular for every $n\ge 4\times 10^7$ in Row~1 and every $n\ge 6\times 10^9$ in Row~7), setting $k_*=\min(k,n-k)$ gives $n-k_*+1\ge n_{\min}$ simultaneously for \emph{all} $1\le k\le n-1$, and hence by $\gamma_{n,k}=\gamma_{n,n-k}$:
\begin{equation}\label{eq:cor-rankin-allk}
 \boxed{\displaystyle
 (d_k(L)d_k(L^*))^{1/k}\le\gamma_{n,k}^{1/k}=\gamma_{n,k_*}^{1/k}
 \le\prod_{j=0}^{k_*-1}\left(\frac{(n-j)\bar q}{2\pi}\right)^{\frac{n-k_*}{k(n-j-1)}}
 \le\left(\frac{n\bar q}{2\pi}\right)^{k_*/k}\le\frac{n\bar q}{2\pi}}
\end{equation}
simultaneously for all $1\le k\le n-1$.
\end{enumerate}
\end{corollary}

In low and intermediate dimensions, an exact ceiling $T_n^{\mathrm{full}}\le 1/\pi^2$ cannot hold for all $n\ge 1$: in rank $1$ the complementary product is $1$ and the covering product is $1/2$, while on $\Z^n$ the normalized complementary product $1/n$ exceeds $1/\pi^2$ for $n\le 9$ and the covering product $1/(2\sqrt{n})$ exceeds $1/\pi^2$ for $n\le 24$. The next results provide explicit upper bounds in every finite dimension $n\ge 1$, analyze one-sided sublattice gaps and the continuous Fourier-integral barrier, and sharpen the intermediate range $16\,000\le n<2\times 10^7$ to order $n^{-2/3}$.

\begin{theorem}[Bounds in all ranks and a Mellin formula from $n\ge 500$]\label{thm:allrank}
For every integer $n\ge 1$,
\begin{equation}\label{eq:allrank-uniform}
 T_n^{\mathrm{full}}\le\frac{1}{\pi^2}+\left(1-\frac{1}{\pi^2}\right)n^{-1/3},
 \qquad\text{and}\qquad
 T_n^{\mathrm{full}}\le\frac{1}{\pi^2}\exp\bigl(5.05\,n^{-1/3}\bigr).
\end{equation}
More sharply, for every $n\ge 500$, set $\zeta=(16384/n)^{1/3}$, $k_0=16$, $c=k_0/m=\zeta^3/512$, $b_{\mathrm M}=\zeta/40$, $h_{\mathrm M}=1+b_{\mathrm M}$, $r_{\mathrm M}=\zeta/16$, and $A_{\mathrm M}=1+2b_{\mathrm M}+c+r_{\mathrm M}$. Define the symmetric potential $C_{A_{\mathrm M}}(z)$ by
\[
 C_{A_{\mathrm M}}''(z)=-\frac{1}{2}\int_0^\infty\frac{e^{-(A_{\mathrm M}+z)v}+e^{-(A_{\mathrm M}+1-z)v}}{1+e^{-v}}\dd v,\qquad
 C_{A_{\mathrm M}}(1/2)=C_{A_{\mathrm M}}'(1/2)=0,
\]
and set $J_*(\zeta)=\frac{1}{2}\log(h_{\mathrm M}+c)+C_{A_{\mathrm M}}'(h_{\mathrm M})-C_1'(1)$ and $S(L_{\mathrm{tail}})=\frac{\sqrt{n}}{\pi}\exp\bigl(J_*(\zeta)+\frac{L_{\mathrm{tail}}}{n b_{\mathrm M}}\bigr)$ with $\frac{1}{n b_{\mathrm M}}=\frac{5\zeta^2}{2048}$. Then for every $n\ge 500$,
\begin{equation}\label{eq:mellin-explicit}
 \boxed{\displaystyle
 \frac{\mu(L)\lambda_1(L^*)}{n}\le\frac{S(12/5)^2}{n},\qquad
 T_n^{\mathrm{full}}\le\frac{(S(4)+1/6)^2}{n}.}
\end{equation}
In particular, $T_n^{\mathrm{full}}<0.109$ throughout $n\ge 16\,384$.
\end{theorem}

To understand the one-sided mechanism behind sublattice gaps and the barrier for positive continuous Fourier test functions, we establish two structural theorems. Here $D:=m^{1/3}$ denotes the cubic turning scale in Sections~\ref{sec:airy}--\ref{sec:asymmetric}.

\begin{theorem}[Relative high-energy decay outside a sublattice]\label{thm:relative}
Let $\Lambda\subset\R^n$ have full rank and let $H\subset\Lambda$ be a sublattice of rank $0\le k<n$, and set $z=1-k/n$. Suppose
\begin{equation}\label{eq:rel-hyp}
 m\ge 2\times 10^8,\qquad m z^3\ge 2\times 10^7\log m,\qquad
 X(v):=\frac{\pi|v|^2}{m}\ge q_{\mathrm{rel}}:=p-0.0001 z^2\quad(v\in\Lambda\setminus H).
\end{equation}
Let $\mathcal F_n$ be the positive self-reciprocal $n^{-2/3}$-scale kernel of Section~\ref{sec:airy} and $U=\sum_{v\in\Lambda}\mathcal F_n(v)$. Then
\begin{equation}\label{eq:rel-conc}
 \boxed{\displaystyle
 M:=\sup_{t>0}t^m\sum_{\substack{v\in\Lambda\\ X(v)\ge q_{\mathrm{rel}}}}e^{-\pi t|v|^2}
 \le U\,e^{-1.5\times 10^{-7}m z^3},\qquad
 \sum_{\substack{v\in\Lambda\\ X(v)\ge q_{\mathrm{rel}}}}\mathcal F_n(v)\le\frac{0.01}{m}U.}
\end{equation}
\end{theorem}

\begin{theorem}[Sharp Airy correction for the absolute Fourier integral criterion]\label{thm:airy}
For nonzero $P\in L^1(\R^n)$ with $P\ge 0$, finite second moment, and $\widehat P\in L^1(\R^n)$, set
\[
 C_P=\frac{\int_{\R^n}|\widehat P|}{\int_{\R^n}P},\qquad
 R_P^2=\frac{\int_{\R^n}|x|^2 P(x)\dd x}{\int_{\R^n}P},\qquad
 \mathcal D_n=\inf_P\log\left(\frac{\pi R_P C_P^{1/n}}{\sqrt{n}}\right).
\]
With $D=m^{1/3}$, $\chi=\pi^2/36$, $\beta=(12\chi)^{1/3}=(\pi^2/3)^{1/3}$, and $a_1=-2.3381074104\ldots$ the first negative zero of the Airy function $\Ai$,
\begin{equation}\label{eq:airy-limit}
 \boxed{\displaystyle
 \lim_{n\to\infty}\frac{n}{D}\mathcal D_n=-\beta a_1=3.47742112897\ldots .}
\end{equation}
The same limit holds when the infimum is restricted to positive, strictly radially decreasing Schwartz functions with $\widehat P=P$; in particular, asymmetry cannot improve the first-order $O(n^{-2/3})$ correction for this continuous functional.
\end{theorem}

The correction also determines the radial distribution, even if the
functions themselves have no rotational symmetry. In the next
statement $P_n$ may vary arbitrarily within the class of
Theorem~\ref{thm:airy}.

\begin{addition}[Logarithmic radii of near minimizers]\label{thm:law}
Suppose that
\[
 \frac nD\log\left(\frac{\pi R_{P_n} C_{P_n}^{1/n}}{\sqrt n}\right)
 \longrightarrow y_1:=-\beta a_1 .
\]
Sample $X_n$ with density $P_n/\int P_n$ and let $p_n$ be the density of
\[
 Y_n=\frac{n\log(\pi |X_n|/\sqrt n)+\log C_{P_n}}{D}.
\]
Then
\begin{equation}\label{eq:law}
 \int_{\R}(1+|y|)|p_n(y)-p_*(y)|\dd y\longrightarrow0,\qquad
 p_*(y)=\beta\left(\frac{\Ai(-y/\beta)}{y-y_1}\right)^2,
\end{equation}
where the quotient is continued at $y_1$. The mean of $p_*$ is $y_1$.
The linear weight is sharp. Even in the restricted Schwartz class
of Theorem~\ref{thm:airy}, there are near minimizers for which
$\E|Y_n|^s\to\infty$ for every $s>1$.
\end{addition}

In the intermediate range we can avoid paying for the entire Fourier
integral. We use a signed Fourier fixed point $g+\widehat g$ with
$g(0)=0$ and $g>0$ away from the origin. Its lattice sum is positive
even though the function itself is negative beyond a prescribed
radius. The derivative there has the opposite sign.

\begin{theorem}[Asymmetric Fourier pair for intermediate dimensions]\label{thm:asymmetric}
Let $D=m^{1/3}\ge 20$, equivalently $n\ge 16\,000$, and put
\[
 B_1=\log(100 D^2),\qquad
 K_D=6.5+\frac{13.5+B_1}{D}<7.71,\qquad
 R_{\mathrm{asym}}=\frac{\sqrt{n}}{\pi}e^{K_D D/n}.
\]
Then for every full-rank lattice $L\subset\R^n$ and every $\delta>0$,
\begin{equation}\label{eq:asym-bounds}
 \boxed{\begin{aligned}
 T_n^{\mathrm{full}}&\le\frac{R_{\mathrm{asym}}^2}{n}=\frac{1}{\pi^2}\exp\left(\frac{2K_D D}{n}\right),\\
 \sup_L\frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}&\le\frac{1}{\pi}\exp\left(\frac{K_D D}{n}+\frac{\log(\sqrt{m}\,T^8/(8\delta))}{n+16}\right),
 \end{aligned}}
\end{equation}
and uniformly over all full-rank lattices $L'\subset\R^n$, translates $z\in\R^n$, and $t\ge 1$,
\begin{equation}\label{eq:asym-count}
 \frac{N_{L'+z}^{\mathrm{all}}(t)^{1/n}}{t}\le\sqrt{\frac{2e}{\pi}}\exp\left(\frac{K_D D}{n}\right)\bigl(0.21\sqrt{m}\bigr)^{1/n}.
\end{equation}
At $n=16\,384$, the first inequality in \eqref{eq:asym-bounds} yields $T_{16384}^{\mathrm{full}}\le 0.1032583410$ (rounded upward) for covering and all complementary successive-minima pairs simultaneously.
\end{theorem}

\subsection{How the two comparisons interact}\label{subsec:strategy}

Write $X(v)=\pi|v|^2/m$. The proof separates the region $X<q$ from
its complement. On each side $J$ of a dual pair we measure the high
part by a supremum of Gaussian sums and the low part by a positive
saddle weight. The larger of the two quantities is $W_J$. The
following three steps explain why a bound on just the \emph{centered}
low sum on the opposite lattice suffices.
\begin{enumerate}
\item The Gaussian parameter is $Z(w)$, chosen so that reflection
$w\mapsto1-w$ inverts it. At the top and bottom of the contour, a
complex Gaussian square and a second application of Poisson summation
give cancellation uniformly in a shift and a modulation.
\item A short detour keeps the pole of the tilt outside the contour.
The reflected integral remains positive as its saddle passes through
$\Re w=1$. Cauchy's formula then bounds $W_J$ by the centered low
sum on $J^*$ and two errors small enough to absorb in both directions.
\item For paired minima a common perpendicular annihilates both
short-vector spans. For \eqref{eq:third}, a quadratic polynomial in
the cosine has a negative constant coefficient and one further
negative coefficient. Its positive frequency corresponds precisely to
the empty translate. Reversing the comparison requires a separate
estimate for vectors whose doubles are still short.
\end{enumerate}

\subsection{Notation and organization}\label{subsec:org}

Our Fourier transform is
$\widehat f(\xi)=\int_{\R^n}f(x)e^{-2\pi i\langle x,\xi\rangle}\dd x$.
For functions of one real variable in Sections~\ref{sec:airy}
and~\ref{sec:asymmetric} we write $\FT g(t)=\int_\R g(u)e^{itu}\dd u$.
Sections~\ref{sec:profile}--\ref{sec:comparison} give the direct proof
of Theorems~\ref{thm:main} and~\ref{thm:third} and
Corollary~\ref{cor:geometric}. The remaining proofs use radial
kernels. Section~\ref{sec:mellin} gives the all-rank bounds and
recovers the same profile $B(x)$ by Mellin inversion.
Section~\ref{sec:airy} proves Theorems~\ref{thm:airy}
and~\ref{thm:law} and constructs the positive kernel $\mathcal F_n$
used in Section~\ref{sec:relative}. Section~\ref{sec:asymmetric}
uses a signed pair to sharpen the finite-dimensional estimates.
Section~\ref{sec:numerics} gives numerical comparisons, historical
context and the scope of verification.

%======================================================================
\section{The Common Profile and Two-Sided Tilted Integrals}\label{sec:profile}
%======================================================================

\subsection{The profile \texorpdfstring{$B(x)$}{B(x)} and vertical descent in the strip}\label{subsec:profile-strip}

We need to control two Gaussian sums at reciprocal arguments. Thus
we seek a parameter $Z$ for which reflection in the midpoint of a
strip sends $Z$ to $1/Z$. Multiplying by $e^{mD}$ will then absorb
the power $Z^{-m}$ in Poisson summation. The following choice, from
the Hermite problem~\cite{PW26}, also makes the real part of the
phase stationary in the horizontal direction on the right edge at energy
$1/\Re Z$.

On the strip $0\le\Re w\le 1$, define
\[
 Z(w)=\frac{w}{1-w}\cot(Tw),\qquad \ell(w)=\log Z(w),\qquad
 D(w)=\int_0^w v\,\ell'(v)\dd v,\qquad P(w)=\frac{w}{Z(w)}.
\]
The singularities at $w=0$ and $w=1$ are removable; $\ell$ is real on $[0,1]$ and extends holomorphically to $-1<\Re w<2$, where $Z$ has no zeros or poles. Direct computation yields
\begin{equation}\label{eq:Z-identities}
\begin{gathered}
 Z(0)=p,\qquad Z(1)=T,\qquad Z(1-w)=\frac{1}{Z(w)},\\
 \ell'(w)=\frac{1}{w}+\frac{1}{1-w}-\frac{\pi}{\sin\pi w},\qquad
 D(w)-D(1-w)=\ell(w),\qquad D'(w)=P(w)Z'(w),
\end{gathered}
\end{equation}
where the reflection identity for $D$ follows by differentiating both sides and evaluating at $w=1/2$.

On $[0,1]$, $P(s)=(1-s)\tan(Ts)$ increases from $0$ to $p$. Writing $t=Tv$ for $v\in[0,1]$,
\begin{equation}\label{eq:P-deriv}
 P'(1-v)=\frac{2\int_0^t\sin^2 r\dd r}{\sin^2 t},\qquad
 \frac{v}{10}\le P'(1-v)\le 3v\qquad(0\le v\le 1),
\end{equation}
with the quotient interpreted by continuity at zero, using $2r/\pi\le\sin r\le r$ on $[0,T]$. For $0\le x\le p$, let $s_x\in[0,1]$ be the unique solution of $P(s_x)=x$, and define the critical profile
\begin{equation}\label{eq:B-def}
 B(x)=
 \begin{cases}
 x Z(s_x)-D(s_x)=s_x-D(s_x), & 0\le x\le p,\\
 1+\log x, & x\ge p.
 \end{cases}
\end{equation}
Then $B(0)=0$, $B(p)=1+\log p$, $B'(x)=Z(s_x)$ for $0<x<p$, and $x B'(x)=s_x$ there. For $p/2\le x\le p$,
\begin{equation}\label{eq:E-loss}
 0\le E(x):=B(x)-1-\log x=\int_x^p\frac{1-s_z}{z}\dd z\le 20(p-x)^{3/2},
\end{equation}
since \eqref{eq:P-deriv} implies $1-s_z\le\sqrt{20(p-z)}$. Below we show $Z'>0$ on $[0,1]$, so $B$ is convex on $[0,p]$; comparing with the chord between $0$ and $p$ gives $B(x)\le x$ on $[0,p]$, and $\log x\le x-1$ extends $B(x)\le x$ to all $x\ge 0$.

Set $A(y)=\tanh(Ty)/y$ (with $A(0)=T$). Directly,
\begin{equation}\label{eq:boundary-Z}
 Z(1+iy)=A(y)(1+iy),\qquad
 Z(iy)=\frac{y\coth(Ty)}{1+y^2}(1+iy),\qquad
 \Re D(1+iy)=\log A(y),
\end{equation}
where the last identity follows by differentiating in $y$ using $P(1+iy)=1/A(y)$ and evaluating at $y=0$ via $D(1)=\log T$.

\begin{lemma}[Strip monotonicity and vertical descent]\label{lem:strip-descent}
On the closed strip $0\le\Re w\le 1$, we have $\Re Z'(w)>0$ (hence $\Re Z(w)>0$), and $\Im Z'(w)>0$ for $\Im w>0$. For $w=s+iy$ with $0\le s\le 1$ and $y>0$,
\begin{align*}
 \Im P(w)&=\frac{(1-s)\sinh\pi y-y\sin\pi s}{\cosh\pi y+\cos\pi s}\ge 0,\\
 \Re P(w)-P(s)&=\frac{\cosh\pi y-1}{\cosh\pi y+\cos\pi s}\bigl(y\coth(Ty)-P(s)\bigr)>0.
\end{align*}
Consequently $\frac{\partial}{\partial y}\Re\bigl(D(w)-P(s)Z(w)\bigr)=-\Im\bigl((P(w)-P(s))Z'(w)\bigr)<0$, and for $0<y\le 1$,
\begin{equation}\label{eq:rough-descent}
 \frac{\partial}{\partial y}\Re\bigl(D(s+iy)-P(s)Z(s+iy)\bigr)\le -0.01(1-s)y.
\end{equation}
\end{lemma}

\begin{proof}
On the right edge $w=1+iy$, $\Re Z'(1+iy)=\frac{d}{dy}\Im Z(1+iy)=\frac{d}{dy}\tanh(Ty)>0$ and $\Im Z'(1+iy)=-\frac{d}{dy}A(y)>0$ for $y>0$. On the left edge $w=iy$ ($y>0$), the logarithmic derivatives of $\Im Z(iy)=y^2\coth(Ty)/(1+y^2)$ and $\Re Z(iy)=y\coth(Ty)/(1+y^2)$ are respectively
\[
 \frac{2}{y(1+y^2)}-\frac{\pi}{\sinh\pi y}>0,\qquad
 \frac{1-y^2}{y(1+y^2)}-\frac{\pi}{\sinh\pi y}<0;
\]
the first inequality follows from $\sinh(\pi y)>\pi y+(\pi y)^3/6>\pi y(1+y^2)/2$, and the second from comparing Taylor coefficients in $\sinh(\pi y)/(\pi y)<(1+y^2)/(1-y^2)$ on $(0,1)$ (and negativity of $1-y^2$ for $y\ge 1$). By the Cauchy--Riemann equations, $Z'(0)=p$, $Z'(1)=T$, conjugation symmetry, and $Z'(w)\to 0$ uniformly as $|\Im w|\to\infty$, the harmonic minimum principle gives $\Re Z'>0$ on the closed strip and $\Im Z'>0$ on the upper half-strip.

The formulas for $\Im P(w)$ and $\Re P(w)-P(s)$ follow directly from $P(w)=(1-w)\tan(Tw)$. For the quantitative bound \eqref{eq:rough-descent}, note that on the left edge $\Re Z'(iy)\ge p/(1+y^2)^2$ (using $\sinh\pi y\ge\pi y(1+y^2)$) and on the right edge $\Re Z'(1+iy)=T/\cosh^2(Ty)$. On the rectangle $0\le s\le 1$, $|y|\le 3/2$, compare $\Re Z'$ with the harmonic minorant $0.14\cos(\pi y/3)\cosh(\pi(s-1/2)/3)$, which vanishes on $|y|=3/2$. Splitting $[0,1.5]$ at $0.9,1.15,1.35$, on each subinterval the smaller of the two vertical boundary lower bounds at the right endpoint exceeds $0.14\cosh(\pi/6)\cos(\pi y/3)$ at the left endpoint (certified in \texttt{strip\_constants}). Hence $\Re Z'(s+iy)\ge 0.07$ for $|y|\le 1$. Writing $v=1-s$, the numerator of $\Im P(s+iy)$ satisfies $v\sinh\pi y-y\sin\pi v\ge 2vy(y^2+v^2)$ by the cubic term of $\sinh$ and integrating $1-\cos t\ge 2t^2/\pi^2$ on $[0,\pi]$, while $\cosh\pi y+\cos\pi s=\cosh\pi y-1+1-\cos\pi v\le 12(y^2+v^2)$ for $0\le y,v\le 1$. Since $\Im Z'>0$ and $\Re P(w)-P(s)>0$, we obtain $-\Im((P(w)-P(s))Z'(w))\le -\Im P(w)\Re Z'(w)\le -(0.07/6)(1-s)y\le -0.01(1-s)y$.
\end{proof}

\subsection{The two tilted integrals and common lattice normalization}\label{subsec:integrals-norm}

Fix one row of Table~\ref{tab:full-params}. The first column gives the minimum half-dimension $m_{\min}=n_{\min}/2$ in millions; all remaining columns are given in millionths (for example, Row~1 has $\tau=0.00007$, $d_1=0.027$, $L_0=0.00000388$). Here $r,d_1,a_0$ parameterize the tilt, $b$ bounds the extension of the reflected saddle past $1$, $u_0$ is the left detour depth, $Y_1$ is the short return height for the reflected saddle, $L_0$ is the return-path rate, and $\Delta_0$ bounds the crossing-interval loss. The dimension $n=2m$ need not be even.

\begin{table}[ht]
\centering
\caption{Full parameter table for Theorem~\ref{thm:main}. Column~1 is $m_{\min}/10^6$; all remaining entries are multiplied by $10^6$.}\label{tab:full-params}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$m_{\min}/10^6$ & $10^6\tau$ & $10^6 r$ & $10^6 d_1$ & $10^6 b$ & $10^6 a_0$ & $10^6 u_0$ & $10^6 Y_1$ & $10^6 L_0$ & $10^6\Delta_0$ \\
\midrule
$10$ & $70$ & $138$ & $27000$ & $11000$ & $421$ & $9500$ & $33000$ & $3.88$ & $18$ \\
$13$ & $140$ & $133$ & $24500$ & $10200$ & $368$ & $9000$ & $30000$ & $3.35$ & $16.5$ \\
$20$ & $300$ & $125$ & $23700$ & $10000$ & $275$ & $8600$ & $29000$ & $2.45$ & $15$ \\
$50$ & $470$ & $110$ & $17100$ & $7300$ & $174$ & $6300$ & $21000$ & $1.40$ & $12.5$ \\
$150$ & $570$ & $95$ & $13700$ & $5400$ & $136$ & $4500$ & $17000$ & $0.90$ & $11.5$ \\
$500$ & $630$ & $95$ & $13200$ & $4700$ & $112$ & $3700$ & $16000$ & $0.725$ & $11$ \\
$1500$ & $660$ & $90$ & $14000$ & $4700$ & $100$ & $3300$ & $16000$ & $0.690$ & $11$ \\
\bottomrule
\end{tabular}
\end{table}

The sine in the tilt supplies a gain at the left of the strip,
but vanishes at both endpoints. The linear term separates the two
edges. The rational term supplies curvature near the reflected
endpoint, where $P'(1)=0$. The small rectangle in
Figure~\ref{fig:contours} keeps its pole outside the contour.

For radial lattice sums, set $X(v)=\pi|v|^2/m$ and define
\begin{equation}\label{eq:tilt-def}
\begin{gathered}
 x_c=p-0.0011<q=p-\tau,\qquad Y=\frac{5}{4},\qquad H_1=0.000427,\\
 \Psi(w)=H_1\sin(\pi w)-rw-a_0 d_1\frac{w}{w+d_1},\qquad \Psi^r(w)=\Psi(1-w).
\end{gathered}
\end{equation}
For $x\ge 0$, introduce the two tilted phases and contour integrals (oriented upward along vertical segments):
\begin{equation}\label{eq:K-def}
\begin{aligned}
 \Phi_x(w)&=D(w)+\Psi(w)-xZ(w), & K(x)&=\frac{1}{2\pi i}\int_{1-iY}^{1+iY}e^{m\Phi_x(w)}\dd w,\\
 \phi_x(w)&=D(w)+\Psi^r(w)-xZ(w), & K^r(x)&=\frac{1}{2\pi i}\int_{-iY}^{iY}e^{m\phi_x(w)}\dd w.
\end{aligned}
\end{equation}
Both $K(x)$ and $K^r(x)$ are real by Schwarz reflection, and $K^r$ is the reflected Poisson partner of $K$. Let $\sigma_x$ and $s_x^r$ denote the real saddle solutions of
\[
 P_\Psi(s):=P(s)+\frac{\Psi'(s)}{Z'(s)}=x,\qquad
 Q_r(s):=P(s)+\frac{(\Psi^r)'(s)}{Z'(s)}=x,
\]
with $\sigma_x\in[-0.0015,0.985]$ for $0\le x\le x_c$ and $s_x^r\in[-0.0015,1+b]$ for $0\le x\le q$, and set
\[
 A_x=\Phi_x(\sigma_x),\qquad A_x^r=\phi_x(s_x^r).
\]
Sections~\ref{subsec:ordinary-saddle} and~\ref{subsec:reflected-saddle} prove existence, uniqueness, and the two-sided saddle bounds
\begin{equation}\label{eq:saddle-summary}
\begin{aligned}
 0.01\,m^{-1/2}e^{m A_x}&\le K(x)\le 5\,m^{-1/2}e^{m A_x} && (0\le x\le x_c),\\
 0.01\,m^{-1/2}e^{m A_x}&\le K(x)-K\bigl(x+\tfrac{\pi}{4m}\bigr) && (0\le x\le x_c),\\
 0.01\,m^{-1/2}e^{m A_x^r}&\le K^r(x)\le 5\,m^{-1/2}e^{m A_x^r} && (0\le x\le q).
\end{aligned}
\end{equation}
Notice that the second inequality retains positivity even when $x+\pi/(4m)$ crosses $x_c$; this handles fixed-length shifts in a common perpendicular direction.

To compare a dual pair $(J,J^*)$ without assuming unit covolume, assign positive multipliers $\kappa_J>0$ and $\kappa_{J^*}=\kappa_J/\det J$ (labeling the two sides separately even if $J=J^*$), and write $\langle f\rangle_{J+y}:=\kappa_J\sum_{v\in J+y}f(v)$. Define
\begin{equation}\label{eq:W-def}
\begin{aligned}
 M_J&=\sup_{y\in\R^n,\,\alpha>0}\alpha^m\bigl\langle\ind_{X\ge q}\,e^{-m\alpha X}\bigr\rangle_{J+y}, &
 \alpha_J&=\sup_{y\in\R^n}\frac{1}{\sqrt{m}}\bigl\langle\ind_{X<q}\,e^{m A_X^r}\bigr\rangle_{J+y},\\
 W_J&=\max\{M_J,\alpha_J\}, &
 \beta_J&=\frac{1}{\sqrt{m}}\bigl\langle\ind_{X<x_c}\,e^{m A_X}\bigr\rangle_J.
\end{aligned}
\end{equation}
Every supremum in \eqref{eq:W-def} is finite and strictly positive: taking $y=0$ shows $\alpha_J>0$ (from $v=0$) and $M_J>0$ (since $J$ has full rank). By Poisson summation, $\langle\ind_{X\ge q}e^{-m\alpha X}\rangle_{J+y}\le\langle e^{-m\alpha X}\rangle_{J+y}\le\langle e^{-m\alpha X}\rangle_J$ for every $y\in\R^n$; for $0<\alpha\le 1$, Poisson summation gives $\alpha^m\langle e^{-m\alpha X}\rangle_J=\langle e^{-mX/\alpha}\rangle_{J^*}\le\langle e^{-mX}\rangle_{J^*}$; for $\alpha\ge 1$, factoring out $e^{-m(\alpha-1)q}$ gives
\[
 \alpha^m\bigl\langle\ind_{X\ge q}\,e^{-m\alpha X}\bigr\rangle_{J+y}
 \le\alpha^m e^{-m(\alpha-1)q}\langle e^{-mX}\rangle_J
 \le e^{m(q-1-\log q)}\langle e^{-mX}\rangle_J,
\]
maximizing $\alpha^m e^{-m(\alpha-1)q}$ at $\alpha=1/q>1$, so $M_J<\infty$. For $\alpha_J$, periodicity modulo $J$ allows restricting $y$ to a compact fundamental domain of $\R^n/J$, so the number of atoms in $\{v\in J+y:X(v)<q\}$ is uniformly bounded over $y\in\R^n$, while $A_x^r$ is continuous on $[0,q]$. The key mechanism of \eqref{eq:W-def} is that the low terms removed before Poisson summation are controlled by the positive reflected integral $K^r$ rather than by an exponentially wasteful absolute-value bound on the original contour.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0, >=Stealth, font=\small]
  % Left panel: Bent contour for H(w)
  \begin{scope}[shift={(0,0)}]
    \node[anchor=south, font=\small\bfseries, ink] at (1.35, 3.35) {(a) Bent contour for $\mathcal H(w)$};
    % Axes
    \draw[->, gray!65] (-1.35, 0) -- (3.55, 0) node[right, black] {$\Re w$};
    \draw[->, gray!65] (0, -2.70) -- (0, 2.85) node[above, black] {$\Im w$};
    % Strip shading
    \fill[softfill, opacity=0.55] (0, -2.35) rectangle (2.6, 2.35);
    % Pole at -d_1
    \fill[crimson] (-1.05, 0) circle (2.2pt);
    \node[crimson, below, font=\footnotesize] at (-1.05, -0.08) {$-d_1$};
    % Reconstruction interval [-0.0015, 0.6]
    \draw[tealaccent, line width=2.2pt] (-0.08, 0) -- (1.55, 0);
    \node[tealaccent, below, font=\scriptsize] at (1.20, -0.10) {$u'\in[-0.0015,0.6]$};
    % Contour path with arrows
    \draw[ink, line width=1.2pt, postaction={decorate},
          decoration={markings,
            mark=at position 0.12 with {\arrow{>}},
            mark=at position 0.31 with {\arrow{>}},
            mark=at position 0.50 with {\arrow{>}},
            mark=at position 0.72 with {\arrow{>}},
            mark=at position 0.90 with {\arrow{>}}
          }]
      (2.6, -2.35) -- (2.6, 2.35)
      -- (0, 2.35) -- (0, 0.95) -- (-0.48, 0.95)
      -- (-0.48, -0.95) -- (0, -0.95) -- (0, -2.35) -- cycle;
    % Labels
    \node[below right, font=\footnotesize] at (2.62, -0.02) {$1$};
    \node[right, font=\footnotesize, ink] at (2.64, 2.35) {$1+iY$};
    \node[right, font=\footnotesize, ink] at (2.64, -2.35) {$1-iY$};
    \node[below, font=\scriptsize, ink] at (1.30, 2.25) {Complex Gaussian};
    \node[below, font=\scriptsize, ink] at (1.30, 1.94) {(512 cells)};
    \node[left, font=\footnotesize, ink] at (-0.52, 0.95) {$-u_0+id_1$};
    \node[left, font=\footnotesize, ink] at (-0.52, -0.95) {$-u_0-id_1$};
    \node[above right, font=\footnotesize] at (0.02, 0.95) {$id_1$};
  \end{scope}

  % Right panel: Reflected saddle path crossing Re w = 1
  \begin{scope}[shift={(7.5,0)}]
    \node[anchor=south, font=\small\bfseries, ink] at (1.90, 3.35) {(b) Reflected saddle path ($s_x^r=1+u>1$)};
    % Axes
    \draw[->, gray!65] (-0.35, 0) -- (4.35, 0) node[right, black] {$\Re w$};
    \draw[->, gray!65] (0, -2.70) -- (0, 2.85) node[above, black] {$\Im w$};
    % Strip shading
    \fill[softfill, opacity=0.55] (0, -2.35) rectangle (2.2, 2.35);
    % Extension shading (1, 1+b]
    \fill[warnfill, opacity=0.7] (2.2, -0.95) rectangle (2.98, 0.95);
    % Line Re w = 1
    \draw[dashed, gray!80] (2.2, -2.55) -- (2.2, 2.60);
    \node[below left, font=\footnotesize] at (2.18, -0.04) {$1$};
    % Pole at 1+d_1
    \fill[crimson] (3.85, 0) circle (2.2pt);
    \node[crimson, below, font=\footnotesize] at (3.85, -0.08) {$1+d_1$};
    % Saddle point s_x^r = 1+u
    \fill[tealaccent] (2.78, 0) circle (2.4pt);
    \node[tealaccent, below right, font=\footnotesize] at (2.80, -0.04) {$s_x^r$};
    % Original left edge Re w = 0
    \draw[gray!65, dotted, thick] (0, -2.35) -- (0, 2.35);
    % Reflected displaced path
    \draw[tealaccent, line width=1.25pt, postaction={decorate},
          decoration={markings,
            mark=at position 0.14 with {\arrow{>}},
            mark=at position 0.50 with {\arrow{>}},
            mark=at position 0.86 with {\arrow{>}}
          }]
      (0, -2.35) -- (2.2, -2.35) -- (2.2, -0.95) -- (2.78, -0.95)
      -- (2.78, 0.95) -- (2.2, 0.95) -- (2.2, 2.35) -- (0, 2.35);
    % Annotations
    \node[right, font=\footnotesize, tealaccent] at (2.84, 0.95) {$s_x^r+iY_1$};
    \node[right, font=\footnotesize, tealaccent] at (2.84, -0.95) {$s_x^r-iY_1$};
    \node[below, font=\scriptsize, tealaccent] at (1.10, 2.25) {Long return};
    \node[below, font=\scriptsize, tealaccent] at (1.10, 1.94) {($y=Y$)};
    \node[right, font=\footnotesize] at (2.26, 1.72) {$\Re w=1$};
    \node[above, font=\footnotesize, crimson!80!black] at (2.60, 1.00) {$u\le b$};
  \end{scope}
\end{tikzpicture}
\caption{Contour geometry for Theorem~\ref{thm:main}. (a)~The closed contour for $\mathcal H(w)$ with long horizontal segments at height $Y=5/4$ and rectangular detour $[-u_0,0]\times[-d_1,d_1]$ clearing the pole at $-d_1$ and reconstruction interval $u'\in[-0.0015,0.6]$. (b)~Deformation of the reflected integral $K^r(x)$ when the saddle $s_x^r=1+u$ crosses $\Re w=1$ into $(1,1+b]$: vertical descent to $\pm iY_1$, short horizontal return to $\Re w=1$, and vertical continuation along $\Re w=1$ to $\pm iY$.}\label{fig:contours}
\end{figure}

%======================================================================
\section{Complex Gaussian Bound, Bent Return Path, and Saddle Analysis}\label{sec:analytic-core}
%======================================================================

\subsection{A complex Gaussian estimate for lattice sums}\label{subsec:complex-gaussian}

For any full-rank lattice $\Lambda\subset\R^n$ with $d=\det\Lambda$, any $t_0,\xi\in\R^n$, and $\zeta\in\C$ with $\Re\zeta>0$, define
\[
 \Theta_{t_0,\xi}(\zeta)=\sum_{x\in\Lambda+t_0}e^{-\pi\zeta|x|^2+2\pi i\langle\xi,x\rangle},\qquad
 \Theta=\Theta_{0,0}(1)=\sum_{x\in\Lambda}e^{-\pi|x|^2}.
\]

Taking absolute values inside the theta sum would lose the
oscillation of the complex Gaussian. We first introduce a Gaussian
integral and then square. The free parameter in the integral will
give a quadratic form on two lattices for which three elementary
estimates suffice.

\begin{proposition}[Complex Gaussian domination on translates]\label{prop:complex-gaussian}
Suppose $(\zeta-i)^{-1}=\beta+i\eta$ with $0\le\eta\le 1$ and $\beta\ge\frac{5}{4}+\omega(\frac{1}{2}-\omega)$, where $\omega=\min(\eta,1-\eta)$. Then uniformly for all $t_0,\xi\in\R^n$,
\begin{equation}\label{eq:complex-gaussian}
 \boxed{\displaystyle
 |\Theta_{t_0,\xi}(\zeta)|\le |\zeta-i|^{-m}\,\Theta.}
\end{equation}
The same bound holds with $\zeta-i$ replaced by $\zeta+i$ upon complex conjugation.
\end{proposition}

\begin{proof}
Write $\zeta=a+ic$ and $\rho_\zeta=|\zeta-i|$. Then $a=\beta\rho_\zeta^2$ and $1-c=\eta\rho_\zeta^2$. Set
\[
 \theta=\Bigl(\beta-\frac{1}{2}\Bigr)\rho_\zeta,\qquad
 k^2=\frac{\theta}{1-\theta}(\zeta-i).
\]
Since $\beta\ge 5/4$ and $\rho_\zeta^2=(\beta^2+\eta^2)^{-1}\le 1/\beta^2$, we have $0<\theta=(\beta-1/2)\rho_\zeta\le(\beta-1/2)/\beta<1$. Completing a complex Gaussian square over $s\in\R^n$ rewrites
\[
 \Theta_{t_0,\xi}(\zeta)=\int_{\R^n}e^{-\pi|s|^2}\sum_{x\in\Lambda+t_0}
 e^{-\pi(\zeta+k^2)|x|^2+2\pi k\langle s,x\rangle+2\pi i\langle\xi,x\rangle}\dd s.
\]
Apply Cauchy--Schwarz in $s$ with first squared factor $e^{-\pi(1-\theta)|s|^2}$ (whose integral is $(1-\theta)^{-m}$). In the second squared factor, expand the product of the lattice sum with its complex conjugate over $x,y\in\Lambda+t_0$ and integrate against $e^{-\pi(1+\theta)|s|^2}$. Setting $v=x-y\in\Lambda$ and $u=(x+y)/2\in\Lambda+t_0+v/2$, adding $\pi(kx+\overline k y)\cdot(kx+\overline k y)/(1+\theta)$ (bilinear dot product) yields a prefactor $(1-\theta^2)^{-m}$ and an exponent (besides $2\pi i\langle\xi,v\rangle$) equal to
\[
 -\pi\Bigl(2A_{\mathrm G}|u|^2+\frac{C_0}{2}|v|^2+2i B_0\langle u,v\rangle\Bigr),\qquad
 A_{\mathrm G}=\frac{a-\theta\rho_\zeta}{1-\theta^2},\quad
 C_0=\frac{a+\theta\rho_\zeta}{1-\theta^2},\quad
 B_0=\frac{c-\theta^2}{1-\theta^2}.
\]
Direct algebra gives $2A_{\mathrm G}(1-\theta^2)=\rho_\zeta^2>0$. Replacing $k$ by $\Re k$ in the linear terms and quadratic coefficients by their real parts shows absolute integrability before square completion: after integrating in $s$, the real quadratic coefficient of $|u|^2$ is again $2A_{\mathrm G}>0$ and that of $|v|^2$ is $a/(2(1-\theta))>0$, justifying the interchange. More explicitly, the same computation
with the absolute values of the summands bounds the weighted
$L^2$ norm of their sum, so Cauchy--Schwarz also gives $L^1$
domination in the first integral.

Now apply Poisson summation over $u\in\Lambda+t_0+v/2$. The resulting parity factor $(-1)^{\langle v,w\rangle}$ and translation/modulation phases all have modulus $1$, so taking absolute values yields
\[
 |\Theta_{t_0,\xi}(\zeta)|^2\le\frac{\rho_\zeta^{-2m}}{d}\sum_{v\in\Lambda,\,w\in\Lambda^*}e^{-\pi Q(v,w)},
\]
where direct substitution gives the equivalent forms
\begin{equation}\label{eq:Q-forms}
\begin{aligned}
 Q(v,w)&=\frac{C_0}{2}|v|^2+\frac{|w-B_0 v|^2}{2A_{\mathrm G}}\\
 &=\Bigl(\beta-\frac{1}{4}\Bigr)|v-w|^2+|(1-\eta)v+\eta w|^2\\
 &=(1-\eta)|v|^2+\eta|w|^2+\bigl(\beta-\tfrac{1}{4}-\eta(1-\eta)\bigr)|v-w|^2.
\end{aligned}
\end{equation}
The choice of $k^2$ ensures coefficient $1$ on $|(1-\eta)v+\eta w|^2$.

We claim that for \emph{any} two full-rank lattices $J_1,J_2\subset\R^n$, setting the coefficient of $|v-w|^2$ in the last line of \eqref{eq:Q-forms} to its minimal permitted value $1-\omega/2$ gives
\[
 \sum_{v\in J_1,\,w\in J_2}e^{-\pi Q(v,w)}\le\Theta_{J_1}(1)\Theta_{J_2}(1).
\]
At $\eta\in\{0,1\}$ this follows by recentering a unit Gaussian on the other lattice and using $\Theta_{\Lambda+y}(1)\le\Theta_\Lambda(1)$. At $\eta=1/2$, the kernel $e^{-3\pi|v-w|^2/4}$ is positive definite with weights $e^{-\pi|v|^2/2},e^{-\pi|w|^2/2}$; Cauchy--Schwarz in its positive Gaussian Fourier measure bounds the double sum by the geometric mean of the two identical-lattice sums on $J_1$ and $J_2$. On a single lattice $J$, the quadratic form is $|v-w|^2+|(v+w)/2|^2$; for each fixed difference $v-w\in J$, the midpoints $(v+w)/2$ run over a single translate of $J$, so recentering gives at most $\Theta_J(1)^2$. On $[0,1/2]$ and $[1/2,1]$, the quadratic form with coefficient $1-\omega/2$ is affine in $\eta$, so H\"older's inequality interpolates the three endpoint bounds. Increasing the coefficient of $|v-w|^2$ only decreases the sum. Taking $J_1=\Lambda$, $J_2=\Lambda^*$ gives $\Theta_\Lambda(1)\Theta_{\Lambda^*}(1)=d\Theta^2$, proving \eqref{eq:complex-gaussian}.
\end{proof}

\subsection{Certificate for the two horizontal segments}\label{subsec:horizontal}

Parameterize the upper horizontal segment by $z=1-t+iY$ ($0\le t\le 1$, $Y=5/4$), and put $R_1=e^{-\pi Y}$ and $E=e^{i\pi z}=-R_1 e^{-i\pi t}$. Then
\[
 Z(z)-i=\frac{-i}{1-z}\frac{1+(2z-1)E}{1-E},\qquad
 V(t):=\frac{1}{Z(z)-i}=\frac{(Y+it)(1-E)}{1+(2z-1)E}.
\]
It suffices to verify Proposition~\ref{prop:complex-gaussian} on $0\le t\le 1/2$, because $t\mapsto 1-t$ maps $Z(z)$ to $1/\overline{Z(z)}$ and $\beta+i\eta=V(t)$ to $\beta+i(1-\eta)$. On $0\le t\le 1/2$, we have $|2z-1|<2.7$, $|1-z|,|z|<1.61$, $R_1<0.02$, and
\[
 |V'(t)|\le\frac{1.02}{0.946}+1.61\cdot 0.02\left(\frac{\pi}{0.946}+\frac{1.02(2+2.7\pi)}{0.946^2}\right)<1.6.
\]
At the $512$ cell centers $t_j=(2j+1)/2048$ ($0\le j<512$), replacing $R_1$ by $0.0197028729866$ and using the first twelve terms of the cosine and sine series at $3.141592653589793\,t_j$ (rounded downward to $48$ decimal places) yields rational complex numbers $E_j$ whose values $\beta_j+i\eta_j$ satisfy
\[
 0.06<\eta_j<0.51,\qquad
 \beta_j-\frac{5}{4}-\omega_j\Bigl(\frac{1}{2}-\omega_j\Bigr)>0.0014,\qquad
 \omega_j=\min(\eta_j,1-\eta_j)
\]
(certified across all $512$ cells in \texttt{sector\_certificate}). The error in $R_1$ is $<10^{-13}$ and that in $E_j$ is $<10^{-12}$, while $|\partial V/\partial E|\le 2(1.61)^2/0.946^2<6$. Each coordinate error across a cell of half-width $1/2048$ is at most $1.6/2048+6\times 10^{-12}$, and $\omega(1/2-\omega)$ is $1/2$-Lipschitz on $[0,1]$, so Proposition~\ref{prop:complex-gaussian} holds uniformly on the entire horizontal segment.

To bound the horizontal exponential saving, differentiate the analytic primitive of $D'(z)=\frac{1}{1-z}-\frac{\pi z}{\sin\pi z}$ and fix the real integration constant via \eqref{eq:boundary-Z} as $\Im z\to\infty$:
\[
 \Re D(z)=-\log|1-z|+\Re\sum_{\substack{j\ge 1\\ j\text{ odd}}}\frac{2}{j}\Bigl(z+\frac{i}{j\pi}\Bigr)E^j.
\]
Expanding $\log|Z(z)-i|$ gives the pre-tilt horizontal gain
\[
 g(t):=\log|Z(z)-i|-\Re D(z)=\frac{2}{\pi}R_1\sin\pi t+2\Re\bigl(z(1-z)E^2\bigr)+\mathcal E,\qquad |\mathcal E|<0.000065,
\]
since $|\mathcal E|\le\frac{(2.7R_1)^3}{3(1-2.7R_1)}+\frac{R_1^3}{3(1-R_1)}+\frac{2R_1^3(1.61+1/(3\pi))}{3(1-R_1^2)}<0.000065$. With $s=\sin\pi t$, concavity of the cosine on $[0,\pi/2]$ and symmetry gives $|2t-1|\le|\cos\pi t|$; using $t(1-t)\le 1/4$ and $1-2s^2\ge -s^2$ yields $\Re(z(1-z)E^2)/R_1^2\ge Y^2-(2Y^2+1/4)s^2-2Ys(1-s^2)$. Setting $C_Y=\cosh(\pi Y)$, we obtain
\begin{equation}\label{eq:horiz-gain}
 g(t)-H_1 C_Y s\ge\Bigl(\frac{2R_1}{\pi}-H_1 C_Y\Bigr)s+2R_1^2\bigl(Y^2-(2Y^2+\tfrac{1}{4})s^2-2Ys(1-s^2)\bigr)-0.000065>0.0002.
\end{equation}
To certify the cubic lower bound $P_3(s)>0.0002$ on $[0,1]$, partition $[0,1]$ into $[0,1/2]$, $[1/2,3/4]$, $[3/4,1]$; on each piece $[\alpha_0,\beta_0]$, all four Bernstein coefficients $P_3(\alpha_0)$, $P_3(\alpha_0)+(\beta_0-\alpha_0)P_3'(\alpha_0)/3$, $P_3(\beta_0)-(\beta_0-\alpha_0)P_3'(\beta_0)/3$, $P_3(\beta_0)$ exceed $0.0002$ (checked in \texttt{sector\_certificate}).

We also record for low-term removal that
\begin{equation}\label{eq:horiz-ReD}
 \Re D(1-t+iY)\le\log A(Y)<-0.26\qquad(0\le t\le 1.002).
\end{equation}
Indeed, with $S_Y=\sinh(\pi Y)>25$ and $C_Y<25.4$,
\[
 \Re D'(1-t+iY)=\frac{t}{t^2+Y^2}-\pi\frac{(1-t)C_Y\sin\pi t-Y S_Y\cos\pi t}{S_Y^2+\sin^2\pi t}>0:
\]
on $[0,1/4]$ the numerator of the second term is nonpositive since $Y S_Y>C_Y$; on $[1/4,1/2]$ it is at most $0.75 C_Y$; and on $[1/2,1.002]$ it is at most $(0.5+Y)C_Y$, after multiplication by $\pi/S_Y^2$ the last two bounds are
strictly below $t/(t^2+Y^2)$ at the respective left endpoints.
This last function increases up to $Y$. Integrating from $t=0$ via \eqref{eq:boundary-Z} gives \eqref{eq:horiz-ReD}.

\subsection{Removing low terms and bounding the bent return path}\label{subsec:return-path}

Consider either a single translate $J+y$ with unit weight, or the centered lattice $J$ equipped with a real trigonometric weight that is a linear combination of cosines of linear phases and a constant whose absolute coefficient sum is at most $2$. Split the normalized weighted Gaussian sum as $f(z)+h(z)$, where $f$ contains exactly the terms with $X(v)\ge q$ and $h$ is the finite sum of terms with $X(v)<q$. Form
\[
 \mathcal H(w)=e^{m(D(1-w)+\Psi(w))}f(Z(1-w)).
\]
Close the right segment $[1-iY,1+iY]$ by the two horizontal segments to $\Re w=0$ and the left edge $\Re w=0$ modified by replacing $[-id_1,id_1]$ with the three remaining edges of the rectangle $[-u_0,0]\times[-d_1,d_1]$ (Figure~\ref{fig:contours}(a)). The return path has total length $2(1+Y+u_0)/(2\pi)<1$ in measure $|dw|/(2\pi)$, avoids the tilt pole at $-d_1$ since $u_0<d_1/2$, and keeps $\Re Z(1-w)>0$ throughout by Lemma~\ref{lem:strip-descent} and the local bounds below.

\begin{proposition}[Return-path and right-edge bounds]\label{prop:return-path}
For every row of Table~\ref{tab:full-params},
\begin{equation}\label{eq:return-bound}
 |\mathcal H(w)|\le 2 e^{-m L_0}W_J\quad(\text{on the return path}),\qquad
 \Re\Psi(1+iy)\le -r\quad(|y|\le Y).
\end{equation}
\end{proposition}

\begin{proof}
The second inequality in \eqref{eq:return-bound} is immediate from \eqref{eq:tilt-def} since $\Re\sin(\pi(1+iy))=0$ and $\Re\frac{1+iy}{1+d_1+iy}>0$.

\emph{Long horizontal segments.} Using the reflected-saddle location $s_x^r\in[-0.0015,1+b]$ proved independently in Sections~\ref{subsec:ordinary-saddle}--\ref{subsec:reflected-saddle}, we have $\Psi^r(s)\ge -0.00016$ on $[-0.0015,1+b]$: for $s\le 1$ this uses $1.0015 r+a_0 d_1+0.0015 H_1\pi<0.00016$, and for $s>1$ only the sine term is adverse ($H_1\pi b<0.00016$). Moreover $D(s)-xZ(s)\ge -B(x)$ on $[-0.0015,1+b]$ for $0\le x\le q$: on $[0,1]$ by \eqref{eq:Z-identities}, on $[-0.0015,0]$ by $P(s)\le 0$, and on $[1,1+b]$ by $P(1+u)\ge p-0.524 b^2>q$ (shown below). Hence $A_x^r\ge -B(x)-0.00016$, and since $B(x)\le x$, \eqref{eq:W-def} gives
\begin{equation}\label{eq:theta-W-bound}
 \langle e^{-m X}\rangle_{J+y}\le\bigl(1+\sqrt{m}\,e^{0.00016 m}\bigr)W_J.
\end{equation}
Applying Proposition~\ref{prop:complex-gaussian} and \eqref{eq:horiz-gain} to the full weighted sum (noting that the non-sine terms of $\Psi$ have nonpositive real part on the horizontal segments) bounds the full sum's contribution to $|\mathcal H(w)|$ by $2e^{-0.0002m}(1+\sqrt{m}\,e^{0.00016 m})W_J$. On the other hand, at height $Y$, $\Re D<-0.26$ by \eqref{eq:horiz-ReD}, $\Re Z>0.5$ by \eqref{eq:boundary-Z}, and $\Re\Psi\le H_1 C_Y<0.011$, while convexity gives $B(x)-x/2\le B(p)-p/2<0.231$; hence each low term in $h$, with prefactor, has modulus at most $e^{-m(B(x)+0.015)}\le e^{m A_x^r-0.01484 m}$, so removing $h$ costs at most $2\sqrt{m}\,e^{-0.014 m}W_J$. By $0.0002-0.00016>L_0+(\log m+10)/m$ (checked in \texttt{row\_check}), both pieces together are bounded by $2 e^{-m L_0}W_J$.

\emph{Derivative bounds and the short detour.} For the remaining parts of the return path, define $I_+(t)=0$ for $t\le 1$ and $I_+(t)=t-1-\log t$ for $t>1$. The support condition $X(v)\ge q$ in $f$ gives
\begin{equation}\label{eq:support-gain}
 a^m|f(a+iy)|\le 2 M_J e^{-m I_+(qa)}\qquad(a>0):
\end{equation}
for $a\le 1/q$ this follows directly from \eqref{eq:W-def}, and for $a>1/q$ we factor out $e^{-m(a-1/q)q}$ and evaluate $M_J$ at $\alpha=1/q$.

To bound derivatives of $Z$ and $P$ cleanly, use the partial-fraction expansion of $\cot(T(1+\xi))=-\tan(T\xi)$:
\[
 Z(1+\xi)=\frac{4}{\pi}\sum_{\substack{d\ge 1\\ d\text{ odd}}}\frac{1+\xi}{d^2-\xi^2}
 =\frac{4}{\pi}\left(\frac{1}{1-\xi}+\sum_{\substack{d\ge 3\\ d\text{ odd}}}
 \left(\frac{d+1}{2d(d-\xi)}+\frac{1-d}{2d(d+\xi)}\right)\right).
\]
For $w=1+\xi$ with $-0.002\le\Re w\le 1$ (so $-1.002\le\Re\xi\le 0$), we have $|1-\xi|\ge 1$, $|d-\xi|\ge d$, and $|d+\xi|\ge d-1.002$. For each odd $d\ge 21$, $\frac{d+1}{2d^{j+2}}+\frac{d-1}{2d(d-1.002)^{j+1}}\le(d-1.002)^{-j-1}$. Since consecutive odd integers have spacing $2$, the integral test bounds the tail $d\ge 21$ by
\[
 \sum_{\substack{d\ge 21\\ d\text{ odd}}}\frac{1}{(d-1.002)^{j+1}}
 \le\frac{1}{2}\int_{19}^\infty\frac{\dd t}{(t-1.002)^{j+1}}
 =\frac{1}{2j\,(17.998)^j}<\frac{1}{j\cdot 18^j}\qquad(j=1,2,3),
\]
where the strict inequality uses $(18/17.998)^3<1.0004<2$. Hence for $j\in\{1,2,3\}$, $|Z^{(j)}(w)|$ is bounded by $\frac{4j!}{\pi}$ times
\[
 1+\sum_{d=3,5,\ldots,19}\left(\frac{d+1}{2d^{j+2}}+\frac{d-1}{2d(d-1.002)^{j+1}}\right)+\frac{1}{j\cdot 18^j},
\]
which gives (checked in \texttt{cs\_strip})
\begin{equation}\label{eq:Z-strip-derivs}
 |Z'|\le 1.7,\qquad |Z''|\le 3,\qquad |Z^{(3)}|\le 10\qquad(-0.002\le\Re w\le 1).
\end{equation}
On $|\xi|\le 0.04$, every Taylor coefficient of $Z(1+\xi)$ lies in $[0,T]$ by the same odd-integer series, so $|Z^{(3)}|\le 6T/(1-0.04)^4<11.2$. Using $Z'(1)=T$ and $Z''(1)=\pi^3/12$, for $\xi=u-iy$ with $0\le u\le u_0$ and $|y|\le d_1$ (hence $|\xi|\le 0.04$) we obtain
\begin{equation}\label{eq:Z-near-one}
 |Z'|<1.7,\quad 1.55<\Re Z'<1.62,\quad |Z''|<3.1,\quad
 \Re Z(1+\xi)\ge A(y)\ge T(1-0.83 y^2)>1.55.
\end{equation}
Likewise, Euler's sine product gives
\begin{equation}\label{eq:P-series}
 P(1+\xi)=\xi\cot(T\xi)=p-\frac{2}{T}\sum_{j\ge 1}\zeta(2j)(\xi/2)^{2j}\qquad(|\xi|<2).
\end{equation}
Using $\zeta(2j)\le\pi^2/6$ yields $|P-p|\le 0.524|\xi|^2$, $|P'|\le 0.043$, and $|P''|\le 1.06$ on $|\xi|\le 0.04$, while keeping the $j=1$ term gives $P'(1-v)\ge\pi v/3\ge v$ for $0\le v\le 1$.

Now set $a_u(y)=\Re Z(1+u-iy)$ and $J_u^\circ(y)=\Re D(1+u-iy)-\log a_u(y)$. At $u=0$, both $J_0^\circ(y)=0$ and $\partial_u J_0^\circ(y)=0$ by \eqref{eq:boundary-Z} and $P(1-iy)=1/A(y)$. Differentiating $D'=PZ'$ cancels the second derivative of $Z$ in $\log a_u$ at $u=0$, leaving
\begin{equation}\label{eq:Ju-second}
 \left.\partial_u^2 J_u^\circ(y)\right|_{u=0}
 =\Re(P'Z')+\Bigl(\frac{\Re Z'}{A}\Bigr)^2
 =\frac{A'(y)^2+(A(y)+yA'(y))^2}{A(y)^2}
 =\zeta_y^2+\frac{(1-\zeta_y)^2}{y^2}\le 1,
\end{equation}
where $\zeta_y=\pi y/\sinh(\pi y)$ (using $(1-\zeta_y)/(1+\zeta_y)\le y^2$ by series comparison).

At $w=-u+iy$ on the left edge and detour, using $H_1\sin(\pi u)\ge 0.00134 u$ ($0\le u\le 0.0122$), the tilt yields
\[
 -\Re\Psi(w)\ge(0.00134-r)u+J_{\mathrm{rat}}(u,y),\qquad
 J_{\mathrm{rat}}(u,y)=a_0 d_1-\frac{a_0 d_1^2(d_1-u)}{(d_1-u)^2+y^2}.
\]
On the straight segments $u=0$, $d_1\le|y|\le Y$, $J_0^\circ(y)=0$ and $J_{\mathrm{rat}}(0,y)\ge a_0 d_1/2>L_0$, proving \eqref{eq:return-bound} there.

On the detour ($0\le u\le u_0$, $|y|\le d_1$), we claim that
\begin{equation}\label{eq:detour-cost}
 J_u^\circ(y)-I_+(q a_u(y))\le(1.62\tau+0.30 u^2+0.90 y^2)u,
\end{equation}
with an extra subtraction of $(T\tau)^2/2$ on the right-hand side when $u=u_0$:
\begin{itemize}
\item If $q a_u(y)>1$, the left-hand side of \eqref{eq:detour-cost} equals $\Re(D(1+u-iy)-qZ(1+u-iy))+1+\log q$. At $u=0$ this is $\log(qA(y))+1-qA(y)\le -(T\tau)^2/2$ since $qA(y)\le qT=1-T\tau$. Its $u$-derivative at $v\in[0,u]$ is $\Re((P(1+v-iy)-q)Z'(1+v-iy))\le 1.62\tau+0.90(v^2+y^2)$ by \eqref{eq:Z-near-one}--\eqref{eq:P-series}. Integrating over $[0,u]$ yields the strengthened bound. At $u=u_0$ this case always holds because $1.55\cdot 0.63\,u_0>T\tau+0.83 d_1^2$ in every row.
\item If $q a_u(y)\le 1$, then $1.55 q u\le T\tau+0.83 y^2$. On the detour rectangle, $|\partial_u^3\Re D|\le 1.06\cdot 1.7+2\cdot 0.043\cdot 3.1+0.64\cdot 11.2$ and $|\partial_u^3\log a_u|\le 11.2/1.55+3\cdot 3.1\cdot 1.7/1.55^2+2\cdot 1.7^3/1.55^3$, summing to $<30$. By \eqref{eq:Ju-second}, $J_u^\circ(y)\le(1/2+30u_0/6)u^2\le 0.57 u^2\le(1.62\tau+0.90 y^2)u$ (strict for $u>0$, equality at $u=0$), since $q>0.63$.
\end{itemize}
Setting $E_1=0.00134-r-1.62\tau-0.30 u_0^2$, every row of Table~\ref{tab:full-params} satisfies (checked in \texttt{row\_check})
\[
 \frac{a_0 d_1}{2}+u_0\min(0,E_1-0.90 d_1^2)>L_0,\qquad
 \Bigl(E_1-\frac{a_0 d_1}{d_1-u_0}\Bigr)u_0+\frac{(T\tau)^2}{2}>L_0.
\]
On $|y|=d_1$, $0\le u\le u_0$, $2d_1(d_1-u)\le(d_1-u)^2+d_1^2$ gives $J_{\mathrm{rat}}(u,y)\ge a_0 d_1/2$, so the first inequality suffices. On $u=u_0$, $|y|\le d_1$, the lower bound $(E_1-0.90 y^2)u_0+J_{\mathrm{rat}}(u_0,y)+(T\tau)^2/2$ is concave in $y^2$, so its minimum occurs at $y^2\in\{0,d_1^2\}$, covered by the two inequalities. Combined with \eqref{eq:support-gain}, this completes Proposition~\ref{prop:return-path}.
\end{proof}

\subsection{Vertical descent and the ordinary saddle}\label{subsec:ordinary-saddle}

We first sharpen the vertical descent of Lemma~\ref{lem:strip-descent} for $0\le s\le 1$, $|y|\le 1$:
\begin{equation}\label{eq:sharp-descent}
 \Re Z'(s+iy)\ge 0.22\cos(\pi y/3),\qquad
 \Im P(s+iy)\ge 0.79(1-s)y\quad(y\ge 0).
\end{equation}
The first inequality follows from the harmonic minorant $0.22\cos(\pi y/3)\cosh(\pi(s-1/2)/3)$ checked across $15$ subintervals of length $0.1$ on $[0,1.5]$ (\texttt{cs\_strip}). The second holds even for $-0.0015\le s<0$: writing $v=1-s$, for $vy>0$, $\Im P(s+iy)/(vy)$ is a convex combination of $(\sinh(\pi y)/y-\pi)/(\cosh(\pi y)-1)$ and $(\pi-\sin(\pi v)/v)/(1-\cos(\pi v))$. The first quotient decreases on $[0,1]$ (its Taylor-coefficient ratios $\pi/(2j+1)$ decrease) and exceeds $0.79$ at $y=1$; the second is at least $\pi/3$ on $(0,1]$ because $3\sin x\le x(2+\cos x)$ on $[0,\pi]$ (its derivative is $2(1-\cos x)-x\sin x\ge 0$), and for $1<v\le 1.0015$ we have $\sin(\pi v)\le 0$. Consequently, for $x=P(s)$ ($0\le s\le 1$), the untilted vertical derivative is at most $-0.79\cdot 0.22\cos(\pi y/3)(1-s)y$ on $0\le y\le 1$, integrating to a drop of at least $0.064(1-s)$ at $y=1$, which persists on $[1,Y]$ by Lemma~\ref{lem:strip-descent}.

We now verify the saddle bounds \eqref{eq:saddle-summary} for the ordinary phase $\Phi_x$ on $s\in[-0.0015,0.985]$ (note that $K(x)-K(x+\pi/(4m))$ has multiplier $1-e^{-\pi Z(w)/4}$ on the exact same contour as $K(x)$) and for the reflected phase $\phi_x$ on $s\in[-0.0015,0.975]$.

On $[-0.0015,1]$, $Z'(s)>0.63$ since $Z'(0)=p$, $Z''\ge 0$ on $[0,1]$ (by $\Im Z'>0$ in the upper half-strip), and $|Z''|\le 3$ by \eqref{eq:Z-strip-derivs}. Also $|\Psi'(s)|<0.0015$ and $|\Psi'(s)/Z'(s)|<0.0027$: the subtracted derivatives have sum $<0.00072$, for $s\le 1/2$ the sine derivative is nonnegative, and for $s\ge 1/2$ we have $Z'(s)\ge Z'(1/2)=4-\pi>0.85$ with rational derivative $\le a_0 d_1^2/(1/2)^2$. At $s=-0.0015$, $P(s)\le Ts$ and $\Psi'\le 0.001342$ give $P_\Psi(-0.0015)<0$; at $s=0.985$, $Z'>1.525$, $|\Psi'|<0.001481$, and $P\ge p-0.524(0.015)^2$ give $P_\Psi(0.985)>x_c$.

For reconstruction in Section~\ref{sec:comparison}, we record the uniform real prefactor lower bound
\begin{equation}\label{eq:real-prefactor}
 D(s)+\Psi(s)\ge -\mathcal B,\qquad \mathcal B=\frac{(0.001342-r-a_0)^2}{2}\qquad(-0.0015\le s\le 1).
\end{equation}
Indeed, for $s=-v\in[-0.0015,0]$, \eqref{eq:Z-identities} together with $1/(1+v)\ge 1-v$ and $\pi/\sin(\pi v)\ge 1/v+v$ (first three terms of the sine series) yields $\ell'(s)\ge 1$, hence $D(s)\ge s^2/2$; adding $\Psi(s)\ge(0.001342-r-a_0)s$ (using $\sin(-\pi v)\ge -\pi v$, $\pi H_1<0.001342$, and $d_1/(d_1-v)\ge 1$) and completing the square gives \eqref{eq:real-prefactor}. On $[0,0.02]$, $\Psi'(s)\ge \pi H_1(1-(0.02\pi)^2/2)-r-a_0>0$ and $D(s)\ge 0$, so $D(s)+\Psi(s)\ge 0$. On $[0.02,1]$, $Z'(v)\ge p$ and $Z(v)\le T$ imply $\ell'(v)=Z'(v)/Z(v)\ge 4/\pi^2>1/4$, whence $D(s)=\int_0^s v\ell'(v)\dd v\ge s^2/8$; meanwhile $\Psi(0)=0$ and $|\Psi'|<0.0015$ give $|\Psi(s)|\le 0.0015 s$ on $[0.02,1]$, so $D(s)+\Psi(s)\ge s(s/8-0.0015)\ge 0.001 s>0>-\mathcal B$.

For the reflected phase on $[-0.0015,0.975]$, write $s=1+u$ and set
\[
 j_0(u)=\frac{a_0 d_1^2}{(d_1-u)^2},\qquad
 (\Psi^r)'(s)=-\pi H_1\cos(\pi u)+r+j_0(u).
\]
At $s=-0.0015$, $(\Psi^r)'(s)<0.001484$ gives $Q_r(-0.0015)<0$. On $[-0.0015,0.975]$ we have $|(\Psi^r)'/Z'|<0.0027$: for $s\le 0.55$, $0.001342+r+j_0(-0.45)<0.0015$; for $0.55\le s\le 0.8$, $(\Psi^r)'<0$ by $\pi H_1\sin(0.05\pi)>r+j_0(-0.2)$; and for $0.8\le s\le 1$, $(\Psi^r)'<0$ by $\pi H_1\cos(0.2\pi)>r+a_0$.

\begin{lemma}[Tilted vertical descent]\label{lem:tilted-descent}
For either $\varphi_x=\Phi_x$ with $x=P_\Psi(s)$ ($s\in[-0.0015,0.985]$) or $\varphi_x=\phi_x$ with $x=Q_r(s)$ ($s\in[-0.0015,0.975]$),
\begin{equation}\label{eq:tilted-descent}
 \frac{d}{dy}\Re\varphi_x(s+iy)\le -0.00055 y\quad(0\le y\le 1),\qquad
 \varphi_x(s)-\Re\varphi_x(s+iy)>0.00045\quad(1\le y\le Y).
\end{equation}
In particular, $Z'(s)P_\Psi'(s)>0$ and $Z'(s)Q_r'(s)>0$ on these intervals, so the ordinary saddle exists uniquely for $0\le x\le x_c$ and the
reflected saddle does so up to $x=Q_r(0.975)$. We treat larger
reflected energies in Section~\ref{subsec:reflected-saddle}.
\end{lemma}

\begin{proof}
Shifting energy from $P(s)$ to $x$ adds $(x-P(s))\Im Z'(s+iy)$ to the vertical derivative, while in both phases the rational tilt decreases in real part as $|y|$ increases. For $0<y\le 1$ (at $y=0$ both sides of the first inequality in \eqref{eq:tilted-descent} vanish by Schwarz reflection):
\begin{itemize}
\item When $s\ge 0.55$, $x-P(s)<0$ so the energy shift helps; the sine term adds at most $H_1\pi^2\sinh(\pi)(1-s)y<0.049(1-s)y$, and $(0.79\cdot 0.11-0.049)(1-s)y>0.037\cdot 0.015 y>0.00055 y$.
\item When $0\le s\le 0.55$, the energy shift and sine term add at most $0.0027\cdot 3y$ and $0.016y$ respectively, absorbed by $0.79\cdot 0.11\cdot 0.45 y$.
\item When $-0.0015\le s<0$, $\Re Z'\ge 0.11-3\cdot 0.0015$ and $\Im Z'\ge -10\cdot 0.0015 y$ by \eqref{eq:Z-strip-derivs}; also $0\le\Re P(s+iy)-P(s)\le 1.1$ (using $P(s)>-0.003$ and $\cos\pi s>0$), contributing at most $1.1\cdot 0.015 y$, while the energy shift adds at most $0.0027\cdot 3y$ and the sine term helps; the extended lower bound $\Im P\ge 0.79(1-s)y$ absorbs both.
\end{itemize}
For $1\le y\le Y$: when $s\ge 0.55$, the energy change helps (since $\Re Z(s+iy)\le Z(s)$) and the sine term costs at most $H_1\pi(\cosh(\pi Y)-1)(1-s)<0.033(1-s)$ against $0.064(1-s)$; when $0\le s\le 0.55$, $0.064\cdot 0.45-0.011-6\cdot 0.0027>0.00045$; when $s<0$, starting from the untilted drop $0.064$ at $s=0$, the sine term helps and varying $s$ and $x$ costs at most $2(8\cdot 0.0015+3\cdot 0.003)$ using $|Z|\le 3$ and $|D'|\le 8$ on $-1/2\le\Re w\le 3/2$ (verified on the boundary lines $\Re w\in\{-1/2,3/2\}$ where $|\cot(Tw)|=1$ and $|D'|\le 2+\pi\sqrt{2.25+y^2}/\cosh(\pi y)<8$, then by the maximum principle). Integrating the first bound in \eqref{eq:tilted-descent} on $[0,y]$ gives $\Re\varphi_x(s+iy)-\varphi_x(s)\le -0.000275 y^2$, and dividing by $y^2/2$ as $y\downarrow 0$ yields $\varphi_x''(s)\ge 0.00055>0$, hence $Z'P_\Psi'>0$ and $Z'Q_r'>0$.
\end{proof}

To deform the vertical contour to $\Re w=s$, note that on $-0.002\le s\le 1$, \eqref{eq:boundary-Z} and \eqref{eq:horiz-ReD} give $\Re Z(s+iY)>0.5$ and $\Re D(s+iY)<-0.26$, using also
$\Re Z(iY)=Y\coth(TY)/(1+Y^2)>0.506$ and $|Z'|\le1.7$ on
the short extension to the left, while both real tilts at height $Y$ are at most $0.011$. Since $\varphi_x(s)\ge -B(x)-0.0015$, the convexity bound $B(x)-x/2<0.231$ ensures a drop exceeding $0.015$ along the horizontal return segments at height $\pm Y$ (from $\Re w=1$ for $K$ and from $\Re w=0$ for $K^r$).

Set $c=\varphi_x''(s)$ and let $C_3$ bound $|\varphi_x^{(3)}(s+iy)|/6$ for $|y|\le y_0$. Splitting the saddle range into four subintervals gives the certified bounds (verified in \texttt{coupled\_constants} and \texttt{row\_check}):
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Saddle range & $c=\varphi_x''(s)$ & $C_3$ & $y_0$ \\
\midrule
$-0.0015\le s<0.55$ & $[0.235,\,4]$ & $5.5$ & $0.0042$ \\
$0.55\le s<0.80$ & $[0.16,\,4]$ & $1.1$ & $0.010$ \\
$0.80\le s<0.95$ & $[0.069,\,4]$ & $0.60$ & $0.010$ \\
$0.95\le s\le 0.985$ (refl.\ $\le 0.975$) & $[0.0225,\,4]$ & $0.46$ & $0.014$ \\
\bottomrule
\end{tabular}
\end{center}
Here $c=P'Z'+(P-x)Z''+\text{tilt}''$ is bounded below via $P'(s)\ge 1-s$ (valid on $[-0.0015,1]$ by \eqref{eq:P-series}) and tilt$''\ge -0.014(1-s)$ for $s\ge 0.55$, and for $s\ge 0.8$ by minimizing $v(T-3v-0.014)$ at the endpoints of $v=1-s$. For $C_3$, use $(D-xZ)^{(3)}=P''Z'+2P'Z''+(P-x)Z^{(3)}$ with $(|P'|,|P''|)\le(1.9,4.4)$, $(0.53,1.42)$, $(0.22,1.12)$, $(0.055,1.06)$ on $|w-1|\le 1.002,0.451,0.201,0.052$, $|P(w)-x|\le 0.0027+y_0\sup|P'|$, and the third derivative of the tilt bounded by $12$ in the first row and $H_1\pi^3\cosh(0.014\pi)+6j_0(-v)/(d_1+v)^2$ ($v=0.2,0.05,0.025$) in the last three rows. In the fourth row we also have $|\varphi_x^{(4)}|/24<3$, using $|P^{(3)}|<1$ and $|Z^{(4)}|<50$ at $|w-1|\le 0.052$.

Both multipliers $1$ and $1-e^{-\pi Z(w)/4}$ have modulus $\le 2$, derivative $\le 1.4$, and value $\ge 0.39$ at $w=s$ (since $Z(s)>0.63$). Setting $z=\sqrt{mc}\,y$, for $|y|\le y_0$ Taylor's formula (using $C_3 y_0<c/10$ in rows 1--3 and $3y_0^2<c/10$ in row 4, since the cubic term is purely imaginary) gives $0.4 z^2\le m(\varphi_x(s)-\Re\varphi_x(s+iy))\le 0.6 z^2$. The interval $|y|\le y_0$ contains $|z|\le 2.8$, on which $m|\Im\varphi_x(s+iy)|\le C_3|z|^3/(\sqrt{m}\,c^{3/2})<1$ and the multiplier varies by at most $0.020$. Thus the normalized integrand has positive real part on $|z|\le 2.8$ and real part $\ge 0.30$ on $|z|\le 1/2$, while the remaining Taylor region $|z|\ge 2.8$ contributes at most $4e^{-0.4(2.8)^2}/(0.8\cdot 2.8)<0.08$. At $|y|=y_0$, the Taylor lower bound gives $m(\varphi_x(s)-\Re\varphi_x(s+iy_0))\ge 0.4 m c y_0^2>\log m$ (\texttt{coupled\_constants}), and \eqref{eq:tilted-descent} guarantees monotonicity of the drop on $[y_0,1]$ and drop $>0.00045 m>\log m$ on $[1,Y]$, while the horizontal return segments have drop $>0.015 m>\log m$. For the upper estimate, on the full interval $|y|\le y_0$ the difference multiplier has modulus at most $1-e^{-\pi T/4}+1.4y_0<1$, since $Z(s)\le T$. Hence the normalized integral lies between $(0.30-0.08)/(4\pi\sqrt{m})-4/m>0.01/\sqrt{m}$ and $\sqrt{\pi/0.4}/(2\pi\sqrt{mc})+4/m<5/\sqrt{m}$, proving \eqref{eq:saddle-summary} on all ranges of this subsection.

\subsection{The reflected saddle across the edge \texorpdfstring{$\Re w=1$}{Re w = 1}}\label{subsec:reflected-saddle}

It remains to verify the third line of \eqref{eq:saddle-summary} when $s=s_x^r\in[0.975,1+b]$. Write $u=s-1\in[-0.025,b]$. Since $Z''(1+u)\ge Z''(1)>2.58$ for $u\ge 0$ and $0.00134>r+j_0(b)$, we have
\[
 p-Q_r(1+b)\le 0.524 b^2+\frac{0.001342-r-j_0(b)}{T+2.58 b}<\tau,
\]
so $Q_r(1+b)>q$. The reflected curvature at $s=1+u$ with $x=Q_r(s)$ is
\[
 c=\phi_x''(s)=P'(s)Z'(s)+(P(s)-x)Z''(s)-H_1\pi^2\sin(\pi s)+\frac{2j_0(u)}{d_1-u},
\]
which satisfies $0.01<c<0.2$ by the rational check below; since $c=Z'(s)Q_r'(s)$, every $x\in[Q_r(0.975),q]$ has a unique saddle $s_x^r\in[0.975,1+b]$.

For $|u+iy|\le 0.04$, set $\Delta=\phi_x(s)-\Re\phi_x(s+iy)$. Expanding the smooth part by Taylor's theorem (with $|P(s+iy)-x|<0.003$, $|Z^{(4)}|<47$, $|P^{(3)}|<1$, giving third and fourth smooth-part derivatives $\le 6\cdot 0.38$ and $\le 24\cdot 0.65$) and evaluating the rational tilt exactly yields
\begin{equation}\label{eq:refl-local}
 \left|\Delta-\frac{cy^2}{2}+\frac{j_0(u)y^4}{(d_1-u)((d_1-u)^2+y^2)}\right|\le 0.65 y^4,\qquad
 |\Im\phi_x(s+iy)|\le\left(0.38+\frac{j_0(u)}{(d_1-u)^2}\right)|y|^3.
\end{equation}
Set $y_0=\min(0.013,\,0.35(d_1-u))$ and $z=\sqrt{mc}\,y$. The rational check below verifies that on $|y|\le y_0$,
\[
 0.4 z^2\le m\Delta\le 0.6 z^2,\qquad m|\Im\phi_x(s+iy)|\le 0.13|z|^3,
\]
with $|z|\le 2$ contained in $|y|\le y_0$ and $m\Delta>0.60\log m$ at $|y|=y_0$.

\emph{Path continuation.} When $u\le 0$ ($0.975\le s\le 1$, $x=Q_r(s)$), continue vertically from $s\pm iy_0$ to $s\pm iY$. Since $\pi H_1\cos(\pi u)>0.00133>r+j_0(u)$ (\texttt{reflected\_near}), we have $x-P(s)=(\Psi^r)'(s)/Z'(s)<0$, so the energy-shift term $(x-P(s))\Im Z'(s+iy)$ is strictly negative for $y>0$. On $0<y\le 1$, combining \eqref{eq:sharp-descent} with the sine bound $H_1\pi^2\sinh(\pi)(1-s)y\le 0.049(1-s)y\le 0.79\cdot 0.11(1-s)y$ and the strictly decreasing rational contribution gives $\frac{\partial}{\partial y}\Re\phi_x(s+iy)<0$ even at $s=1$, so the drop stays $>0.60(\log m)/m$ throughout $[y_0,1]$. On $[1,Y]$, $\Re Z(s+iy)\le Z(s)$ keeps the energy shift favorable, $(0.064-0.033)(1-s)\ge 0$, and the rational drop alone is at least $a_0 d_1^2/((d_1+0.025)(1+(d_1+0.025)^2))>0.60(\log m)/m$ (\texttt{reflected\_near}).

When $u>0$, continue vertically only to $s\pm iY_1$, return horizontally to $1\pm iY_1$, and proceed vertically along $\Re w=1$ to $1\pm iY$ (Figure~\ref{fig:contours}(b)), staying clear of the pole $1+d_1$ since $b<d_1/2$ and $b^2+Y_1^2<0.04^2$. For $0\le v\le u$ with $x=Q_r(1+u)\le q$ fixed (and $x\ge Q_r(1)$), the real Taylor expansion of \eqref{eq:refl-local} (using $P'Z'\ge -1.8v$ and $Z''\ge 2.58$) gives
\begin{equation}\label{eq:refl-horiz}
\begin{aligned}
 \tau-0.524 b^2&\le P(1+v)-x\le\frac{0.001342-r-a_0}{T},\\
 \frac{\phi_x(1+v)-\Re\phi_x(1+v+iy)}{y^2}&\ge -0.9v+1.29(\tau-0.524 b^2)-0.65 y^2\\
 &\qquad+\frac{a_0 d_1^2}{(d_1-v)((d_1-v)^2+y^2)}.
\end{aligned}
\end{equation}
Putting $C_{\mathrm{rise}}=3.1(0.001342-r-a_0)/T+0.014 b$ and integrating the second derivative with stationarity at $1+u$ (using $P'Z'\le -1.5w$ at $1+w$ and extending the positive integrand from $u$ to $b$) bounds the real rise along $[1+v,1+u]$ by
\begin{align*}
 \phi_x(1+v)-\phi_x(1+u)
 &\le\int_v^b(w-v)\Bigl(-1.5w+C_{\mathrm{rise}}+\frac{2j_0(w)}{d_1-w}\Bigr)\dd w\\
 &=(b-v)^2\left(\frac{C_{\mathrm{rise}}}{2}-\frac{2b+v}{4}+\frac{a_0 d_1^2}{(d_1-v)(d_1-b)^2}\right).
\end{align*}
Subtracting this rise from $Y_1^2$ times the right-hand side of \eqref{eq:refl-horiz} at $y=Y_1$ leaves a net drop exceeding $0.60(\log m)/m$ along the entire short horizontal segment. On $[y_0,Y_1]$ along $\Re w=s$, the lower bound for $\Delta$ in \eqref{eq:refl-local} is concave in $y^2$ and dominates \eqref{eq:refl-horiz} at $y=Y_1$, so the two endpoints suffice. Along $\Re w=1$ ($Y_1\le|y|\le Y$), the real phase is $\log A(y)-xA(y)-a_0 d_1 y^2/(d_1^2+y^2)$, which is nonincreasing in $|y|$ since $x\le p$. The long horizontal return at height $\pm Y$ drops by $>0.015$ as in Section~\ref{subsec:ordinary-saddle}.

\emph{Rational certification.} For each row of Table~\ref{tab:full-params}, partition each of $[-0.025,0]$ and $[0,b]$ into $256$ equal subintervals $[v,w]$. Set $\widetilde j(t)=j_0(t)/(d_1-t)$, $y_-=\min(0.013,0.35(d_1-w))$, $y_+=\min(0.013,0.35(d_1-v))$, and $(k,h_{\mathrm{sin}})=(1.47,0.00133)$ on $[-0.025,0]$ and $(1.8,0.00134)$ on $[0,b]$. For $u\le0$, the estimates $P'(1+u)\ge -u$,
$Z'(1+u)\ge T-3|u|$ and $H_1\pi^2|\sin(\pi s)|\le0.014|u|$
give the coefficient $1.47$. For $u\ge0$ the sine helps and
$P'Z'\ge-1.8u$. On both ranges $Z''>2.1$ by the Taylor estimate
at $1$. Thus $c\ge c_-:=-kw+2\widetilde j(v)+2.1(h_{\mathrm{sin}}-r-j_0(w))/1.7$ and $c\le 1.7\cdot 0.043\,\ind_{w\le 0}+3.1\cdot 0.003+0.014\cdot 0.025+2\widetilde j(w)$. Putting $\mathcal R_{\mathrm{loc}}=0.65 y_+^2+\widetilde j(w)y_+^2/((d_1-w)^2+y_+^2)$, \texttt{reflected\_near} certifies on every subinterval that $h_{\mathrm{sin}}>r+j_0(w)$, $c_->0.01$, the upper curvature bound is $<0.2$,
\begin{gather*}
 \mathcal R_{\mathrm{loc}}<\frac{c_-}{10},\qquad
 \Bigl(0.38+\frac{\widetilde j(w)}{d_1-w}\Bigr)^2<0.13^2 m c_-^3,\\
 m c_- y_-^2>4,\qquad
 m\Bigl(\frac{c_-}{2}-\mathcal R_{\mathrm{loc}}\Bigr)y_-^2>0.60\log m,
\end{gather*}
and for every right subinterval that the lower bound at $Y_1$ in \eqref{eq:refl-horiz} (linear term at $w$, rational term at $v$) minus the rise bound (polynomial terms at $v$, rational denominator at $w$) exceeds $0.60(\log m)/m$; monotonicity of $(\log m)/m$ extends these checks to all $m\ge m_{\min}$.

Off $|y|\le y_0$, the normalized integrand has modulus $\le m^{-0.60}$ along a contour of length $<1$ in $|dw|/(2\pi)$. On $|z|\le 2$, the normalized integrand has positive real part, $\ge 0.54$ on $|z|\le 1$, and the remaining Taylor tail costs at most $2e^{-1.6}/1.6<0.26$. Thus $e^{-m A_x^r}K^r(x)$ lies between $(1.08-0.26)/(2\pi\sqrt{0.2m})-m^{-0.60}>0.01/\sqrt{m}$ and $\sqrt{\pi/0.4}/(2\pi\sqrt{0.01m})+m^{-0.60}<5/\sqrt{m}$, completing \eqref{eq:saddle-summary}.

%======================================================================
\section{Lattice Comparison and Geometric Consequences}\label{sec:comparison}
%======================================================================

\subsection{Crossing interval and comparison of low terms}\label{subsec:crossing-low}

Throughout Section~\ref{sec:comparison}, set $R_0=r-\Delta_0$ and define the combined error allowance
\[
 E_J=e^{-m L_0}W_J+\sqrt{m}\,e^{-m R_0}W_{J^*}.
\]
In the setting of Section~\ref{subsec:return-path}, let $\nu$ be the dual radial signed measure defined by
\[
 G(z):=\int e^{-mzx}\dd\nu(x)=z^{-m}\bigl(f(1/z)+h(1/z)\bigr).
\]
For a single translate $J+y$, Poisson summation places atoms at $X(w)$ ($w\in J^*$) with weights $\kappa_{J^*}\cos(2\pi\langle w,y\rangle)$; for a centered cosine weight $\cos(2\pi\langle v,y\rangle)$ on $J$, Poisson produces the positive radial measure of $J^*+y$ with multiplier $\kappa_{J^*}$ (and negating $y$ gives the same radial measure), extending linearly to the permitted trigonometric weights. Let $\rho$ be the atomic measure of the removed low terms in $h$ ($X<q$), including their weights and $\kappa_J$.

\begin{lemma}[Crossing-interval lower bound]\label{lem:crossing}
For every row of Table~\ref{tab:full-params} and every $x\in[x_c,q]$,
\begin{equation}\label{eq:crossing-bound}
 A_x^r+1+\log x\ge -\Delta_0.
\end{equation}
\end{lemma}

\begin{proof}
Set $c_0=p-x_c=0.0011$ and $w_0=(Tc_0)^2/(2(1-Tc_0))$. At $w=1$, $D(1)-xZ(1)+1+\log x=\log(Tx)+1-Tx\ge -w_0$. If $s_x^r=1+u\ge 1$, then $P(1+v)\ge p-0.524 b^2>q\ge x$ for $v\in[0,u]$, so the untilted phase increases from $1$ to $s_x^r$, while the tilt costs at most $0.001342 b$. If $s_x^r=1-v<1$, then $v\le 0.04$ because
\[
 p-Q_r(0.96)\ge\frac{\pi}{6}(0.04)^2+\frac{\pi H_1(1-(0.04\pi)^2/2)-r-j_0(-0.04)}{1.7}>c_0.
\]
Integrating $(P-x)Z'$ from $1$ to $1-v$ using $p-P(1-t)\ge\pi t^2/6$, $T-0.12\le Z'(1-t)\le T$, and $H_1\sin(\pi v)\ge 0.001337 v$ gives the lower bound $-w_0-\lambda v+0.25 v^3-0.04 a_0 d_1/(d_1+0.04)$ with $\lambda=Tc_0-0.001337+r$. Minimizing $-\lambda v+0.25 v^3$ over $v\ge 0$ yields $-\frac{2}{3}\lambda\sqrt{\lambda/0.75}$. Every row of Table~\ref{tab:full-params} satisfies (\texttt{row\_check})
\[
 w_0+\max\left\{0.001342 b,\ \frac{2}{3}\lambda\sqrt{\frac{\lambda}{0.75}}+\frac{0.04 a_0 d_1}{d_1+0.04}\right\}<\Delta_0,
\]
proving \eqref{eq:crossing-bound}.
\end{proof}

By \eqref{eq:Z-identities} we have the analytic identity
\begin{equation}\label{eq:cauchy-id}
 \mathcal H(w)=e^{m(D(w)+\Psi(w))}G(Z(w))-e^{m(D(1-w)+\Psi(w))}h(Z(1-w)).
\end{equation}
Apply Cauchy's theorem to $\mathcal H(w)$ around the bent contour of Section~\ref{subsec:return-path}. All original integrals on the compact contour admit termwise summation by real Gaussian domination, and the removed sum $h$ is finite. Along the right edge $w=1+iy$ ($|y|\le Y$), changing variables $w\mapsto 1-w$ turns the second term into $-\int_{x<q}K^r\dd\rho$. In the first term, the high-energy portion $x\ge x_c$ is bounded absolutely at each height $y$ by combining \eqref{eq:boundary-Z}, \eqref{eq:return-bound}, and the coefficient-sum bound $2$: the real exponential is at most $e^{-mr}A(y)^m e^{-mxA(y)}$; for $x\ge q$ this contributes at most $2e^{-mr}M_{J^*}$ (taking $\alpha=A(y)$), and for $x_c\le x<q$, $\log A-xA\le -1-\log x$ together with \eqref{eq:crossing-bound} and \eqref{eq:W-def} contributes at most $2\sqrt{m}\,e^{-m R_0}\alpha_{J^*}$. Their sum is at most $4\sqrt{m}\,e^{-m R_0}W_{J^*}$ at every height $|y|\le Y$ (length $Y/\pi<0.4$ in $|dw|/(2\pi)$). Together with Proposition~\ref{prop:return-path} (length $<1$ on the return path), Cauchy's theorem yields
\begin{equation}\label{eq:low-comparison}
 \boxed{\displaystyle
 \left|\int_{x<x_c}K\dd\nu-\int_{x<q}K^r\dd\rho\right|\le 10 E_J,}
\end{equation}
and the same inequality holds with $J$ and $J^*$ interchanged. In particular, for any single translate $J+y$, $\rho$ is nonnegative while $\nu$ has weights of modulus $\le 1$ (times $\kappa_{J^*}$), so \eqref{eq:saddle-summary} and \eqref{eq:low-comparison} give
\begin{equation}\label{eq:alpha-bound}
 \alpha_J\le 500\beta_{J^*}+1000 E_J.
\end{equation}

\subsection{Cauchy reconstruction of real Gaussian sums}\label{subsec:reconstruction}

The integral comparison already controls $\alpha_J$. The remaining
quantity $M_J$ is a supremum over the Gaussian parameter. We recover
a single value of that parameter by inserting a Cauchy kernel. Its
pole may cross either saddle path. The sign of the reflected residue
is the reason for reconstructing a translate with positive weights.

Continue with a single translate $J+y$, and take $u'\in[-0.0015,0.6]$ and $t=1/Z(u')$. By \eqref{eq:cauchy-id} and \eqref{eq:real-prefactor},
\begin{equation}\label{eq:H-at-u}
 \mathcal H(u')=e^{m(D(u')+\Psi(u'))}t^m f(t),\qquad e^{m(D(u')+\Psi(u'))}\ge e^{-m\mathcal B}.
\end{equation}
Because $Z(-0.0015)\le p-0.63\cdot 0.0015<q$, the interval $t\in[t_2,1/Z(-0.0015)]$ with $t_2=1/Z(0.6)$ covers $[t_2,1/q]$.

Apply Cauchy's integral formula $\mathcal H(u')=\frac{1}{2\pi i}\oint\frac{\mathcal H(w)}{w-u'}\dd w$ on the bent contour:
\begin{itemize}
\item \emph{Return path and right-edge high part.} On the return path (length $<1$ in $|dw|/(2\pi)$), $|w-u'|\ge\min(u_0-0.0015,d_1,Y)>0.001$ (checked in \texttt{row\_check}), so Proposition~\ref{prop:return-path} bounds the return-path integral by $\frac{2}{0.001}e^{-m L_0}W_J=2000 e^{-m L_0}W_J$. On the right edge $\Re w=1$ (length $Y/\pi<0.4$), $|w-u'|\ge 1-0.6=0.4$, so the high-energy part ($x\ge x_c$) contributes at most $\frac{0.4}{0.4}\cdot 4\sqrt{m}\,e^{-m R_0}W_{J^*}=4\sqrt{m}\,e^{-m R_0}W_{J^*}$. Together, these two pieces cost at most $2000 E_J<3000 E_J$ before dividing by the prefactor.
\item \emph{Moved low terms.} For each ordinary low term ($x<x_c$), deform the upward integral along $\Re w=1$ with kernel $(w-u')^{-1}$ to its saddle path of Section~\ref{subsec:ordinary-saddle}; for each reflected low term ($x<q$), substituting $v=1-w$ reverses the limits and cancels $\dd w=-\dd v$, yielding the upward integral $\frac{1}{2\pi i}\int_{-iY}^{iY}\frac{e^{m\phi_x(v)}}{1-v-u'}\dd v$ (before the minus sign in \eqref{eq:cauchy-id}), which we deform from $\Re v=0$ to its saddle path of Sections~\ref{subsec:ordinary-saddle}--\ref{subsec:reflected-saddle}. Shift the central piece $|\Im w|\le 0.001$ horizontally by $1/m^2$ away from the pole with short horizontal connectors: at equality, shift to the right in $w$ when $\sigma_x=u'$ and to the left in $v$ (equivalently, to the right in $w$) when $s_x^r=1-u'$, so equality never crosses the pole. By the derivative bounds of Sections~\ref{subsec:return-path}--\ref{subsec:reflected-saddle}, $m\Re\varphi_x$ changes by at most $100/m$, contributing a factor $\le e$. Since the kernel is bounded by $\min(m^2,1/|\Im w|)$ along vertical segments (giving $\frac{e}{2\pi}\int_{-Y}^Y\min(m^2,1/|y|)\dd y\le\frac{e}{2\pi}(6+4\log m)$) and the short horizontal segments of Section~\ref{subsec:reflected-saddle} have length $\le 2b$ at height $Y_1$, the non-residue integral of each low term is bounded by $100\log m$ times its saddle exponential (\texttt{coupled\_constants}).
\item \emph{Residues.} An ordinary low term yields a residue only when $\sigma_x<u'$ (moving the upward vertical left across $u'$ adds $+1$ times the residue); after dividing by $e^{m(D(u')+\Psi(u'))}$ its unit-weight contribution is $e^{-mxZ(u')}\le e^{-mxZ(\sigma_x)}\le e^{m(A_x+\mathcal B)}$ by monotonicity of $Z$ and \eqref{eq:real-prefactor}. For a reflected low term, the kernel $(1-v-u')^{-1}$ has residue $-e^{m\phi_x(1-u')}$ at $v=1-u'$; shifting the upward vertical $\Re v=0$ rightward across $v=1-u'$ (when $s_x^r>1-u'$) subtracts that residue, producing a positive contribution $+e^{m\phi_x(1-u')}$ \emph{before} the minus sign in \eqref{eq:cauchy-id} (since single-translate weights are positive), which enters with a negative sign and is discarded in an upper bound on $t^m f(t)$.
\item \emph{Small and large parameters.} For $t\ge 1/q$, $t^m f(t)$ is nonincreasing termwise because $X(v)\ge q$ throughout $f$. For $t\le t_2=1/Z(0.6)$, Poisson gives $t^m f(t)\le G(1/t)$. Dual atoms with $x\le 0.1$ satisfy $\sigma_x<0.6$ (since $P_\Psi(0.6)>0.1$), so $e^{-mx/t}\le e^{-mxZ(0.6)}\le e^{m(A_x+\mathcal B)}$ as above. Dual atoms with $x>0.1$ satisfy $x/t-x\ge x(Z(0.6)-1)>0.001$ (since $Z(0.6)>1.01$), so \eqref{eq:theta-W-bound} bounds their sum by $2\sqrt{m}\,e^{-0.00084 m}W_{J^*}$. Because $0.001-0.00016=0.00084>R_0+(\log m+10)/m$ in every row (\texttt{row\_check}), this small-parameter high-energy tail satisfies $2\sqrt{m}\,e^{-0.00084 m}W_{J^*}\le 2e^{-10}m^{-1/2}e^{-m R_0}W_{J^*}<E_J$.
\end{itemize}
The residue bound costs at most $\sqrt m\,\beta_{J^*}$ after
removing the common factor $e^{m\mathcal B}$. The moved integrals
cost at most $100\sqrt m\log m\,(\alpha_J+\beta_{J^*})$ in the same
units. Taking the supremum, with slack in the error term, gives
\begin{equation}\label{eq:master-comparison}
\begin{aligned}
 M_J&\le e^{m\mathcal B}\Bigl(30000 E_J+101\sqrt{m}\log m\,(\alpha_J+\beta_{J^*})\Bigr),\\
 W_J&\le 180000\sqrt{m}\log m\,e^{m\mathcal B}\bigl(E_J+\beta_{J^*}\bigr).
\end{aligned}
\end{equation}
Indeed, substituting \eqref{eq:alpha-bound} into the first line gives $\alpha_J+\beta_{J^*}\le 501\beta_{J^*}+1000 E_J$, so $M_J\le e^{m\mathcal B}\sqrt{m}\log m\bigl((101000+30000)E_J+50601\beta_{J^*}\bigr)\le 180000\sqrt{m}\log m\,e^{m\mathcal B}(E_J+\beta_{J^*})$ (which also exceeds \eqref{eq:alpha-bound}).

\subsection{Proof of Theorems~\ref{thm:main} and~\ref{thm:third}}\label{subsec:proof-thm1}

Set
\[
 K_m=10^9\sqrt{m}\log m,\qquad
 C_m=\mathcal B+\frac{\log(4 K_m\sqrt{m})}{m},\qquad
 \sigma_0=0.78 r+\frac{a_0 d_1^2}{0.11+d_1}.
\]
Every row of Table~\ref{tab:full-params} satisfies at $m=m_{\min}$ (hence for all $m\ge m_{\min}$ by monotonicity of $(\log m)/m$ and $(\log\log m)/m$, checked in \texttt{row\_check})
\begin{equation}\label{eq:row-absorption}
 K_m e^{-m(L_0-\mathcal B)}<\frac{1}{4},\qquad
 R_0-\sigma_0>2 C_m,\qquad
 R_0-2 C_m>0.000077.
\end{equation}
Whenever $\beta_{J^*}\le 4000 E_J+V$ with $V\ge 0$, \eqref{eq:master-comparison} and $180000\cdot 4001<10^9$ give $W_J\le K_m e^{m\mathcal B}(E_J+V)$. Substituting $E_J=e^{-m L_0}W_J+\sqrt{m}\,e^{-m R_0}W_{J^*}$, absorbing the $W_J$ term on the left by the first inequality of \eqref{eq:row-absorption} (so $\frac{3}{4}W_J\le K_m\sqrt{m}\,e^{m\mathcal B}(e^{-m R_0}W_{J^*}+V/\sqrt{m})$), and using $4 K_m\sqrt{m}\,e^{m\mathcal B}=e^{m C_m}$ yields
\begin{equation}\label{eq:bootstrap}
 W_J\le\frac{1}{2}e^{m C_m}\bigl(e^{-m R_0}W_{J^*}+V\bigr).
\end{equation}

\emph{1. All complementary successive minima.} Suppose by contradiction that $\lambda_j(L)\lambda_{n-j+1}(L^*)\ge r_*^2$ for some $1\le j\le n$. Reciprocal scaling yields a dual pair $(J,J^*)$ with $\lambda_j(J)\ge r_*$ and $\lambda_{n-j+1}(J^*)\ge r_*$. The spans of $\{v\in J:X(v)<q\}$ and $\{w\in J^*:X(w)<q\}$ have dimensions at most $j-1$ and $n-j$, hence possess a common unit perpendicular $u\in\R^n$. On $J$, apply \eqref{eq:low-comparison} with the nonnegative weight $1-\cos(\pi\langle u,v\rangle)$: every low vector in $J$ is orthogonal to $u$, so the removed sum $\rho$ vanishes identically. On $J^*$, the dual signed measure is the centered measure minus the translate by $u/2$. If $X(w+u/2)<x_c$, then
\[
 X(w)\le x_c+\sqrt{\frac{2}{m}}+\frac{\pi}{4m}<q
\]
(checked in \texttt{row\_check}), so $w\perp u$ and $X(w+u/2)=X(w)+\delta_m$ where $\delta_m:=\pi/(4m)$, and the same identity holds for every $w\in J^*$ with $X(w)<x_c$. Thus \eqref{eq:low-comparison} gives
\[
 \Bigl\langle\ind_{X<x_c}\bigl(K(X)-\ind_{X+\delta_m<x_c}K(X+\delta_m)\bigr)\Bigr\rangle_{J^*}\le 10 E_J.
\]
Each summand is at least $0.01 m^{-1/2}e^{m A_X}$—by the first line of \eqref{eq:saddle-summary} when $X+\delta_m\ge x_c$, and by the second line of \eqref{eq:saddle-summary} when $X+\delta_m<x_c$—whence $\beta_{J^*}\le 1000 E_J$. Applying \eqref{eq:bootstrap} with $V=0$ gives $W_J\le\frac{1}{2}e^{m(C_m-R_0)}W_{J^*}$, and exchanging $J$ with $J^*$ yields $W_{J^*}\le\frac{1}{2}e^{m(C_m-R_0)}W_J$, contradicting $W_J,W_{J^*}>0$ and $R_0>C_m$.

\emph{2. Phase separation and covering.}
Scale $L$ and $t$ by the same positive factor so that the scaled
point $t_0$ is at distance $r_*$ from the scaled lattice, denoted
here by $J^*$. Write $J$ for its dual. Thus $X\ge q$ on
$J^*+t_0$. Put
\[
 \theta=2\cdot10^{-9},\qquad \varepsilon=e^{-\theta m}/40,
 \qquad z_w=\cos(2\pi\langle w,t_0\rangle).
\]
Suppose that every $w\in J$ with $X(w)<q$ has phase distance at
most $1/3-\varepsilon/5$. Since $2\pi\sin(2\pi v)>5$ for
$1/3-1/200\le v\le1/3$, we have $z_w\ge-1/2+\varepsilon$ on
this whole set.

To exploit the hole at $t_0$, we want a cosine polynomial that is
nonnegative on the allowed phases and has a negative constant
coefficient. The other coefficients may be negative except at the
frequency corresponding to the hole. The two endpoints of the
allowed cosine interval give the polynomial
\[
 (1-z_w)(z_w+1/2-\varepsilon)
 =-\varepsilon+(1/2+\varepsilon)z_w
      -\tfrac12\cos(4\pi\langle w,t_0\rangle).
\]
The absolute coefficient sum is $1+2\varepsilon<2$.
In \eqref{eq:low-comparison} the reflected integral on $J$ is
nonnegative. On the dual side the translate by $t_0$ contributes
nothing, and the translate by $2t_0$ contributes a nonpositive
quantity. The centered term therefore gives
\begin{equation}\label{eq:inhom-dir1}
 \varepsilon\bigl\langle\ind_{X<x_c}K(X)\bigr\rangle_{J^*}
 \le 10 E_J,\qquad \beta_{J^*}\le 1000 E_J/\varepsilon .
\end{equation}

In the reverse direction, apply \eqref{eq:low-comparison} to
the translate $J^*+t_0$. Its low part vanishes, giving
\[
 \left|\bigl\langle\ind_{X<x_c}z_w K(X)\bigr\rangle_J\right|\le 10E_{J^*}.
\]
The cosine can now be negative. For $X(w)<q/4$, however,
$z_{2w}=2z_w^2-1\ge-1/2+\varepsilon$ and
$z_w\ge-1/2+\varepsilon$, hence $z_w>1/2$.
For $q/4\le x<x_c$ we have $0.11<s_x^r\le\sigma_x$, since
$P(0.11)+0.0027<q/4$ and $(\Psi^r)'(s)>\Psi'(s)$.
Minimization of $\Phi_x$ at $\sigma_x$ gives
\[
 A_x-A_x^r\le \Psi(s_x^r)-\Psi^r(s_x^r)
 =r(1-2s_x^r)+a_0d_1^2
 \left(\frac1{d_1+s_x^r}-\frac1{d_1+1-s_x^r}\right)\le\sigma_0.
\]
Thus the contribution of this latter range to $\beta_J$ is at most
$e^{m\sigma_0}W_J$. Its negative contribution to the cosine sum
has magnitude at most $(5/2)e^{m\sigma_0}W_J$ by
\eqref{eq:saddle-summary}. Applying the lower bound there on
$X<q/4$ gives
\[
 \beta_J\le2000E_{J^*}+501e^{m\sigma_0}W_J,\qquad
 W_{J^*}\le251e^{m(C_m+\sigma_0)}W_J
\]
by \eqref{eq:bootstrap}.

For the forward direction we keep the first line of
\eqref{eq:master-comparison}. By \eqref{eq:alpha-bound} and
\eqref{eq:inhom-dir1},
\[
 W_J\le \tfrac52 K_m e^{m(\mathcal B+\theta)} E_J,
\]
since $30000+101(1000+501\cdot40000)<2.5\cdot10^9$
and this coefficient also covers $\alpha_J$.
For each row we use the two scalar estimates
\begin{equation}\label{eq:phase-cost}
 K_m e^{-m(L_0-\mathcal B-\theta)}<1/10,\qquad
 m(R_0-\sigma_0-2C_m-\theta)>10 .
\end{equation}
They hold at $m_{\min}$ by rational bounds on logarithms
(\texttt{row\_check}). The first persists because
$(\log(10 K_m))/m$ decreases. The second persists since $C_m$
decreases. Substituting $E_J$ and moving the term in $W_J$ to the
left now gives
\[
 W_J\le \tfrac{10}{3}K_m\sqrt m\,e^{m(\mathcal B+\theta-R_0)}W_{J^*}
 \le e^{m(C_m+\theta-R_0)}W_{J^*}.
\]
The two directions imply $W_J\le251e^{-10}W_J$, which contradicts
$W_J>0$. Scaling back preserves the phase and the product, proving
\eqref{eq:third} and hence \eqref{eq:thm1-phase}. Taking $t$ at
maximum distance $\mu(L)$ from $L$ gives the covering bound.

\emph{3. Universal Gaussian tail and uniform smoothing.} Assume $\lambda_1(J)\ge r_*$ and take $\kappa_J=1$. Then $\beta_J=m^{-1/2}e^{m A_0}\le 1$ (since $A_0\le\Phi_0(0)=0$), while the only removed term of the centered Gaussian on $J$ is $v=0$. Because $\phi_0'(s)=Z'(s)Q_r(s)$ changes sign from negative to positive at its unique real minimum $s_0^r\in[-0.0015,0.975]$ (Lemma~\ref{lem:tilted-descent}), we have
\[
 A_0^r=\phi_0(s_0^r)\le\phi_0(0)=D(0)+\Psi(1)=-r-\frac{a_0 d_1}{1+d_1}\le -r
\]
(noting that $\phi_0(1)=D(1)+\Psi(0)=\log T>0$). By \eqref{eq:saddle-summary} and \eqref{eq:low-comparison}, $\beta_{J^*}\le 1000 E_J+500 m^{-1/2}e^{-mr}$. Applying \eqref{eq:bootstrap} in both directions (using $500<\sqrt{m}$ and $e^{-mr}\le e^{-m R_0}$) yields
\[
 W_J\le\frac{1}{2}e^{m(C_m-R_0)}(W_{J^*}+1),\qquad
 W_{J^*}\le\frac{1}{2}e^{m C_m}(e^{-m R_0}W_J+1).
\]
Substituting the second bound into the first gives $(1-\frac{1}{4}e^{m(2C_m-2R_0)})W_J\le\frac{1}{2}e^{m(C_m-R_0)}(1+\frac{1}{2}e^{m C_m})\le\frac{3}{4}e^{m(2C_m-R_0)}$, hence $W_J\le e^{m(2C_m-R_0)}$. By the third inequality of \eqref{eq:row-absorption},
\begin{equation}\label{eq:universal-gauss}
 \boxed{\displaystyle
 \sup_{\alpha>0}\alpha^m\sum_{v\in J\setminus\{0\}}e^{-\pi\alpha|v|^2}\le W_J\le e^{-0.000077 m}\qquad(\lambda_1(J)\ge r_*).}
\end{equation}
Evaluating \eqref{eq:universal-gauss} at $\alpha=1$ for $J=(r_*/\lambda_1(L^*))L^*$ gives $\eta_\delta(L)\lambda_1(L^*)\le r_*=\sqrt{nq/(2\pi)}$ for every $\delta\ge e^{-0.0000385 n}$, and $\sqrt{1-x}<1-x/2$ ($0<x<1$) gives $\sqrt{q/(2\pi)}<\pi^{-1}-\tau/4$. This completes the proof of Theorem~\ref{thm:main}.

\subsection{Proof of Corollary~\ref{cor:geometric}}\label{subsec:proof-cor1}

Let $n\ge n_{\min}$ for a chosen row of Table~\ref{tab:main-rows}, and keep $s_0=0.000077$, $\bar q=q e^{-s_0}$.

\emph{(a) Hermite and ball counts.} Scale $L'$ to $J=(r_*/\lambda_1(L'))L'$. By \eqref{eq:universal-gauss}, $W_J\le e^{-s_0 m}$. Letting $\alpha\downarrow 0$ in \eqref{eq:universal-gauss} gives $(\det J)^{-1}\le W_J$ by Poisson summation, i.e., $\lambda_1(L')^2/(\det L')^{2/n}\le r_*^2 e^{-s_0}=n\bar q/(2\pi)$, proving the Hermite bound. For centered ball counts, taking $\alpha=1/(qt^2)$ in \eqref{eq:universal-gauss} gives $N_{L'}(t)\le (qt^2)^m e^m W_J\le(e\bar q t^2)^m$, proving the second line of \eqref{eq:cor-hermite-counts}. For any translate $J+z'$ and $t\ge 1$, the points with $X\ge q$ are counted by the same Gaussian bound $(eqt^2)^m e^{-s_0 m}$, while for $X<q$ we have $(A_x^r)'=-Z(s_x^r)<0$, so $A_X^r\ge A_q^r\ge -1-\log q-\Delta_0$ by \eqref{eq:crossing-bound}; hence the low count is at most $\sqrt{m}\,W_J(eq)^m e^{m\Delta_0}$. Adding the two counts and using $1+\sqrt{m}\,e^{m\Delta_0}\le e^{0.000021 m}$ (verified for all seven rows in \texttt{row\_check}, noting $s_0-0.000021=0.000056=2\cdot 0.000028$) proves the third line of \eqref{eq:cor-hermite-counts}. The decimal comparisons are checked by \texttt{error\_curve}.

\emph{(b) All-regimes smoothing.} Scale $L^*$ to $J=(r_*/\lambda_1(L^*))L^*$ and put $S(\alpha)=\sum_{0\ne v\in J}e^{-\pi\alpha|v|^2}$. For any $0<\beta\le\alpha$, every nonzero $v\in J$ satisfies $X(v)\ge q$, so \eqref{eq:universal-gauss} gives
\[
 S(\alpha)\le e^{-mq(\alpha-\beta)}S(\beta)\le e^{-m(s_0+\log\beta+q(\alpha-\beta))}.
\]
Set $\alpha=U(\log\bar q+2\gamma)/q$ and $\beta=\min(\alpha,1/q)$. If $\log\bar q+2\gamma\le 0$, then $\alpha=\beta=\bar q e^{2\gamma}/q=e^{-s_0+2\gamma}$, giving $s_0+\log\beta+q(\alpha-\beta)=2\gamma$; if $\log\bar q+2\gamma>0$, then $\beta=1/q$ and $q(\alpha-\beta)=\log\bar q+2\gamma$, giving $s_0-\log q+\log\bar q+2\gamma=2\gamma$. In either branch $S(\alpha)\le e^{-2m\gamma}=\delta$, so $\eta_\delta(L)\lambda_1(L^*)\le\sqrt{\alpha}\,r_*=\sqrt{nU(\log\bar q+2\gamma)/(2\pi)}$, proving \eqref{eq:cor-smoothing-curve}. The numerical evaluations at $\log(1/\delta)=o(n)$ and $\delta=2^{-n}$ are certified in \texttt{error\_curve}.

\emph{(c) Minkowski dual product, determinant transference, and all-$k$ Rankin invariants.} Choosing independent vectors successively at the minima is possible
because the spans of the closed balls are nested. Thus $d_k(L)\le\prod_{j=1}^k\lambda_j(L)\le\lambda_k(L)^k$ by Hadamard's inequality. Multiplying the paired inequalities in
Theorem~\ref{thm:main} permutes the dual factors, and its $j=k$
case bounds the determinant product. This gives \eqref{eq:cor-mink-det}. For Rankin's invariant, take a shortest vector $v\in L$ (necessarily primitive) and project $L$ orthogonally to $L'\subset v^\perp$, which has covolume $\det L/|v|$; lifting a minimizing rank-$(k-1)$ sublattice of $L'$ and adjoining $v$ yields the classical inequality $\gamma_{n,k}\le\gamma_n^{(n-k)/(n-1)}\gamma_{n-1,k-1}$ for $k>1$ (with base case $\gamma_{n,1}=\gamma_n$). Iterating $k$ times when $n-k+1\ge n_{\min}$ and inserting the Hermite bound $\gamma_{n-j}\le(n-j)\bar q/(2\pi)$ gives
\[
 (d_k(L)d_k(L^*))^{1/k}\le\gamma_{n,k}^{1/k}
 \le\prod_{j=0}^{k-1}\left(\frac{(n-j)\bar q}{2\pi}\right)^{\frac{n-k}{k(n-j-1)}}
 \le\frac{n\bar q}{2\pi},
\]
since every base $(n-j)\bar q/(2\pi)>1$ and every exponent $\frac{n-k}{k(n-j-1)}\le\frac{1}{k}$, proving \eqref{eq:cor-rankin-half}. A minimizing sublattice is primitive, since saturation divides its
covolume by the index. For a primitive $S$, extend a basis of $S$ to
one of $L$. The projections of the remaining vectors to
$\operatorname{span}(S)^\perp$ have covolume $\det L/\det S$,
and their dual basis spans the annihilator. Thus the annihilator of a primitive rank-$k$ sublattice $S\subset L$ in $L^*$ has rank $n-k$ and covolume $(\det S)/(\det L)$, whence $\gamma_{n,k}=\gamma_{n,n-k}$. Whenever $n\ge 2n_{\min}-2$, for every $1\le k\le n-1$ the index $k_*=\min(k,n-k)\le\lfloor n/2\rfloor$ satisfies $n-k_*+1\ge\lceil n/2\rceil+1\ge n_{\min}$, so raising the bound for $\gamma_{n,k_*}^{1/k_*}$ in \eqref{eq:cor-rankin-half} to the power $k_*/k$ gives
\[
 (d_k(L)d_k(L^*))^{1/k}\le\gamma_{n,k}^{1/k}=\gamma_{n,k_*}^{1/k}
 \le\prod_{j=0}^{k_*-1}\left(\frac{(n-j)\bar q}{2\pi}\right)^{\frac{n-k_*}{k(n-j-1)}}
 \le\left(\frac{n\bar q}{2\pi}\right)^{k_*/k}\le\frac{n\bar q}{2\pi},
\]
because for every $0\le j\le k_*-1$ we have $n-j-1\ge n-k_*$ when $k_*=k$ (exponent $\le 1/k$) and $n-j-1\ge k=n-k_*$ when $k_*=n-k$ (exponent $=1/(n-j-1)\le 1/k$). This establishes \eqref{eq:cor-rankin-allk} simultaneously for all $1\le k\le n-1$.

\subsection{Two Poisson identities for positive and signed Fourier fixed points}\label{subsec:poisson-ids}

We record two short identities used in Sections~\ref{sec:mellin}, \ref{sec:airy}, and~\ref{sec:asymmetric}. Let $d=\det L$.

\begin{lemma}[Positive-kernel shift--modulation test]\label{lem:pos-test}
Let $F=\widehat F\ge 0$ be radial with $F(0)>0$, continuous, and decaying as $O((1+|v|)^{-n-\epsilon_n})$ for some $\epsilon_n>0$, and put $\Sigma=d\sum_{v\in L}F(v)=\sum_{w\in L^*}F(w)$. If a unit vector $u\in\R^n$ and $0<a<1$ satisfy
\[
 d\sum_{v\in L,\,\langle u,v\rangle\ne 0}F(v+tu)\le\omega\Sigma,\qquad
 \sum_{w\in L^*,\,\langle u,w\rangle\ne 0}F(w+tu)\le\omega\Sigma\qquad(t\in\{0,a,-a\}),
\]
then with $s=\sin(\pi a^2)$,
\begin{equation}\label{eq:pos-test}
 \omega\ge\frac{s}{1+3s}.
\end{equation}
\end{lemma}

\begin{proof}
By translated Poisson summation and the $t=0$ bounds on the opposite lattice, both shifted sums $d\sum_L F(v+au)$ and $\sum_{L^*}F(w-au)$ are at least $(1-2\omega)\Sigma$. Applying Poisson summation with both translation and modulation gives
\[
 d\sum_{v\in L}e^{2\pi i a\langle u,v\rangle}F(v+au)
 =e^{-2\pi i a^2}\sum_{w\in L^*}e^{2\pi i a\langle u,w\rangle}F(w-au).
\]
Multiplying by $e^{\pi i a^2}$ and taking imaginary parts, every term with $\langle u,v\rangle=0$ has imaginary factor exactly $s=\sin(\pi a^2)$, so the left-hand side is at least $\bigl(s(1-2\omega)-(1+s)\omega\bigr)\Sigma$, while the right-hand side is at most its negative, giving \eqref{eq:pos-test}.
\end{proof}

\begin{lemma}[Directional derivative identity for signed fixed points]\label{lem:deriv-id}
Let $J_0=\widehat J_0$ be a continuous radial function, differentiable for $r>0$, such that both $J_0$ and $r J_0'(r)$ are $O((1+r)^{-n-\epsilon_n})$ for some $\epsilon_n>0$. Then for every unit vector $u\in\R^n$,
\begin{equation}\label{eq:deriv-id}
 d\sum_{0\ne v\in L}\frac{-\langle u,v\rangle^2}{|v|}J_0'(|v|)
 +\sum_{0\ne w\in L^*}\frac{-\langle u,w\rangle^2}{|w|}J_0'(|w|)
 =d\sum_{v\in L}J_0(v).
\end{equation}
\end{lemma}

\begin{proof}
Let $A(s)$ scale the direction $u$ by $e^s$ and fix $u^\perp$. Differentiating $d\sum_{v\in L}J_0(A(s)v)=e^{-s}\sum_{w\in L^*}J_0(A(-s)w)$ at $s=0$ (justified by dominated convergence via the power decay of $J_0$ and $rJ_0'$) yields \eqref{eq:deriv-id}.
\end{proof}

%======================================================================
\section{Explicit All-Rank Transference and Mellin--Fourier Kernels}\label{sec:mellin}
%======================================================================

We now prove Theorem~\ref{thm:allrank} and show that the Mellin--Fourier kernel rate matches the critical profile $B(x)$ locally uniformly. Throughout Sections~\ref{sec:mellin}--\ref{sec:asymmetric}, set $d_0=\sqrt{m/(\pi e)}$ and define the radial logarithmic Mellin transform
\[
 \MT f(z)=\int_{\R}f(d_0 e^y)e^{nzy}\dd y.
\]

The gamma factor in the radial Mellin transform implements Fourier
reflection. Multiplying it by a symmetric function preserves that
reflection, but positivity of the inverse is then a separate question.
We remove the first few poles, estimate the signed inverse on each
half-line, and restore two poles together. The remaining factors
act by positive convolution.

\subsection{A signed density with quantitative half-line estimates}\label{subsec:mellin-halfline}

For $n\ge 500$, retain the parameters $\zeta=(16384/n)^{1/3}\le 16/5$, $k_0=16$, $c=k_0/m=\zeta^3/512$, $b_{\mathrm M}=\zeta/40$, $h_{\mathrm M}=1+b_{\mathrm M}$, $r_{\mathrm M}=\zeta/16$, and $A_{\mathrm M}=1+2b_{\mathrm M}+c+r_{\mathrm M}$ from Theorem~\ref{thm:allrank}. Writing $A=A_{\mathrm M}$ for brevity within Sections~\ref{subsec:mellin-halfline}--\ref{subsec:mellin-tail}, define
\[
 W_A(z)=\Gamma(mz)(m/e)^{-mz}e^{n C_A(z)},\qquad
 M_0(z)=\Gamma(k_0+mz)(m/e)^{-mz}e^{n C_A(z)},\qquad
 \mathcal L=\log M_0.
\]
The potential $C_A$ is holomorphic on $-A<\Re z<A+1$ and symmetric under $z\mapsto 1-z$. For $-1/m\le x\le h_{\mathrm M}$, put $t=x+c$, $Q=A+1-x$, and
\[
 D_x(v)=\frac{v/m}{1-e^{-v/m}}e^{-tv}-\frac{e^{-(A+x)v}+e^{-Qv}}{1+e^{-v}}.
\]
Writing $(\log\Gamma)''(u)=\sum_{j\ge 0}(u+j)^{-2}$ as a Laplace integral and integrating twice along the vertical line $\Re z=x$ yields the two exact identities
\begin{equation}\label{eq:mellin-laplace}
 \sigma^2:=\mathcal L''(x)=m\int_0^\infty D_x(v)\dd v,\qquad
 \log\left|\frac{M_0(x+iy)}{M_0(x)}\right|=-m\int_0^\infty\bigl(1-\cos(yv)\bigr)D_x(v)\frac{\dd v}{v^2}.
\end{equation}
Define
\[
 d_x=\begin{cases}
 A-c, & x<0,\\
 A-c-x, & 0\le x\le 1,\\
 A+1-c-2x, & 1\le x\le h_{\mathrm M},
 \end{cases}
 \qquad \Delta_x=\min(2t,d_x),\quad u_0=t+\frac{\Delta_x}{2},\quad R_x=m\Delta_x.
\]
The subtracted term in $D_x$ is at most $e^{-(t+d_x)v}$ (on $[0,1]$ by convexity $e^{-xv}+e^{-(1-x)v}\le 1+e^{-v}$; outside $[0,1]$ the two exponents differ by at least $1$). Hence $D_x(v)\ge e^{-tv}(1-e^{-\Delta_x v})=\int_t^{t+\Delta_x}v e^{-sv}\dd s>0$, so $\sigma^2>0$. Inserting this bound into \eqref{eq:mellin-laplace} and applying convexity of $s\mapsto\log(1+y^2/s^2)$ yields
\begin{equation}\label{eq:mellin-decay}
 \left|\frac{M_0(x+iy)}{M_0(x)}\right|
 \le\exp\left(-\frac{m}{2}\int_t^{t+\Delta_x}\log\Bigl(1+\frac{y^2}{s^2}\Bigr)\dd s\right)
 \le\left(1+\frac{y^2}{u_0^2}\right)^{-R_x/2}.
\end{equation}
Since $mt\ge 15$ and $m r_{\mathrm M}=512/\zeta^2\ge 50$, we have $R_x\ge 30$; extending the last branch of $d_x$ accordingly, the same estimates extend to $-3/(2m)\le x\le h_{\mathrm M}+r_{\mathrm M}/4$ with $R_x\ge 25$.

Let $K_0(y)=\frac{n}{2\pi}\int_{\R}M_0(x+iv)e^{-n(x+iv)y}\dd v$ be the Mellin inverse of $M_0$ (independent of $x$ on the enlarged strip by \eqref{eq:mellin-decay}), define the standardized real signed density $P_x$ of total mass $1$ by
\[
 P_x(z)\dd z=\frac{e^{nxy}K_0(y)\dd y}{M_0(x)},\qquad z=\frac{ny-\mathcal L'(x)}{\sigma},
\]
and write $\varphi(z)=e^{-z^2/2}/\sqrt{2\pi}$.

\begin{proposition}[Quantitative half-line comparison]\label{prop:halfline}
For every $-1/m\le x\le h_{\mathrm M}$, every sign $\pm$, and every $\rho\ge 0$,
\begin{equation}\label{eq:halfline-bounds}
 \sup_a\left|\int_{-\infty}^a(P_x-\varphi)\right|<0.16,\qquad
 \left|\int_0^\infty e^{-\rho z}\bigl(P_x(\pm z)-\varphi(z)\bigr)\dd z\right|<\min\Bigl(0.16,\,\frac{0.32}{\rho}\Bigr),
\end{equation}
interpreting $0.32/0=+\infty$.
\end{proposition}

\begin{proof}
The characteristic function of $P_x$ at frequency $\sigma y$ is $\chi(y)=e^{-iy\mathcal L'(x)}M_0(x+iy)/M_0(x)$. Using $1\le s/(1-e^{-s})\le 1+s$, we have $|\mathcal L^{(3)}(x+iv)|\le m C_{\mathrm M,3}$, where
\[
 C_{\mathrm M,3}=\frac{1+2/(mt)}{t^2}+\frac{1}{(A+x)^2}+\frac{1}{Q^2}.
\]
Thus $|\log\chi(y)+\sigma^2 y^2/2|\le m C_{\mathrm M,3}|y|^3/6$, while $\log|\chi(y)|\ge -\sigma^2 y^2/2$ by \eqref{eq:mellin-laplace} and $D_x\ge 0$. Interpolating along the segment between the two logarithms and applying \eqref{eq:mellin-decay} gives $|\chi(y)-e^{-\sigma^2 y^2/2}|\le(m C_{\mathrm M,3}/6)|y|^3(1+y^2/u_0^2)^{-R_x/2}$. Fourier inversion divided by frequency (for the cumulative difference) and Laplace multiplication by $(\rho\pm i\sigma y)^{-1}$ (bounded by both $1/|\sigma y|$ and $1/\rho$) reduce \eqref{eq:halfline-bounds} via Beta integrals and $\Gamma(a+3/2)/\Gamma(a)\ge a^{3/2}$ ($a=(R_x-3)/2$) to
\begin{equation}\label{eq:DE-errors}
 \mathcal D:=\frac{m C_{\mathrm M,3}}{6\pi}\frac{\sqrt{\pi/2}\,u_0^3}{(R_x-3)^{3/2}}<0.16,\qquad
 \mathcal E:=\frac{m C_{\mathrm M,3}\sigma}{6\pi}\frac{2u_0^4}{(R_x-2)(R_x-4)}<0.32.
\end{equation}

To certify \eqref{eq:DE-errors} uniformly in exact rational arithmetic, note both the simple variance bound $\sigma^2/m\le 1/t+1/(mt^2)$ and the cancellation-sensitive bound
\begin{equation}\label{eq:var-cancel}
 \frac{\sigma^2}{m}\le\frac{Q-t}{tQ}+\frac{(x-1)_+}{Q^2}+\frac{1}{mt^2},
\end{equation}
which follows from $(1+e^{-(2x-1)v})/(1+e^{-v})\ge 1-(x-1)_+ v$.

If $\Delta_x=2t$, then $t<0.48$ (for $x<0$, $t<c\le 0.064$; for $0\le x\le 1$, $3t\le A\le 1.424$; $x>1$ cannot occur). Here $A+x,Q\ge 1$, $mt\ge 15$, $C_{\mathrm M,3}\le 1.6/t^2$, $R_x=2mt$, and $u_0=2t$; the simple variance bound gives $\mathcal D<0.092$ and $\mathcal E<0.225$.

If $\Delta_x=d_x$, then $x\ge 1/4$ (since $3t\ge A$ on $[0,1]$ gives $x\ge(1+2b_{\mathrm M}+r_{\mathrm M}-2c)/3>1/4$). Set $J_0=d_x/\zeta$, so $R_x=8192 J_0/\zeta^2$ and $m d_x^3=8192 J_0^3$. Partition $0\le\zeta\le 16/5$ into $16$ equal intervals $[l,u]$ with $c_l=l^3/512$, $c_u=u^3/512$, $B_0=9/80$, and partition the second variable in each row below into $4$ equal intervals $[a,a']$:
\begin{center}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lllllll@{}}
\toprule
Second variable & $t_-$ & $Q_-$ & $A_-$ & $J_-$ & $u_+$ & $v_+$ \\
\midrule
$x\in[1/4,1]$ & $\max(1/3,a+c_l)$ & $2+B_0 l+c_l-a'$ & $1+B_0 l+c_l+a$ & $B_0+(1-a')/u$ & $(1+B_0 u+a')/2+c_u$ & $\frac{1-a}{1-a+B_0 l}$ \\
$\frac{x-1}{\zeta}\in[0,1/40]$ & $1+al+c_l$ & $1+(B_0-a')l+c_l$ & $2+(B_0+a)l+c_l$ & $B_0-2a'$ & $1+B_0 u/2+c_u$ & $a'/J_-$ \\
\bottomrule
\end{tabular}}
\end{center}
Setting $R_-=8192 J_-/u^2$, $\iota=u^3/8192$, $C_+=(1+2\iota/t_-)/t_-^2+A_-^{-2}+Q_-^{-2}$, and $G_+=(1+v_+)/(t_- Q_-)+1/(R_- t_-^2)$, \eqref{eq:var-cancel} implies $C_{\mathrm M,3}\le C_+$ and $\sigma^2/(m d_x)\le G_+$, so \eqref{eq:DE-errors} is bounded by
\[
 \frac{C_+ u_+^3}{6\sqrt{2\pi\cdot 8192 J_-^3}(1-3/R_-)^{3/2}},\qquad
 \frac{C_+ u_+^4\sqrt{G_+}}{3\pi\sqrt{8192 J_-^3}(1-2/R_-)(1-4/R_-)}.
\]
Checking all $128$ squared rational boxes (including $\zeta=0$) in \texttt{inversion\_boxes} certifies maxima $<(0.082,0.177)$ in row~1 and $<(0.156,0.315)$ in row~2, proving \eqref{eq:DE-errors} and hence Proposition~\ref{prop:halfline}.
\end{proof}

\subsection{Restoring the poles and proving Fourier invariance}\label{subsec:mellin-poles}

Put $\ell_0=-1/m$. The Mellin inverse of $M_0(z)/((z-\ell_0)(h_{\mathrm M}-z))$ is
\[
 V(y)=\frac{n}{h_{\mathrm M}-\ell_0}\left(\int_{w\le y}e^{-n h_{\mathrm M}(y-w)}K_0(w)\dd w
 +\int_{w>y}e^{-n\ell_0(y-w)}K_0(w)\dd w\right).
\]
Set $y_x=\mathcal L'(x)/n$. On $y_{\ell_0}\le y\le y_{h_{\mathrm M}}$, choose the unique $x\in[\ell_0,h_{\mathrm M}]$ with $y=y_x$. Factoring out $M_0(x)e^{-nxy}$ expresses the two integrals as half-line Laplace transforms of $P_x(-z)$ and $P_x(z)$ at $\rho=(h_{\mathrm M}-x)\sigma,(x-\ell_0)\sigma\ge 0$. For $I(\rho):=\int_0^\infty e^{-\rho z}\varphi(z)\dd z$, $I(\rho)$ decreases, $\rho I(\rho)$ increases, and Cauchy--Schwarz on the first two moments of $e^{-\rho z-z^2/2}$ gives $J^2+\rho J\ge 1$ for $J=\sqrt{2\pi}\,I(\rho)$
(the unnormalized moments of orders one and two are $1-\rho J$
and $(1+\rho^2)J-\rho$), whence $I(2)\ge(\sqrt{2}-1)/\sqrt{2\pi}>0.16$; thus $I(\rho)>0.16$ for $\rho\le 2$ and $\rho I(\rho)>0.32$ for $\rho\ge 2$. By Proposition~\ref{prop:halfline}, $V(y)>0$ on $[y_{\ell_0},y_{h_{\mathrm M}}]$.

For $y\ge y_{h_{\mathrm M}}$, tilting at $h_{\mathrm M}$ and dividing $V(y)$ by $nM_0(h_{\mathrm M})e^{-nh_{\mathrm M}y}/(h_{\mathrm M}-\ell_0)$ pairs $P_{h_{\mathrm M}}$ against a function of total variation $1$ equal to $1$ up to a nonnegative threshold and decaying exponentially thereafter, whose standard normal expectation lies in $[1/2,1]$. Integration by parts and \eqref{eq:halfline-bounds} give
\begin{equation}\label{eq:V-tail}
 0.34\le\frac{V(y)}{n M_0(h_{\mathrm M})e^{-n h_{\mathrm M}y}/(h_{\mathrm M}-\ell_0)}\le 1.16\qquad(y\ge y_{h_{\mathrm M}}),
\end{equation}
and the reversed argument at $\ell_0$ yields $V(y)>0$ for $y\le y_{\ell_0}$, so $V>0$ everywhere.

Now define the radial kernel $H_0(y)=f_0(d_0 e^y)$ by Mellin inversion of
\begin{equation}\label{eq:f0-def}
 \MT f_0(z)=\frac{W_A(z)}{(z+b_{\mathrm M})(h_{\mathrm M}-z)}\qquad(0<\Re z<h_{\mathrm M}).
\end{equation}
Using $\Gamma(k_0+mz)=m^{k_0}\prod_{j=0}^{k_0-1}(z+j/m)\Gamma(mz)$ and \eqref{eq:mellin-decay}, we have $|\MT f_0(x+iv)|=O_n((1+|v|)^{-61/2})$ uniformly on closed sub-strips of $[-3/(2m),h_{\mathrm M}+r_{\mathrm M}/4]$ away from poles. Shifting the inversion contour left to $\Re z=-3/(2m)$ crosses only the simple poles at $z=0$ and $z=-1/m$ (since $m b_{\mathrm M}=204.8/\zeta^2\ge 20>3/2$), yielding $f_0(r)=f_0(0)+c_2 r^2+R_{\mathrm{rem}}(r)$ with $f_0(0)=\frac{n e^{n C_A(0)}}{m b_{\mathrm M} h_{\mathrm M}}$ and $R_{\mathrm{rem}}(r)=\frac{n}{2\pi i}\int_{\Re z=-3/(2m)}\MT f_0(z)(r/d_0)^{-nz}\dd z$. Differentiating under the integral sign through order two multiplies the integrand by $O_n((1+|v|)^2/r^j)$, which remains integrable and gives $\frac{d^j}{dr^j}R_{\mathrm{rem}}(r)=O_n(r^{3-j})$ ($j=0,1,2$); hence $f_0\in C^2(\R^n)$. Similarly, shifting right to $\Re z=h_{\mathrm M}+r_{\mathrm M}/4$ crosses only the simple pole at $h_{\mathrm M}$ and gives $\frac{d^j}{dr^j}f_0(r)=O_n(r^{-n h_{\mathrm M}-j})$ ($r\ge 1$, $j=0,1,2$), so $f_0,\nabla f_0,\Delta f_0\in L^1(\R^n)$ and integration by parts yields $\widehat f_0(\xi)=O_n((1+|\xi|)^{-2})$. The Mellin transform of $-H_0'$ is
\[
 nz\,\MT f_0(z)=\frac{n}{m^{k_0}}\frac{M_0(z)}{(z-\ell_0)(h_{\mathrm M}-z)}\frac{1}{z+b_{\mathrm M}}\prod_{j=2}^{k_0-1}\frac{1}{z+j/m}.
\]
Each factor $(z+a)^{-1}$ convolves with the positive kernel $n e^{nay}\ind_{y\le 0}$, multiplying \eqref{eq:V-tail} by $(h_{\mathrm M}+a)^{-1}$. Hence $-H_0'>0$, $H_0>0$, and integrating from $y$ to $\infty$ yields
\begin{equation}\label{eq:H0-tail}
 0.34\le\frac{H_0(y)}{n W_A(h_{\mathrm M})e^{-n h_{\mathrm M}y}/(h_{\mathrm M}+b_{\mathrm M})}\le 1.16\qquad(y\ge y_{h_{\mathrm M}}).
\end{equation}
Writing $W_{\mathrm G}(z)=\Gamma(mz)(m/e)^{-mz}$, the decays $f_0(v)=O_n((1+|v|)^{-n h_{\mathrm M}})$ and $\widehat f_0(\xi)=O_n((1+|\xi|)^{-2})$ justify applying Fubini's theorem when integrating the Gaussian pairing $\int\widehat f_0(w)e^{-\pi t|w|^2}\dd w=t^{-m}\int f_0(v)e^{-\pi|v|^2/t}\dd v$ against $t^{m(1-z)-1}\dd t$ for $0<n\Re z<2$, yielding the radial reflection formula $\MT\widehat f_0(z)=\frac{W_{\mathrm G}(z)}{W_{\mathrm G}(1-z)}\MT f_0(1-z)$. Since $\MT f_0(z)/W_{\mathrm G}(z)$ is invariant under $z\mapsto 1-z$, Mellin uniqueness on $\Re z=1/n$ and continuity of $f_0,\widehat f_0$ give $\widehat f_0=f_0$. Set $F=f_0/f_0(0)$.

\subsection{Tail radii, proof of Theorem~\ref{thm:allrank}, and smoothing from rank 500}\label{subsec:mellin-tail}

At $A=1$, $\int_0^\infty\frac{e^{-sv}+e^{-(1-s)v}}{1+e^{-v}}\dd v=\frac{\pi}{\sin\pi s}$ gives $-2C_1''(s)=\ell'(s)$ and $2C_1'(s)=-\ell(s)$ on $(0,1)$. Putting $\kappa=\frac{1}{2}+C_1'(1)=\frac{1+\log p}{2}$ gives $d_0 e^\kappa=\sqrt{n}/\pi$. By Jensen's inequality on $\Gamma(k_0+m h_{\mathrm M})$, $y_{h_{\mathrm M}}\le\frac{1}{2}+\frac{1}{2}\log(h_{\mathrm M}+c)+C_A'(h_{\mathrm M})=\kappa+J_*(\zeta)$.

For any $L_{\mathrm{tail}}>0$, set $\lambda=\exp(L_{\mathrm{tail}}/(n b_{\mathrm M}))$. For $|v|\ge S(L_{\mathrm{tail}})$, both $v$ and $v/\lambda$ lie in the range of \eqref{eq:H0-tail}, giving
\begin{equation}\label{eq:mellin-dilation}
 F(v)\le\omega\,\lambda^{-n}F(v/\lambda),\qquad \omega=\frac{1.16}{0.34}e^{-n b_{\mathrm M}\log\lambda}=\frac{58}{17}e^{-L_{\mathrm{tail}}}.
\end{equation}
By Poisson summation and radial monotonicity of $F$, for every translate $L+t$,
\begin{equation}\label{eq:translated-dilation}
 \sum_{v\in L+t}\lambda^{-n}F(v/\lambda)\le(\det L)^{-1}\sum_{w\in L^*}F(\lambda w)\le\sum_{v\in L}F(v).
\end{equation}
Taking $L_{\mathrm{tail}}=12/5$ ($\omega<0.31$): if $\mu(L)\lambda_1(L^*)>S(12/5)^2$, scaling makes $\lambda_1(L^*)>S(12/5)$ and some translate $L+t$ miss the ball of radius $S(12/5)$, giving relative mass $\le\omega$ against the Poisson lower bound $1-2\omega$, a contradiction. Taking $L_{\mathrm{tail}}=4$ ($\omega<0.063$): if $\lambda_j(L)\lambda_{n-j+1}(L^*)>(S(4)+1/6)^2$, reciprocal scaling makes both minima $>S(4)+1/6$, and applying Lemma~\ref{lem:pos-test} to a common perpendicular with $a=1/6$ contradicts $\omega<0.063<\frac{\sin(\pi/36)}{1+3\sin(\pi/36)}$. This proves \eqref{eq:mellin-explicit} for all $n\ge 500$.

For the corresponding phase bound, scale so that
$\dist(t,L)=S(4)$. Normalize the dual $F$-sum to a probability
measure and write $z=\cos(2\pi\langle w,t\rangle)$.
Poisson summation gives $\E z\le\omega$ and $\E(2z^2-1)\ge0$,
by the hole and by positivity on the double translate, respectively.
If $z\ge0$ throughout $|w|<S(4)$, then
$\E[z-(2z^2-1)/2]\ge1/2-2\omega>\omega$,
a contradiction. Thus the phase exceeds $1/4$ with product
strictly below $S(4)^2$.

\emph{Monotonicity, rational evaluation, and small ranks $1\le n\le 499$.} Writing $H_{\mathrm{alt}}(t)=\int_0^\infty e^{-tv}/(1+e^{-v})\dd v$, we have $C_A'(h_{\mathrm M})=-\frac{1}{2}\int_0^\infty\frac{e^{-(A+1-h_{\mathrm M})v}-e^{-(A+h_{\mathrm M})v}}{v(1+e^{-v})}\dd v$, so $J_*$ increases in $r_{\mathrm M},c$ and $\partial J_*/\partial b_{\mathrm M}=\frac{1}{2}\{1/(1+b_{\mathrm M}+c)+H_{\mathrm{alt}}(1+b_{\mathrm M}+c+r_{\mathrm M})-3H_{\mathrm{alt}}(2+3b_{\mathrm M}+c+r_{\mathrm M})\}>0$ (using $H_{\mathrm{alt}}(t)\ge 1/(2t)$ and $H_{\mathrm{alt}}(2)=1-\log 2$). Thus both bounds in \eqref{eq:mellin-explicit} decrease in $n$. Euler acceleration via $(1+e^{-s})^{-1}=\sum_{j=0}^{N-1}2^{-j-1}(1-e^{-s})^j+2^{-N}(1-e^{-s})^N/(1+e^{-s})$ certifies $0.02218<J_*(1)<0.02219$ and $T_{16384}^{\mathrm{full}}<0.109$ (\texttt{finite\_checks}).

Coarsely, on $0<\zeta\le 3.2$, $\frac{1}{2}\log h_{\mathrm M}+C_1'(h_{\mathrm M})\le C_1'(1)$ and $C_A'(h_{\mathrm M})-C_1'(h_{\mathrm M})\le(A-1)((2-h_{\mathrm M})^{-1}-(1+h_{\mathrm M})^{-1})/2$ give $J_*(\zeta)\le 0.052\zeta$. For the first inequality,
differentiate in $h_{\mathrm M}$ and use $P'(h_{\mathrm M})\le0$.
For the second, integrate the derivative in $A$ and bound
$(1+e^{-v})^{-1}$ by one. In particular
\[
 \frac{S(4)+1/6}{\sqrt n}
 \le\frac1\pi\exp\left(0.052\zeta+\frac{5\zeta^2}{512}
                          +\frac{\pi\zeta^{3/2}}{768}\right)
 \le\frac1\pi e^{0.095\zeta}.
\]
Hence both bounds in \eqref{eq:mellin-explicit} are at most $\pi^{-2}e^{0.19\zeta}$; the chord bound on $[0,3.2]$ gives \eqref{eq:allrank-uniform} for all $n\ge 500$ (since $0.19\cdot 16384^{1/3}<4.83<5.05$). For $1\le n\le 499$:
\begin{enumerate}
\item \emph{Projection ($1\le n\le 12$):} Set $v_0=2/\sqrt{3}$. In dimension $1$, $\lambda_1(L)\lambda_1(L^*)=1=v_0^0$ and $\mu(L)\lambda_1(L^*)=1/2\le 1$. Inductively for $n\ge 2$, project $L$ along a shortest primitive vector $v\in L$ to $J\subset v^\perp$ (with dual $J^*=L^*\cap v^\perp$ in $v^\perp$). Lifting nonzero vectors of $J$ into $L$ with component $\le |v|/2$ along $v$ gives $\lambda_1(J)\ge\frac{\sqrt{3}}{2}|v|$ and, for $2\le j\le n$, $\lambda_j(L)\le v_0\lambda_{j-1}(J)$ (adjoining $v$), while $J^*\subset L^*$ gives $\lambda_{n-j+1}(L^*)\le\lambda_{n-j+1}(J^*)$, yielding $\lambda_j(L)\lambda_{n-j+1}(L^*)\le v_0^{n-1}$ by the induction hypothesis on $J$. Applying the resulting $j=n$ bound to $L^*$ gives the $j=1$ bound $\lambda_1(L)\lambda_n(L^*)\le v_0^{n-1}$. Finally, $\mu(L)^2\le\mu(J)^2+|v|^2/4$, $\lambda_1(L^*)\le\lambda_1(J^*)$, and $|v|\lambda_1(L^*)\le\lambda_1(L)\lambda_n(L^*)\le v_0^{n-1}$ yield $\mu(L)^2\lambda_1(L^*)^2\le v_0^{2(n-2)}+\frac{1}{4}v_0^{2(n-1)}=v_0^{2(n-1)}$, proving $T_n^{\mathrm{full}}\le v_0^{n-1}/n$.
\item \emph{Gaussian ($13\le n\le 499$):} Take $F(v)=e^{-\pi|v|^2}$, $z=e^{2\sqrt{\log(9)/n}}$, $S_G=\sqrt{mz/\pi}$, and dilation $\lambda=\sqrt{z}$. For $|v|\ge S_G$, setting $a=\log z$ and using $e^a\ge 1+a+a^2/2$ gives $F(v)/(\lambda^{-n}F(v/\lambda))\le e^{-m(z-1-\log z)}\le e^{-ma^2/2}=1/9$, so \eqref{eq:translated-dilation} yields relative translated tail $\omega\le 1/9$ outside $|v|<S_G$. Since $1/9<1/3$ (for covering) and $a=1/4$ satisfies $\frac{\sin(\pi/16)}{1+3\sin(\pi/16)}>1/9$ (using $\sin(\pi/16)>1/6$ in Lemma~\ref{lem:pos-test}), we obtain $T_n^{\mathrm{full}}\le(S_G+1/4)^2/n$.
\end{enumerate}
Checking all $499$ small ranks in exact rational arithmetic (\texttt{finite\_checks}) completes Theorem~\ref{thm:allrank}.

\emph{Finite counting and smoothing from $n\ge 500$.} Setting $L_1=\log(58 h_{\mathrm M}/17)$, $j_1=J_*(\zeta)+L_1/(n b_{\mathrm M})$, and $x_1=p e^{2j_1}$, \eqref{eq:mellin-dilation} gives relative tail $1/h_{\mathrm M}$ at $S(L_1)$, so scaling a lattice to minimum $S(L_1)$ makes its centered $F$-sum $\le h_{\mathrm M}/b_{\mathrm M}$ and nonzero sum $\le 1/b_{\mathrm M}$. Using $-2C_A'(h_{\mathrm M})\le\log T$ (in the integral for $-2C_A'(h_{\mathrm M})$ substitute
$u=(2h_{\mathrm M}-1)v$ and use
$A+1-h_{\mathrm M}\ge2h_{\mathrm M}-1$), $2(C_A(h_{\mathrm M})-C_A(0))\ge -b_{\mathrm M}\log T$, $\Gamma(y)\ge(y/e)^y/\sqrt{y}$ ($y\ge 250$), and $0.34 b_{\mathrm M}\sqrt{m h_{\mathrm M}}/(h_{\mathrm M}+b_{\mathrm M})>1/3$, \eqref{eq:H0-tail} yields
\[
 F\bigl(\sqrt{mx/\pi}\bigr)\ge\frac{1}{3}\exp\Bigl\{m\bigl[h_{\mathrm M}\log h_{\mathrm M}-b_{\mathrm M}\log T-h_{\mathrm M}(1+\log x)\bigr]\Bigr\}\qquad(x\ge x_1).
\]
Maximizing $h_{\mathrm M}\log x-\alpha x$ over $x>0$ bounds $e^{-m\alpha x}/F(\sqrt{mx/\pi})\le 3 e^{m(b_{\mathrm M}\log T-h_{\mathrm M}\log\alpha)}$, proving for every $n\ge 500$ and $\delta>0$:
\begin{equation}\label{eq:mellin-smooth}
 \sup_L\frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}
 \le\frac{1}{\pi}\exp\left(j_1+\frac{b_{\mathrm M}\log T}{2 h_{\mathrm M}}+\frac{\log(3/(b_{\mathrm M}\delta))}{n h_{\mathrm M}}\right),
\end{equation}
while dilation gives $(N_{L'+z}^{\mathrm{all}}(t))^{1/n}/t\le\sqrt{2e/\pi}\,e^{h_{\mathrm M} j_1}(3h_{\mathrm M}/b_{\mathrm M})^{1/n}$ for $t\ge 1$.

\subsection{Matching the Mellin rate to the critical profile \texorpdfstring{$B(x)$}{B(x)}}\label{subsec:rate-match}

Writing $F_m(x)=F(\sqrt{mx/\pi})$, for fixed $s\in(0,1)$ \eqref{eq:f0-def} and Stirling's formula yield
\begin{equation}\label{eq:moment-limit}
 \lim_{m\to\infty}\frac{1}{m}\log\int_0^\infty x^{ms}F_m(x)\frac{\dd x}{x}=L(s):=s\log s-s+2\bigl(C_1(s)-C_1(0)\bigr).
\end{equation}
Since $2C_1'=-\ell$, we have $L'(s)=\log P(s)$, and integration by parts gives $s\log x-L(s)=s-s\ell(s)-2(C_1(s)-C_1(0))=s-D(s)=B(x)$ at $x=P(s)$. Set $x_0=P(s)$. Tilting the measure $x^{ms}F_m(x)\dd x/x$ and comparing moments at $s\pm\delta$ concentrates mass inside $[x_0 e^{-\eta},x_0 e^\eta]$ for any $\eta>0$; using monotonicity of $F_m$ on $[x_0 e^{-\eta},x_0]$ (upper rate) and $[x_0,x_0 e^{2\eta}]$ at $P(s')=x_0 e^\eta$ (lower rate) and letting $\eta\downarrow 0$ gives $m^{-1}\log F_m(x)\to -B(x)$ for $0<x<p$. For $x>p$, \eqref{eq:H0-tail} yields the limit $-1-\log x=-B(x)$. By monotonicity and continuity of $B$, $m^{-1}\log F_m(x)\to -B(x)$ locally uniformly on $[0,\infty)$.

%======================================================================
\section{The Sharp Airy Correction and the \texorpdfstring{$n^{-2/3}$}{n\textasciicircum(-2/3)}-Scale Positive Kernel}\label{sec:airy}
%======================================================================

Throughout Section~\ref{sec:airy}, set $D=m^{1/3}$, $\chi=\pi^2/36$, $\beta=(12\chi)^{1/3}=(\pi^2/3)^{1/3}$, and let $0>a_1>a_2>\cdots$ be the real zeros of $\Ai$.

\subsection{Strip scaling at \texorpdfstring{$1/D$}{1/D} and the Airy quadrature lower bound}\label{subsec:airy-lower}

We use the radial Mellin transform of the spherical average, denoted
here by $\MT P$, for \emph{every} admissible $P$. The spherical average
preserves the distribution of the radius. In the normalization below
we retain $C_P$ of the original function. This distinction matters for
Theorem~\ref{thm:law}.

Both $P$ and $\widehat P$ have bounded continuous representatives
by Fourier inversion. Their radial transforms are holomorphic for
$0<\Re z<1$ and continuous up to $\Re z=1$. The Gaussian pairing
in Section~\ref{subsec:mellin-poles} applies on this whole open strip:
after absolute integration in the Gaussian parameter the weights are
$|v|^{-n\Re z}$ for $P$ and $|w|^{-n(1-\Re z)}$ for $\widehat P$.
These are locally integrable and bounded outside the unit ball.
Put $W(z)=W_1(z)$ ($A=1$, no rational factors) and
$\nu=(\log W)'(1)=n\kappa+m((\log\Gamma)'(m)-\log m)$. Define
\[
 \mathcal J(z)=\frac{\MT P(z)\,W(1)\,C_P^{z-1}}{\MT P(1)\,W(z)\,(2-z)}.
\]
Then $\mathcal J(1)=1$, and $|\mathcal J(z)|\le 1$ throughout $0\le\Re z\le 1$. Indeed, by the radial reflection formula of Section~\ref{subsec:mellin-poles}, $\MT P(z)/W(z)=\MT\widehat P(1-z)/W(1-z)$ on the strip. At $x=1$, the integrand $D_1(v)$ of \eqref{eq:mellin-laplace} (with $k_0=0$, $A=1$) satisfies $0\le D_1(v)\le v e^{-v}/m$, so $|W(1+it)/W(1)|\ge(1+t^2)^{-1/2}$. This gives $|\mathcal J(1+it)|\le 1$ on the right edge (via $|\MT P(1+it)|\le\MT P(1)$), and $|\mathcal J(it)|\le 1$ on the left edge (via $|\MT\widehat P(1-it)|\le C_P\MT P(1)$ and $|2-it|\ge|1-it|$). On the right half-strip $\MT P$ is bounded and the reciprocal
of $W$ grows at most exponentially in $|\Im z|$, by Stirling's
formula and $\Re C_1(x+it)\ge C_1(x)$ from the integral for $C_1''$.
On the left half-strip use the reflected quotient, including its
continuous boundary values. Thus Phragm\'en--Lindel\"of (with auxiliary factor $e^{\delta(z^2-1)}$, $\delta\downarrow 0$) yields $|\mathcal J(z)|\le 1$ on $0\le\Re z\le 1$.

Set $B_m(s)=(1-is/D)\frac{W(1+is/D)}{W(1)}e^{-i\nu s/D}$. Because $(\log W)''(1)=O(1)$, $m^{-1}(\log W)^{(3)}(1)\to -2\int_0^\infty\frac{v}{1+e^v}\dd v=-\pi^2/6=-6\chi$, and $(\log W)^{(4)}=O(m)$ on $|\Re z-1|\le 1/4$, Taylor's theorem gives $B_m(s)\to e^{i\chi s^3}$ locally uniformly on $\C$. Under the probability law $P/\int P$, set
\[
 \widetilde Y_n=\frac{n\log(|X|/d_0)+\log C_P-\nu}{D}.
\]
Its characteristic function at $s$ ($0\le\Im s<D$) is $B_m(s)\mathcal J(1+is/D)$, and by Jensen's inequality and elementary digamma bounds,
\[
 \E \widetilde Y_n\le\frac{n}{D}\log\left(\frac{\pi R_P C_P^{1/n}}{\sqrt{n}}\right)+O(1/D).
\]
The variable $\widetilde Y_n$ in this calculation differs from $Y_n$ of
Theorem~\ref{thm:law} by the deterministic shift
$(n\kappa-\nu)/D=O(D^{-1})$.
Consider a sequence on which the normalized objectives are bounded
above. For each fixed $\lambda>0$ we have, eventually,
$\E e^{-\lambda \widetilde Y_n}\le |B_m(i\lambda)|=O_\lambda(1)$.
This makes the negative parts uniformly integrable. The upper bound
on the means then bounds the positive first moments, giving tightness.
For any weakly convergent subsequence with limit $Y$, truncation gives
$\E|Y|<\infty$ and $\E Y\le\liminf \E \widetilde Y_n$ along the subsequence.
Using the exponential moment bound also at $2t$ to pass to the
limit, we obtain
\begin{equation}\label{eq:airy-growth}
 \bigl|\E e^{i(r+it)Y}\bigr|\le e^{\chi(t^3-3tr^2)}\qquad(r\in\R,\ t\ge 0).
\end{equation}

Add to $Y$ an independent smooth random variable supported in $[\delta,2\delta]$ ($\delta>0$), with resulting density $p_\delta$ and characteristic function $\phi(s)=\int p_\delta(y)e^{isy}\dd y$. By \eqref{eq:airy-growth} and integration by parts, $|\phi(r+it)|\le C_N(1+|r+it|)^{-N}e^{-\delta t+\chi(t^3-3tr^2)}$ ($t\ge 0$) for every $N$, so $p_\delta(z)=(2\pi)^{-1}\int_{\R+it}\phi(s)e^{-isz}\dd s$ extends to an entire function independent of $t>0$, with $|\phi|+|\phi'|\le C_N(1+|r|)^{-N}$ for $0\le t\le 1$. Put $y_j=-\beta a_j>0$. The quadrature below is related to the sampling identity of
Levin and Lubinsky~\cite[Cor.~4]{LL09} and to the more general
growth-class theorem of Lewis~\cite[Thm.~A.11]{L26}. We give
the contour argument for the precise growth and moment hypotheses
needed here, using the Airy connection formulas, Wronskian, sector
asymptotics and zero locations in~\cite{DLMF}. For $l=0,1$ we claim
\begin{equation}\label{eq:airy-quad}
 \int_{\R}y^l p_\delta(y)\dd y=\sum_{j\ge 1}\frac{\beta\,y_j^l\,p_\delta(y_j)}{\Ai'(a_j)^2}.
\end{equation}
To prove \eqref{eq:airy-quad}, set $\mathcal Q_{\mathrm{Ai}}(z)=\frac{\Bi(-z/\beta)}{\Ai(-z/\beta)}+i$ in the upper half-plane, which has simple poles at $y_j$ with residues $\beta/(\pi\Ai'(a_j)^2)$. For $R_k=(3\pi k/2)^{1/3}$ ($k\in\N$), close $[-\beta R_k^2,\beta R_k^2]$ in the upper half-plane by the image under $z=-\beta w^2$ of the segments $[-iR_k,\,R_k-iR_k]$ and $[R_k-iR_k,\,R_k]$, indenting the real poles clockwise into the upper half-plane. On both outer arcs ($w=u-iv$ with $u,v\ge 0$), putting $\omega=e^{2\pi i/3}$ gives numerator $2e^{i\pi/6}\Ai(\omega w^2)=O(|w|^{-1/2}e^{(2/3)\Re w^3})$, while the denominator $\Ai(w^2)$ satisfies the matching lower bound away from the negative ray
($|\Ai(w^2)|\gg R_k^{-1/2} e^{-(2/3)\Re w^3}$), and near $w=u-iR_k$ equals $\frac{w^{-1/2}e^{-2w^3/3}}{2\sqrt{\pi}}(1-ie^{4w^3/3}+O(R_k^{-3}(1+|e^{4w^3/3}|)))$ (the parenthesis is bounded away from zero since $\Re w^3\le -2uR_k^2$ for $u\ge R_k^{-2}$ and $\arg(e^{4w^3/3})$ stays within $4/R_k^3$ of $2\pi k$ for $u\le R_k^{-2}$). Hence $|\mathcal Q_{\mathrm{Ai}}(-\beta w^2)|\le C e^{(4/3)\Re w^3}$ on both outer arcs.

For $u>0$, choosing $t=2u/\beta$ in the integral for $p_\delta$ and completing the square using $\beta^3=12\chi$ yields
\[
 |\mathcal Q_{\mathrm{Ai}}(z)p_\delta(z)|\le C_N e^{-2\delta u/\beta}\int_{\R}(1+|r|)^{-N}e^{-(\beta^2 u/2)(r-2v/\beta)^2}\dd r.
\]
This decays exponentially on $u=R_k$. On $v=R_k$, the range $|r|\ge R_k/(2\beta)$ is $O_N(R_k^{1-N})$, and $|r|\le R_k/(2\beta)$ with $u\ge 1/2$ decays exponentially in $R_k^2$; for $0<u<1/2$, integrating $e^{-isz}$ once by parts in $r$ produces $O(R_k^{-2}e^{-uR_k^2})$ on this inner interval since
$\frac{4}{3}\Re w^3+t\Re z+r\Im z\le -uR_k^2$ and
$|\phi'|$ has an integrable majorant there (the two endpoint
terms obey the same bound). As $|dz|=2\beta|w||dw|$ and $|z|=O(R_k^2)$, even with $z^l$ ($l=1$) both outer arc integrals are $O(R_k^{-1})\to 0$. Taking imaginary parts of $\oint z^l p_\delta(z)\mathcal Q_{\mathrm{Ai}}(z)\dd z=0$ as the indentations shrink and $k\to\infty$ proves \eqref{eq:airy-quad}. Since $p_\delta\ge 0$, \eqref{eq:airy-quad} implies $\int y p_\delta(y)\dd y\ge y_1\int p_\delta(y)\dd y=y_1$; letting $\delta\downarrow 0$ gives $\E Y\ge y_1=-\beta a_1$. Taking a subsequence along the lower limit proves the lower
bound of Theorem~\ref{thm:airy}.

\subsection{Equality in the limiting mean and proof of Theorem~\ref{thm:law}}
\label{subsec:airy-rigidity}

Along a sequence as in Theorem~\ref{thm:law}, every subsequential
limit has $\E Y=y_1$ and the corresponding means converge to $y_1$.
We first identify the limiting density. The equality mechanism is
that of Lewis~\cite[Thm.~A.21]{L26} applied, after rescaling, to the
density multiplied by $y-y_1$. We include the short argument to
exhibit how the second power of $y-y_1$ enters \eqref{eq:law}.

For $t>0$ the finite measure $e^{-ty}\dd\Prob_Y(y)$ has an integrable
Fourier transform by \eqref{eq:airy-growth}. Inversion gives an entire
density $p_\infty$ for $Y$, independent of the choice of line by
uniqueness on the real axis. Completing the Gaussian square gives
\begin{equation}\label{eq:law-growth}
 |p_\infty(z)|\le C t^{-1/2}
 \exp\left(\chi t^3+t\Re z+\frac{(\Im z)^2}{12\chi t}\right).
\end{equation}
Subtract $y_1$ times the mass formula from the first-moment formula
in \eqref{eq:airy-quad}. The left-hand side is at most $2\delta$,
and every term on the right is nonnegative. Since $p_\delta$ is a
convolution of $p_\infty$ with a law supported on $[\delta,2\delta]$,
letting $\delta\downarrow0$ gives $p_\infty(y_j)=0$ for $j\ge2$.
Each such zero has multiplicity at least two by nonnegativity. Thus
\[
 H_*(z)=\frac{(z-y_1)^2 p_\infty(z)}{\Ai(-z/\beta)^2}
\]
is entire. On the two outer arcs above, put $z=-\beta w^2$,
$w=u-iv$ and $R=R_k$. If $u\ge R^{-2}$ take $t=2u/\beta$
in \eqref{eq:law-growth} to obtain
$|p_\infty(z)|\le CR e^{-(4/3)\Re w^3}$.
For $0\le u<R^{-2}$ the same bound follows with $t=2/(\beta R^2)$,
since $v=R$ and the exponent is bounded. The lower bound on
$|\Ai(w^2)|$ now gives $|H_*|\le CR^6$. Reflection and the maximum
principle give this bound on the disc $|z|\le\beta R^2$, so $H_*$
is a polynomial of degree at most three. A nonconstant polynomial is impossible. On the positive real ray the oscillatory Airy
asymptotic gives
\[
 \Ai(-y/\beta)^2=\frac{\sqrt\beta}{\pi\sqrt y}
 \left[\sin^2\!\left(\tfrac23(y/\beta)^{3/2}+\tfrac\pi4\right)
 +O(y^{-3/2})\right].
\]
If the degree is at least one, then $y p_\infty(y)\gg y^{-1/2}$
on the middle half of each sufficiently large sine lobe. The
$j$th such interval has length $\asymp j^{-1/3}$ and lies at
$y\asymp j^{2/3}$, contradicting the finite first moment. Thus $H_*$ is constant.
In the mass formula in \eqref{eq:airy-quad}, the nodes $j\ge2$ carry
at most $2\delta/(y_2-y_1)$ in total, by the first-moment estimate
above. Hence $\beta p_\infty(y_1)=\Ai'(a_1)^2$. Evaluating $H_*$
at $y_1$ gives $H_*=\beta$ and therefore $p_\infty=p_*$.

It remains to pass from weak convergence to convergence of densities.
For the centered variable used in the strip calculation, take
$s=r+i$, $x=1-1/D$. In \eqref{eq:mellin-decay} with $A=1$ and
$k_0=0$ we have $\Delta_x=1/D$, $u_0\le1$ and $R_x=D^2$
for large $D$. Since $B_m(i)$ is bounded, the same estimate gives
\[
 |\E e^{i(r+i)\widetilde Y_n}|
 \le C(1+|r|)(1+r^2/D^2)^{-D^2/2}
 \le C(1+|r|)(1+r^2/8)^{-4}\qquad(D^2\ge8).
\]
The deterministic change to $Y_n$ only changes the constant.
Dominated convergence and inversion on this line give uniform
convergence of the densities on compact intervals. Convergence
of the means together with uniform integrability of the negative
parts gives convergence of the first absolute moments. Applying
Scheff\'e's argument to $(1+|y|)p_n$ proves \eqref{eq:law}.
All subsequences give the same limit, so the conclusion holds for
the full sequence.

\emph{Sharpness of the weight.}
Take a sequence $P_n$ in the restricted class attaining the limiting
value, as constructed in Section~\ref{subsec:airy-upper}. Normalize
$\int P_n=1$. A dilation and its Fourier transform give another
probability density in the same class,
\[
 Q_n(x)=\frac{2^{-n}P_n(x/2)+P_n(2x)}{1+2^{-n}}.
\]
Put $h=n/D$, $\rho=1/(h\log h)$ and, for large $n$, replace $P_n$
by $(1-\rho)P_n+\rho Q_n$. The Fourier ratio remains one and
$R_{Q_n}^2/R_{P_n}^2=(4+2^{-n}/4)/(1+2^{-n})$. Thus the scaled
objective changes by $O(h\rho)=o(1)$. The first summand in $Q_n$
shifts the original $Y_n$ by $h\log2$. By tightness, the new law
therefore puts mass at least $\rho/3$ above $(h\log2)/2$. Its
absolute moments of every order $s>1$ diverge. In particular, for
$1<s<3/2$ the weight $1+|y|^s$ fails even though $p_*$ has a finite
$s$th absolute moment by the Airy asymptotics.

\subsection{A positive kernel \texorpdfstring{$\mathcal F_n$}{F\_n} on the \texorpdfstring{$n^{-2/3}$}{n\textasciicircum(-2/3)} scale}\label{subsec:kernel-Fn}

The upper bound will use a perturbation whose limiting profile is
nonnegative but can vanish. We first construct a background with
a quantitative positive lower bound, including in its tails.
The factor with exponent $16$ makes Fourier inversion near the
turning point absolutely convergent. The second factor, built from
$H$, supplies a tail that can absorb a Schwartz error.

Now assume $D=m^{1/3}\ge 20$ (equivalently $n\ge 16\,000$). Retain $k_0=16$, $c=16/m$, and set
\[
 h=1+\frac{2}{m},\qquad A=1+\frac{20}{m},\qquad
 H(v)=\ind_{v\ge 0}\Bigl(1+\frac{v}{24}\Bigr)^{-5},\qquad
 \Gamma_*(v)=\ind_{v\ge 0}\frac{2^{16}v^{15}e^{-2v}}{15!}.
\]
Define
\begin{equation}\label{eq:Fn-def}
\begin{aligned}
 R(z)&=\Bigl(1+\frac{D(h-z)}{2}\Bigr)^{-16}\int_0^\infty H(v)e^{-D(h-z)v}\dd v,\\
 \MT f(z)&=W_A(z)R(z)R(1-z)\qquad(0<\Re z<h),
\end{aligned}
\end{equation}
where $W_A,M_0,\mathcal L=\log M_0$ are defined as in Section~\ref{subsec:mellin-halfline} with the new $A$. Here $R(z)$ is the Laplace transform of $H*\Gamma_*$ at $D(h-z)$. The Laplace identities and modulus estimate
\eqref{eq:mellin-laplace}--\eqref{eq:mellin-decay} extend to $x=h$,
where $d_h=0$ and the estimate reduces to $|M_0(h+it)|\le M_0(h)$. Shifting the contour past $0$ to $-1/(2m)$ gives $f(0)=(n/m)e^{n C_A(0)}R(0)R(1)>0$, while any line in $(1+1/m,h)$ gives an integrable tail with finite second moment.

Put $\ell_0=-1/m$ and $M_+(z)=M_0(z)(1+D(h-z)/2)^{-16}$, $\mathcal L_+=\log M_+$. For every $\ell_0\le x\le h$, the standardized signed density for $M_+$ satisfies Proposition~\ref{prop:halfline}: writing $z_0=D(h-x)$ and $\rho=2+z_0$, the Gamma factor adds $16 D^2/\rho^2$ to the variance, $32/\rho^3$ to $C_{\mathrm M,3}$, and modulus attenuation $(1+D^2 y^2/\rho^2)^{-8}$, while its power $16$ gives integrable derivatives through order three at $x=h$.
\begin{itemize}
\item If $\Delta_x=2t$, then $t<0.34$ and $\rho>15$; using \eqref{eq:mellin-decay} alone with third-derivative bound $\le 1.6/t^2$ and variance $\le 1.08 m/t$ gives \eqref{eq:halfline-bounds}.
\item Otherwise $\Delta_x=d_x$, $t\ge 1/3$, $u_0<1.003$. With $r=Dy$, $C=C_{\mathrm M,3}+32/\rho^3$, $V=\mathcal L_+''(x)/D^2\le 2z_0/t+0.03+16/\rho^2$, and $B_{\mathrm{mod}}=(z_0-0.04)_+/1.003^2+16/\rho^2$ (strengthened to $z_0/1.003^2$ for $z_0\ge 7$), the modulus ratio is at most $(1+B_{\mathrm{mod}}r^2/16)^{-8}$ (using Bernoulli's inequality in \eqref{eq:mellin-decay} when $m d_x\ge 16$). The two errors in \eqref{eq:DE-errors} are bounded by $\frac{C\sqrt{\pi/2}}{6\pi(13 B_{\mathrm{mod}}/16)^{3/2}}<0.11$ and $\frac{C\sqrt{V}}{3\pi B_{\mathrm{mod}}^2(14/16)(12/16)}<0.25$, certified across $28$ rational intervals $[j/4,(j+1)/4]\subset[0,7]$ plus $z_0\ge 7$ in \texttt{turning\_inversion}.
\end{itemize}

For clarity, $m d_x\ge D^2 z_0$ in the second case. When
$z_0\ge0.04$ this is at least $16$, so the first factor alone
contributes at least $z_0/u_0^2$ to the coefficient in the
power bound after Bernoulli's inequality. Below $0.04$ the Gamma
factor suffices. The variance estimate uses $Q-t=2(h-x)$ in
\eqref{eq:var-cancel}, with the residual terms bounded by
$(2+9)/D^2$.

Let $V_0(y)$ be the Mellin inverse of $M_0(z)R(z)$ and $V_1(y)$ the inverse of $M_0(z)R(z)/(z-\ell_0)$, and set $y_x=\mathcal L_+'(x)/n$. Writing $H(v)=\ind_{v\ge 0}\int_0^\infty e^{-rv/24}\frac{r^4 e^{-r}}{4!}\dd r$ represents $R(z)$ as a positive mixture of $D^{-1}(h+r/(24D)-z)^{-1}$ times the Gamma factor. Applying Proposition~\ref{prop:halfline} to each component yields $V_0(y)>0$ on $y_{\ell_0}\le y\le y_h$ and $V_1(y)>0$ for $y\le y_{\ell_0}$.

For $y\ge y_h$, set $\mu_m=\mathcal L'(h)$, $u=(ny-\mu_m)/D$, and $n y_h=\mu_m+8D$. Using digamma bounds, $0\le C_A'(h)-C_1'(1)\le 20/m$, and $0\le m D_h(v)\le 5v e^{-v}$ gives $0\le\mu_m-n\kappa\le 58$ and $0\le\mathcal L''(h)\le 5$. With $B_m^+(t)=e^{-it\mu_m/D}M_0(h+it/D)/M_0(h)$ and $\FT g_m(t)=B_m^+(t)(1-it/2)^{-16}$, moving to the boundary $\Re z=h$ gives
\[
 V_0(y)=\frac{n}{D}M_0(h)e^{-nhy}k_m(u),\qquad k_m=g_m*H.
\]
Writing $E=g_m-\Gamma_*$ and $N_j=\|(v-8)^j E(v)\|_2$, let $D_0=20$ and define the majorant polynomials $L_1(r)=5r/D_0^2+(1+D_0^{-3})r^2$, $L_2(r)=5/D_0^2+(2+2D_0^{-3})r$, $L_j(r)=(2(j-2)!+(j-1)!/D_0^3)D_0^{3-j}$ ($3\le j\le 6$) for $|\frac{d^j}{dt^j}\log B_m^+(t)|$, and form $P_0=1$, $P_j=\sum_{i=0}^{j-1}\binom{j-1}{i}P_i L_{j-i}$, then replace $P_0$ by $5r^2/(2D_0^2)+(2+2D_0^{-3})r^3/6$ to majorize derivatives of $B_m^+-1$. Here the bounds for $j\ge3$ follow by differentiating the two
Laplace integrals separately and majorizing the absolute kernel by
$(2+v/m)e^{-v}$ at $h$. Integration gives $L_1,L_2$ and the bound
for $B_m^+-1$, since $\Re\log B_m^+\le0$.
For the centered Gamma factor, put $Q_0=1$ and
$Q_{i+1}=(1-x/2)Q_i'+(i/2+4x)Q_i$. Differentiating
$e^{-8it}(1-it/2)^{-16}$ $i$ times gives modulus
$|Q_i(it)|(1+t^2/4)^{-(16+i)/2}$. Hence by Plancherel
\[
 N_j\le\sum_{i=0}^j\binom ji
 \left(\frac1\pi\int_0^\infty
 \frac{P_{j-i}(t)^2|Q_i(it)|^2}{(1+t^2/4)^{16+i}}\dd t\right)^{1/2}.
\]
Each monomial $t^a$ in the numerator gives the integral
$2^a\BetaOp((a+1)/2,16+i-(a+1)/2)$ before division by $\pi$.
Evaluating these bounds in \texttt{turning\_errors} gives
$N_0<0.02862$ and $N_6<3292$. Cauchy--Schwarz with weight $1+((v-8)/7.7)^{12}$ then certifies
\begin{equation}\label{eq:turning-L1}
 \int_{\R}\Bigl(1+\frac{(v-8)_+}{24}\Bigr)^5|E(v)|\dd v<0.249.
\end{equation}
Since $H(u-v)/H(u-8)\le(1+(v-8)_+/24)^5$ for $u\ge 8$ and $v\le u$, the lower bound for the unperturbed convolution follows by
restricting to $V_*\le8$ for $V_*$ of density $\Gamma_*$ and
applying Jensen's inequality. For the upper bound split at $8$ and
extend the polynomial on the right to all $V_*\ge0$. Thus, with $p_0=\Prob(V_*\le 8)$ and $q_0=\E[V_*\ind_{V_*\le 8}]$,
\[
 \frac{p_0}{(1+(8-q_0/p_0)/24)^5}
 \le\frac{(\Gamma_* *H)(u)}{H(u-8)}
 \le p_0+\E[(2/3+V_*/24)^5].
\]
The Gamma moments give $0.394<(\Gamma_* * H)(u)/H(u-8)<1.607$, whence by \eqref{eq:turning-L1},
\begin{equation}\label{eq:km-bounds}
 0.145\,H(u-8)\le k_m(u)\le 1.86\,H(u-8)\qquad(u\ge 8).
\end{equation}
Thus $V_0(y)>0$ for all $y\ge y_{\ell_0}$, and convolving by $(z-\ell_0)^{-1}$ gives $V_1(y)>0$ everywhere.

\subsection{Completing \texorpdfstring{$\mathcal F_n$}{F\_n}, shell tails, and \texorpdfstring{$O(n^{-2/3})$}{O(n\textasciicircum(-2/3))} bounds}\label{subsec:Fn-complete}

For $H_0(y)=f(d_0 e^y)$ from \eqref{eq:Fn-def}, the Mellin transform of $-H_0'$ is $\frac{n}{m^{16}}\frac{M_0(z)R(z)}{z+1/m}R(1-z)\prod_{j=2}^{15}(z+j/m)^{-1}$. Every factor after $V_1$ is a positive convolution on the negative half-line, so $-H_0'>0$ and $H_0>0$. Writing $Q(t)=\int_{\R^n}f(x)e^{-\pi t|x|^2}\dd x$, its Mellin transform $n V_n d_0^n\Gamma(s)(m/e)^{-s}\MT f(1-s/m)$ is invariant under $s\mapsto m-s$, whence $Q(t)=t^{-m}Q(1/t)$, so $\widehat f=f$ by Laplace uniqueness and continuity. Define $\mathcal F_n=f/f(0)$.

Since $\MT f(z)/(M_0(z)R(z))=R(1-z)m^{-16}\prod_{j=0}^{15}(z+j/m)^{-1}$, tilting by $e^{nhy}$ expresses $f(d_0 e^y)$ as an expectation of $k_m(u+T_m)$ over a positive displacement $T_m$ of mean $\le 33/D$ (at most $17/D$ from $R(1-z)$ and $16/D$ from the linear
factors, since tilting the exponential density by the decreasing
factor $H$ can only reduce its mean). By \eqref{eq:km-bounds}, Jensen's inequality, and $0.145/(1+33/480)^5>0.10$,
\begin{equation}\label{eq:Fn-shell}
 0.10\,H(u-8)\le\frac{e^{nhy}f(d_0 e^y)}{(n/D)W_A(h)R(1-h)}\le 1.9\,H(u-8)\qquad(u\ge 8).
\end{equation}
Partitioning $u\ge 8+132$ into shells $[8+6j,8+6(j+1)]$ ($j\ge 22$) and dilating by $\lambda_j=e^{6jD/n}$ gives $\mathcal F_n(v)\le 19(1+j/5)^{-5}\lambda_j^{-n}\mathcal F_n(v/\lambda_j)$ on shell $j$. For $|v|\ge S:=(\sqrt{n}/\pi)e^{144 D/n}$ we have $u\ge 144-58/D>8+132$, and summing \eqref{eq:translated-dilation} over $j\ge 22$ bounds the relative translated tail by $19\int_{21}^\infty(1+t/5)^{-5}\dd t<0.033$ for every $n\ge 16\,000$ (\texttt{turning\_errors}).

Before deducing explicit $O(n^{-2/3})$ transference and smoothing bounds from $\mathcal F_n$, we record a pointwise comparison between $F_m^+(x):=\mathcal F_n(\sqrt{mx/\pi})$ and the critical profile $B(x)$ (used both below and in Section~\ref{sec:relative}).

\begin{lemma}[Pointwise profile bounds for $\mathcal F_n$]\label{lem:Fn-pointwise}
For every $D=m^{1/3}\ge 20$ and $x>0$, the first inequality below holds everywhere. The second holds in the two ranges specified below.
\begin{equation}\label{eq:Fn-pointwise}
 F_m^+(x)\le em\,e^{-m(1+\log x)}\quad(x>0),\qquad
 F_m^+(x)\ge m^{-50}e^{-m B(x)}.
\end{equation}
The ranges are (i)~$D\ge 150$ ($m\ge 3{,}375{,}000$) and $x\in[p-30/D,\,p]$, and (ii)~$m\ge 2\times 10^8$ and $x\in[3\times 10^{-6},\,p]$.
\end{lemma}

\begin{proof}
The upper bound in \eqref{eq:Fn-pointwise} holds for any normalized radially decreasing kernel with $\int\mathcal F_n=1$: integrating over the ball of radius $\sqrt{mx/\pi}$ gives $F_m^+(x)\le\Gamma(m+1)/(mx)^m\le em\,e^{-m(1+\log x)}$.

For the lower bound, we use $-1-\log y\le\log\Gamma(y)-y\log y+y\le 1$ ($y\ge 1$), $\log(y-1)\le(\log\Gamma)'(y)\le\log y$ ($y>1$), and $|C_A'(s)-C_1'(s)|\le 2(A-1)$ on $0\le s\le h=1+2/m$ (with $A=1+20/m$). Set $y=(1+\log x)/2$ and $y'=y+a/n$ with $0\le a\le 66$. Because $\mathcal L_+'(0)/m\le 1+\log(16/m)+1+8/D^2$, we have $\mathcal L_+'(0)/m<1+\log(0.43)<1+\log x$ in case~(i) (since $p-30/150>0.43$) and $\mathcal L_+'(0)/m<1+\log(3\times 10^{-6})\le 1+\log x$ in case~(ii), while $\mathcal L_+'(h)\ge n\kappa+8D>n\kappa+66\ge ny'$ in both cases (since $8\cdot 150>66$). Hence there is a unique $s\in[0,h]$ solving $ny'=\mathcal L_+'(s)$. In the mixture representation of $V_0(y')$ (Section~\ref{subsec:kernel-Fn}), every component $r>0$ is positive by Proposition~\ref{prop:halfline}, with half-line integral $\ge 0.004/(1+\rho_r)$ (since $I(2)-0.16>0.004$ and $2I(2)-0.32>0.004$, checked in \texttt{relative\_constants}). Moreover $\mathcal L_+''(s)\le m^2(1/16+1/16^2)+4D^2<m^2$, so for $r\in[1,2]$ we have $\rho_r=(h+r/(24D)-s)\sqrt{\mathcal L_+''(s)}\le 2m$ and mixture weight $\int_1^2 r^4 e^{-r}\dd r/4!\ge 1/(24 e^2)$. Restricting the mixture to $r\in[1,2]$ yields
\[
 V_0(y')\ge\frac{n}{D}\frac{0.004}{24 e^2(1+2m)}M_+(s)e^{-nsy'}\ge m^{-\gamma_0}M_+(s)e^{-nsy'},
\]
with $\gamma_0=2$ in case~(i) (\texttt{turning\_transference}) and $\gamma_0=1$ in case~(ii) (\texttt{relative\_constants}). Using $\Gamma(16+ms)\ge(ms)^{ms}e^{-ms-2}$, $2m|(C_A(s)-C_A(0))-(C_1(s)-C_1(0))|\le 81$, $sa\le 132$, $1+D(h-s)/2\le m$, and $s\log x-L(s)\le B(x)+3/m$ (exact with $0$ on $s\in[0,1]$ by concavity, and using $L''\ge -2$ on $s\in[1,h]$) yields
\[
 m^{-1}\log\bigl(M_+(s)e^{-nsy'-n C_A(0)}\bigr)\ge -B(x)-\frac{218+16\log m}{m}.
\]
For the convolution step we need $V_0$ positive only on
$[y,\infty)$. This holds since $y\ge y_{\ell_0}$.
Restoring the convolution gives $f(d_0 e^y)=\frac{R(1-h)}{m^{16}\prod_{j=0}^{15}(h+j/m)}\E[e^{hDT_m}V_0(y+DT_m/n)]$, with $\Prob(DT_m\le 66)\ge 1/2$ by Markov's inequality. Dividing by $f(0)=2e^{n C_A(0)}R(0)R(1)$ and using $R(1)\le 6$, $R(1-h)/R(0)\ge(1-2/m)^{17}\ge 0.99$ (by monotonicity of $H$ under rescaling), $\prod_{j=0}^{15}(h+j/m)\le 2$, $0.99/48>1/m$, and $218<15\log m$ in case~(i) (so $\gamma_0+16+16+15+1=50$; and $218<14\log m$ in case~(ii), certified in \texttt{turning\_transference} and \texttt{relative\_constants}) proves the lower bound in \eqref{eq:Fn-pointwise}.
\end{proof}

For completeness, $\mathcal F_n$ alone yields explicit $O(n^{-2/3})$ transference and smoothing bounds for all $n\ge 16\,000$ (\texttt{turning\_transference}):
\begin{equation}\label{eq:Fn-transference}
 \frac{\mu(L)\lambda_1(L^*)}{n}\le\frac{1}{\pi^2}e^{288 D/n},\qquad
 T_n^{\mathrm{full}}\le\frac{1}{\pi^2}e^{304 D/n},\qquad
 \frac{\eta_\delta(L)\lambda_1(L^*)}{\sqrt{n}}\le\frac{1}{\pi}e^{144 D/n}\Bigl(\frac{2\cdot 10^6 e m}{\delta}\Bigr)^{1/n}.
\end{equation}
The covering bound follows directly from the $0.033$ tail. For all pairs, take $a=1/8$ and $R_*=S e^{8D/n}$: if $|v|\ge R_*$ and $w=v+a u'$ has $|w|<S$ ($|u'|=1$), then $\langle w,u'\rangle<-6D$, so $w'=w+6Du'$ satisfies $X(w')\le p e^{144/D^2}-36\pi/D$ (impossible for $20\le D\le 150$, and $\le p-100/D<p-30/D$ for $D\ge 150$) while $X(w)\ge p-1/D$. For $D\ge 150$, the upper bound in \eqref{eq:Fn-pointwise} gives $\mathcal F_n(w)\le e^{-m(B(p)-2/D)}$, while radial decrease of $\mathcal F_n$ and Lemma~\ref{lem:Fn-pointwise}(i) at $p-30/D$ give $\mathcal F_n(w')\ge m^{-50}e^{-m B(p-30/D)}$. Since $B'(x)=Z(s_x)\ge p$ on $(0,p)$ implies $B(p)-B(p-30/D)\ge 30p/D$, we obtain
\[
 \frac{\mathcal F_n(w)}{\mathcal F_n(w')}\le m^{50}e^{-(30p-2)D^2}<e^{-8 D^2}.
\]
Because $v\mapsto w'=v+(a+6D)u'$ is injective for fixed $u'$, translated Poisson summation (\eqref{eq:translated-dilation} with $\lambda=1$) bounds the exceptional sum by $e^{-8 D^2}\sum_L\mathcal F_n$, adding at most $e^{-8 D^2}<0.001$ to the $0.033$ tail and contradicting Lemma~\ref{lem:pos-test} with $\omega<0.04<\frac{\sin(\pi/64)}{1+3\sin(\pi/64)}$. For the smoothing bound, evaluating \eqref{eq:Fn-shell} at $r=S=d_0 e^{\kappa+144D/n}$ (where $8<u\le 144$, $H(u-8)\ge(1+136/24)^{-5}$, $R(1-h)/R(0)>0.99$, $R(1)\le 6$, $\Gamma(mh)(m/e)^{-mh}\ge\sqrt{2\pi/(mh)}\,e^2$, and $2m(C_A(h)-C_A(0))\ge -2\log T-4/m$, canceling the $e^{-2(1+\log p)}$ factor in $e^{-nhy}$ with $\sqrt{2\pi}\,e^{-4/m}>1$) yields $\mathcal F_n(S)\ge 10^{-6}e^{-m(1+\log X(S))}$ (\texttt{turning\_transference}). For a lattice $J$ with $\lambda_1(J)=S$, the $0.033$ tail gives $\sum_J\mathcal F_n\le(1-0.033)^{-1}<2$, so \eqref{eq:translated-dilation} at $\lambda=t\ge 1$ gives $N_{L'+z}^{\mathrm{all}}(t)\le 2\cdot 10^6(e X(S) t^2)^m$, i.e.\ $(N_{L'+z}^{\mathrm{all}}(t))^{1/n}/t\le\sqrt{2e/\pi}\,e^{144 D/n}(2\cdot 10^6)^{1/n}$. Integrating $N_J(t)$ against $2\pi\alpha S^2 t e^{-\pi\alpha S^2 t^2}\dd t$ on $t\ge 1$ bounds $\sum_{0\ne v\in J}e^{-\pi\alpha|v|^2}\le 2\cdot 10^6 e m\,\alpha^{-m}$, proving the third inequality of \eqref{eq:Fn-transference}.

\subsection{Attaining the first Airy zero: proof of Theorem~\ref{thm:airy}}\label{subsec:airy-upper}

For the explicit kernel $\mathcal F_n$ in \eqref{eq:Fn-def}, $R_f^2/d_0^2=\MT f(1+1/m)/\MT f(1)$ gives $\log(\pi R_f/\sqrt{n})=(16+o(1))D/n$ because $H*\Gamma_*$ has mean $24/3+16/2=16$. To attain the optimal constant $-\beta a_1$, we perturb $R(z)$ using the positive margin in \eqref{eq:km-bounds}.

For any $\delta>0$, choose a nonnegative log-concave $g\in C_c^\infty((0,\infty))$ supported in $[a_g,b_g]$ ($a_g>0$) such that
\[
 \int_{\R}g^2=1,\qquad \mathcal E_g:=\int_0^\infty\bigl(x g(x)^2+\beta^3 g'(x)^2\bigr)\dd x\le -\beta a_1+\delta.
\]
Such $g$ is obtained by first multiplying the half-line ground state $g_0(r)=\Ai(a_1+r/\beta)$ on $(0,M_g)$ (which is strictly positive and log-concave since $\Ai'(t)^2-t\Ai(t)^2=\int_t^\infty\Ai(v)^2\dd v>0$, vanishes simply at $r=0$, and has eigenvalue $-\beta a_1$) by the smooth log-concave cutoff $\exp(-\epsilon'/r-1/(M_g-r))\ind_{(0,M_g)}(r)$ in its original coordinate, and \emph{then} translating the resulting $C_c^\infty$ function to the right by $a_g>0$ and normalizing in $L^2(\R)$ (leaving no corner at $a_g$, with support in $[a_g,a_g+M_g]$). Since $g_0(r)=O(r)$ near $0$ gives $\int_0^1(\epsilon'/r^2)^2 g_0(r)^2 e^{-2\epsilon'/r}\dd r=O(\epsilon')\to 0$ and Airy decay absorbs the cutoff near $M_g$, letting $M_g\to\infty$ and $\epsilon',a_g\downarrow 0$ yields $\mathcal E_g\to -\beta a_1$.

Define real Schwartz functions $f_g,\rho,P_g$ via $\FT f_g(s)=e^{4i\chi s^3}\FT g(s)$, $\rho=f_g^2$ (a probability density of mean $\int xg^2+12\chi\int(g')^2=\mathcal E_g$), and $\FT P_g(s)=e^{-i\chi s^3}\FT\rho(s)$. Introducing the Wigner distribution $W_g(x,v)=\frac{1}{2\pi}\int_{\R}e^{ivr}g(x+r/2)g(x-r/2)\dd r$ (supported in $a_g\le x\le b_g$), the pushforward of $W_g(x,v)\dd x\dd v$ under $(x,v)\mapsto x+\beta^3 v^2$ has Fourier transform $\frac{1}{2\pi}\int e^{12i\chi s v^2}\FT g(v+s/2)\overline{\FT g(v-s/2)}\dd v=e^{-i\chi s^3}\FT\rho(s)=\FT P_g(s)$, using $4\chi((v+s/2)^3-(v-s/2)^3)=12\chi s v^2+\chi s^3$. Hence $\supp P_g\subseteq[a_g,\infty)$. Moreover, integrating $|v|\le T_x=\sqrt{(u-x)/\beta^3}$ for each $x\le u$ gives
\begin{equation}\label{eq:Pg-cdf}
 \int_{-\infty}^u P_g(v)\dd v=\int_{a_g}^{\max(u,a_g)}\left(\frac{2}{\pi}\int_0^\infty\frac{\sin(T_x r)}{r}g(x+r/2)g(x-r/2)\dd r\right)\dd x\ge 0,
\end{equation}
because $r\mapsto g(x+r/2)g(x-r/2)$ is even and log-concave, hence nonincreasing on $[0,\infty)$, so consecutive half-periods of $\sin(T_x r)/r$ pair nonnegatively.

Fix $g$ and $c_*>0$, set $R_g(z)=\int_{a_g}^\infty P_g(v)e^{-D(h-z)v}\dd v$ and $R_*(z)=R(z)+c_* R_g(z)$, and invert $W_A(z)R_*(z)R_*(1-z)$ to obtain a continuous radial Fourier fixed point $f_*$ with corresponding $V_{0,*},V_{1,*}$. Write $z_0=D(h-x)$ and explicitly distinguish the two tilted variances
\[
 s_0(x)^2:=\mathcal L''(x),\qquad
 s_+(x)^2:=\mathcal L_+''(x)=s_0(x)^2+\frac{16 D^2}{(2+z_0)^2}\qquad(\ell_0\le x\le h).
\]
We establish uniform positivity of $V_{1,*}$ across all three ranges for all sufficiently large $m$:
\begin{enumerate}
\item \emph{Left range $y\le y_{\ell_0}$.} Inverting $(z-\ell_0)^{-1}$ as the negative-half-line kernel $n e^{-n\ell_0 y}\ind_{y\le 0}$ expresses $V_1(y)=n e^{-n\ell_0 y}\int_0^\infty H(v)e^{-D(h-\ell_0)v}\bigl(\int_{y-Dv/n}^\infty e^{n\ell_0 w}K_+(w)\dd w\bigr)\dd v$, where $K_+$ is the Mellin inverse of $M_+$. Because $y\le y_{\ell_0}$ and $v\ge 0$, every displacement lowers the centered threshold $n(y-y_{\ell_0}-Dv/n)/s_+(\ell_0)\le 0$ for the $M_+$-law at $\ell_0$, whose right tail is therefore $\ge 0.34$ by Proposition~\ref{prop:halfline}. Restricting the $H$-integral to $[0,1/D]$ (contributing $\gg D^{-1}$) and using $M_+(\ell_0)=M_0(\ell_0)(1+D(h-\ell_0)/2)^{-16}\gg D^{-16}M_0(\ell_0)$ gives $V_1(y)\ge c_1 n M_0(\ell_0)e^{-n\ell_0 y}D^{-17}$. For the perturbation $V_{1,*}-V_1$, the same representation uses the \emph{unaugmented} $M_0$-law at $\ell_0$; since $t=\ell_0+c=15/m$ has $\Delta_{\ell_0}=2t$, the small-$t$ proof of Proposition~\ref{prop:halfline} applies directly to $M_0$ at $\ell_0$, bounding its right tail in modulus by $1.16$ uniformly. Using $\int_{a_g}^\infty|P_g(v)|e^{-D(h-\ell_0)v}\dd v\le\|P_g\|_1 e^{-a_g D}$ gives $|V_{1,*}(y)-V_1(y)|\le 1.16 c_*\|P_g\|_1 n M_0(\ell_0)e^{-n\ell_0 y}e^{-a_g D}$, so $V_{1,*}(y)>0$ on $y\le y_{\ell_0}$ for all sufficiently large $m$.

\item \emph{Middle range $y=y_x$ ($\ell_0\le x\le h$) with $z_0\ge Z_*\ge 1$.} Here $R_x=m\Delta_x\ge 30$ (since $2mt\ge 30$, and $m d_x\ge D^2 z_0\ge 400$ for $x\ge 0$). Integrating \eqref{eq:mellin-decay} gives $\int_{\R}|M_0(x+it)|\dd t\le 4 M_0(x)u_0/\sqrt{m\Delta_x}$. We compare $s_0(x)^2$ with $m\Delta_x/u_0^2$: integrating $D_x(v)\ge e^{-tv}(1-e^{-\Delta_x v})$ in \eqref{eq:mellin-laplace} and applying $t(t+\Delta_x)\le u_0^2$ yields $s_0(x)^2\ge m\Delta_x/u_0^2$ unconditionally. For the upper bound, if $\Delta_x=2t$ ($mt\ge 15$, $u_0=2t$), the simple variance bound gives $s_0(x)^2\le\frac{32}{15}m\Delta_x/u_0^2$; otherwise $\Delta_x=d_x$, $t>1/3$, $u_0<1.003$, $Q\ge 1$, $Q-t=2(h-x)\le 2d_x$, $(x-1)_+=0$ since $x\le1+2/m-1/D<1$, and $1/(mt^2)\le 9d_x/400$, so \eqref{eq:var-cancel} gives $s_0(x)^2\le 7 m d_x\le 8 m\Delta_x/u_0^2$. Hence $m\Delta_x/u_0^2\le s_0(x)^2\le 8 m\Delta_x/u_0^2$, which gives $\int_{\R}|M_0(x+it)|\dd t\le 12 M_0(x)/s_0(x)$. Moreover, since $m\Delta_x/u_0^2$ is at least $D^3$ (if $\Delta_x=2t$) or $D^2 z_0/1.003^2$ (if $\Delta_x=d_x$), we have $s_0(x)\ge 0.99 D$ and $s_+(x)<2 s_0(x)$ throughout $z_0\ge 1$ (\texttt{turning\_errors}). Using $|R_g(x+it)|\le\|P_g\|_1 e^{-a_g z_0}$ gives $|V_{0,*}(y_x)-V_0(y_x)|\le\frac{6}{\pi}c_*\|P_g\|_1\frac{n}{s_0(x)}M_0(x)e^{-nxy_x}e^{-a_g z_0}$. On the other hand, restricting the positive mixture representation of $V_0(y_x)$ (Section~\ref{subsec:kernel-Fn}) to $1\le r\le 2$ with half-line margin $\ge 0.004/(1+\rho_r)$, $\rho_r=(s_+(x)/D)(z_0+r/24)$, gives $V_0(y_x)\ge c_3\frac{n}{D}M_0(x)e^{-nxy_x}(1+z_0)^{-16}/(1+(s_+(x)/D)(1+z_0))$. Using $D/s_0(x)<2$ and $s_+(x)/s_0(x)<2$, the ratio satisfies
\[
 \frac{|V_{0,*}(y_x)-V_0(y_x)|}{V_0(y_x)}\le C_{g,c_*}(1+z_0)^{17}e^{-a_g z_0}.
\]
Choosing $Z_*=Z_*(g,c_*)\ge 1$ large enough makes this ratio $\le 1/2$ for all $z_0\ge Z_*$, giving $V_{0,*}(y_x)>0$ uniformly on $z_0\ge Z_*$.

\item \emph{Right and transition ranges ($0\le z_0\le Z_*$ and $y\ge y_h$).} With $Z_*$ now fixed and $D\ge 4Z_*$, \eqref{eq:var-cancel} gives $s_+(w)^2\le(3Z_*+5)D^2=O_{Z_*}(D^2)$ throughout $w\in[x,h]$. By Taylor's theorem at $x$ (since $ny_x=\mathcal L_+'(x)$ and $M_+(h)=M_0(h)$),
\[
 \mathcal L_+(x)-\mathcal L_+(h)+n(h-x)y_x=-\int_x^h(h-w)\mathcal L_+''(w)\dd w\ge -\frac{z_0^2}{2}(3Z_*+5)=-O_{Z_*}(1).
\]
Applying the same restricted mixture on $1\le r\le 2$ gives a uniform positive lower bound $\frac{D e^{nhy_x}V_0(y_x)}{n M_0(h)}\ge\eta_{Z_*}>0$ across $0\le z_0\le Z_*$ (independent of $m$), while for $y\ge y_h$ ($u\ge 8$) \eqref{eq:km-bounds} gives $\frac{D e^{nhy}V_0(y)}{n M_0(h)}=k_m(u)\ge 0.145 H(u-8)\ge 0.145(1+|u|)^{-5}$. Moving the perturbation integral to $\Re z=h$ yields $\frac{D e^{nhy}V_{0,*}(y)}{n M_0(h)}=\frac{D e^{nhy}V_0(y)}{n M_0(h)}+c_* p_m(u)$, where $\FT p_m(t)=B_m^+(t)\FT P_g(t)$. The Taylor expansion used for $B_m$ also gives
$B_m^+(t)\to e^{i\chi t^3}$ locally uniformly for complex $t$:
the shifts of $h$, $A$ and $c$ from $1$, $1$ and $0$ are $O(m^{-1})$,
so the scaled third derivative has the same limit, and
$\mathcal L''(h)\le5$. Cauchy's formula gives convergence of the
derivatives on compact sets. With the polynomial majorants
$1,P_1,\dots,P_5$ from Section~\ref{subsec:kernel-Fn} and the rapid decay of $\FT P_g$ and its derivatives, dominated convergence gives $\frac{d^k}{dt^k}((B_m^+(t)-e^{i\chi t^3})\FT P_g(t))\to 0$ in $L^1(\R)$ for $0\le k\le 5$, whence $\sup_{u\in\R}(1+|u|)^5|p_m(u)-\rho(u)|\to 0$. Since $\rho=f_g^2\ge 0$, combining this weighted uniform convergence with the two lower bounds ($\eta_{Z_*}$ on $0\le z_0\le Z_*$ and $0.145(1+|u|)^{-5}$ on $u\ge 8$) gives $V_{0,*}(y)>0$ throughout $y\ge y_{x_*}$ ($x_*=h-Z_*/D$) for all sufficiently large $m$.
\end{enumerate}
For $y\ge y_{\ell_0}$, the negative-half-line convolution $V_{1,*}(y)=n e^{-n\ell_0 y}\int_y^\infty e^{n\ell_0 w}V_{0,*}(w)\dd w$ uses only arguments $w\ge y_{\ell_0}$ where $V_{0,*}(w)>0$; combining with Range~1 gives $V_{1,*}(y)>0$ everywhere. Combining the factor $(z+2/m)^{-1}$ in the derivative formula of Section~\ref{subsec:Fn-complete} with $R_*(1-z)$ via integration by parts gives
\[
 \frac{R_*(1-z)}{z+2/m}=D\int_0^\infty A_*(v)e^{-D(z+2/m)v}\dd v,\qquad
 A_*(v)=\int_0^v\bigl((H*\Gamma_*)(w)+c_* P_g(w)\bigr)\dd w\ge 0
\]
by \eqref{eq:Pg-cdf}. Thus $-H_{0,*}'>0$ and $f_*$ is positive and strictly radially decreasing. To compute its objective, $C_{f_*}=1$ by Fourier invariance and
positivity. In the moment ratio $\MT f_*(1+1/m)/\MT f_*(1)$, the
logarithmic contribution of $W_A$ is $2\kappa+O(m^{-1})$ by
Stirling's formula and the derivative bound on $C_A-C_1$.
The reflected multiplier contributes $O(m^{-1})$: its unperturbed
logarithmic derivative near zero is bounded by the tilted mean
estimate of Section~\ref{subsec:Fn-complete} multiplied by $D$,
and the perturbation and its derivative there are exponentially
small. The remaining multiplier is evaluated at Laplace arguments
$D/m$ and $2D/m$. Its mass is $6+c_*$ and its first moment is
$96+c_*\mathcal E_g$. A first-order expansion therefore gives
\[
 \lim_{m\to\infty}\frac nD\log(\pi R_{f_*}/\sqrt n)
   =\frac{96+c_*\mathcal E_g}{6+c_*}.
\]
Letting $c_*\to\infty$ and then $\delta\downarrow0$ gives the desired
upper bound. Finally, applying the Mehler-type Fourier-commuting operator with kernel $A_0^m\exp(-\pi A_0(|x|^2+|y|^2)+2\pi\sqrt{A_0^2-1}\langle x,y\rangle)$ ($A_0\to\infty$) completes the square as
\[
 A_0(|x|^2+|y|^2)-2\sqrt{A_0^2-1}\langle x,y\rangle
 =\frac{1}{A_0}|x|^2+A_0\Bigl|y-\frac{\sqrt{A_0^2-1}}{A_0}x\Bigr|^2,
\]
producing a Gaussian convolution evaluated at a positive dilation times a strictly decreasing Gaussian. The Fourier transform in $x$ of the kernel equals its Fourier
transform in $y$ with the variables interchanged, by a Gaussian
integral. Convolution preserves radial decrease by the layer-cake
formula for balls, and the Gaussian multiplier makes it strict.
The positive definite quadratic form gives Schwartz decay for the
output and all its derivatives. Convergence in $L^1((1+|x|^2)\dd x)$
follows from the Gaussian approximate identity, continuity of
dilation in that space, and dominated convergence for the multiplier.
Choosing the error separately in each dimension proves the same
upper bound in the restricted class. This completes Theorem~\ref{thm:airy}. (We emphasize that Theorem~\ref{thm:airy} characterizes the continuous functional $\mathcal D_n$ and carries no implication that a lattice extremizer must obey the same correction.)

%======================================================================
\section{Relative Estimates Outside a Sublattice}\label{sec:relative}
%======================================================================

In this section we prove Theorem~\ref{thm:relative} using the positive $n^{-2/3}$-scale kernel $\mathcal F_n$ constructed in Section~\ref{sec:airy}. Write $F=\mathcal F_n$, $F_m^+(x)=\mathcal F_n(\sqrt{mx/\pi})$, $U=\sum_{v\in\Lambda}F(v)$, $d=\det\Lambda$, and $D=m^{1/3}$.

\subsection{Comparing \texorpdfstring{$\mathcal F_n$}{F\_n} with the critical profile \texorpdfstring{$B(x)$}{B(x)}}\label{subsec:Fn-vs-B}

\begin{lemma}[Global profile comparison]\label{lem:Fn-profile}
For every $n\ge 4\times 10^8$ (i.e.\ $m\ge 2\times 10^8$) and $x_{c,\mathrm{rel}}=p-0.0035$, the pointwise bounds \eqref{eq:Fn-pointwise} hold on $3\times 10^{-6}\le x\le p$ by Lemma~\ref{lem:Fn-pointwise}(ii), and for every translate $\Lambda+t$,
\begin{equation}\label{eq:Fn-global}
 \Theta_\Lambda(1)\le U e^{0.000012 m},\qquad
 \sum_{\substack{v\in\Lambda+t\\ x_{c,\mathrm{rel}}\le X(v)\le 2}}e^{-m(1+\log X(v))}\le U e^{0.00035 m},
\end{equation}
with the same inequalities holding for $\Lambda^*$ after multiplying the left-hand sums by $d^{-1}$.
\end{lemma}

\begin{proof}
On $0.6\le x\le p$, $P'(1-v)\ge v$ tightens \eqref{eq:E-loss} to $E(x)\le 1.6(p-x)^{3/2}$. Partitioning $[x_{c,\mathrm{rel}},2]$ into $\le 2m$ subintervals of length $\le 1/m$, on each subinterval with right endpoint $z$ take $\lambda=\sqrt{z/x_{c,\mathrm{rel}}}$: for $x=X(v)$ in that subinterval,
\[
 \lambda^{-n}F(v/\lambda)\ge(x_{c,\mathrm{rel}}/z)^m F_m^+(x_{c,\mathrm{rel}})\ge m^{-50}e^{-2-m(1+\log x+1.6(p-x_{c,\mathrm{rel}})^{3/2})}.
\]
Summing via \eqref{eq:translated-dilation} yields a total loss per $m$ at most $1.6(0.0035)^{3/2}+(51\log m+10)/m<0.00035$, proving the second line of \eqref{eq:Fn-global}. Applying the same argument with $p$ in place of $x_{c,\mathrm{rel}}$ on $[p,2]$ and Lemma~\ref{lem:Fn-pointwise}(ii) below $p$ (with monotonicity at $3\times 10^{-6}$) gives $\sum_{v\in\Lambda,\,X(v)\le 2}e^{-m B(X(v))}\le U e^{0.000010 m}$. Since $B(x)\le x$ and the tail $X(v)>2$ satisfies $\sum_{X>2}e^{-m X}\le e^{-m}\Theta_\Lambda(1/2)\le(2/e)^m\Theta_\Lambda(1)$, absorbing $(2/e)^m$ yields the first line of \eqref{eq:Fn-global}.
\end{proof}

\subsection{Rank saving and proof of Theorem~\ref{thm:relative}}\label{subsec:proof-thm3}

Use the notation of \eqref{eq:tilt-def}--\eqref{eq:K-def} with $z=1-k/n$ and the $z$-scaled parameters
\begin{equation}\label{eq:rel-params}
\begin{gathered}
 r_{\mathrm{rel}}=\pi H_1-0.000390 z^2,\qquad
 a_{\mathrm{rel}}=0.000090 z^2,\qquad
 d_{\mathrm{rel}}=0.018 z,\qquad
 u_{\mathrm{rel}}=0.006 z,\\
 x_{c,\mathrm{rel}}=p-0.0035,\qquad
 L_{\mathrm{rel}}=0.34\times 10^{-6}z^3,\qquad
 \mathcal B_{\mathrm{rel}}=0.045\times 10^{-6}z^4,
\end{gathered}
\end{equation}
taking $\kappa_\Lambda=1$ and the unweighted centered sum on $\Lambda$, split into $f$ ($X\ge q_{\mathrm{rel}}$) and $h$ ($X<q_{\mathrm{rel}}$, all lying in $H$). Put $N=M+U$.

\emph{Rank saving for $h$.} Let $s_0=1-z/2$, $s_1=1-3z/4$, $x_0=P(s_0)$, and $\rho_0=e^{0.02 z^2}$. For $k=0$ the sum below is empty and its estimate is immediate.
Since $P'(1-v)\ge v$, we have $P(s_0)-P(s_1)\ge\frac{1}{2}((3z/4)^2-(z/2)^2)>0.02 p z^2$, so $x_0/\rho_0\ge P(s_1)$ and $x_0/\rho_0>0.1$. For $x_0\le x<q_{\mathrm{rel}}$, integrating $xB'(x)=s_x$ gives $B(x)-B(x/\rho_0)\ge s_1\log\rho_0$. Because the restriction of $F$ to $\operatorname{span}(H)$ has Fourier transform equal to the fiber integral of $F$ (nonnegative, radially decreasing, and decaying as $O((1+|w|)^{-k-\epsilon_n})$), dilation inside $\operatorname{span}(H)$ gives $\sum_H F(v/\sqrt{\rho_0})\le\rho_0^{k/2}\sum_H F(v)\le\rho_0^{k/2}U$. By \eqref{eq:Fn-pointwise} and $s_1-k/n=z/4$,
\[
 \sum_{\substack{v\in H\\ x_0\le X(v)<q_{\mathrm{rel}}}}e^{-m B(X(v))}\le m^{50}e^{-0.005 m z^3}U.
\]
To bound the removed integral in \eqref{eq:cauchy-id} without needing positivity of a reflected saddle, deform each removed term $x<q_{\mathrm{rel}}$ in $v=1-w$ to the vertical line through the \emph{untilted} saddle $s_x\in[0,1)$ of \eqref{eq:B-def} (solving $P(s_x)=x$, not the saddle of either tilted phase), connected by horizontal segments at height $\pm Y$. Along $\Re v=s_x$, the energy-shift term $(x-P(s_x))\Im Z'$ vanishes identically, the linear tilt has constant real part, and the rational tilt strictly decreases in real part as $|y|$ increases. For $0<y\le 1$, \eqref{eq:sharp-descent} bounds the untilted vertical derivative by $-0.79\cdot 0.11(1-s_x)y$ against the sine cost $\le 0.049(1-s_x)y$, so the real phase decreases strictly; for $1\le y\le Y$, the net drop is at least $(0.064-0.033)(1-s_x)\ge 0$ plus the favorable rational drop; and on the horizontal returns at height $\pm Y$, $\Re D<-0.26$, $\Re Z>0.5$, $\Re\Psi_{\mathrm{rel}}\le 0.011$, $B(x)-x/2<0.231$, and $\Psi_{\mathrm{rel}}(1-s_x)\ge -0.0015$ give a drop $>0.015$. Thus the maximum along the entire deformed path (length $<1$ in $|dv|/(2\pi)$) occurs at height $0$, where the exponent per $m$ is $-B(x)+\Psi_{\mathrm{rel}}(1-s_x)$. For $t\in[z/2,1]$, $\pi H_1-H_1\sin(\pi t)/t\ge\pi H_1(\pi^2/24-\pi^4/1920)z^2>(0.000390+0.000090)z^2$, so $\Psi_{\mathrm{rel}}(1-s_x)\le -0.000045 z^3$ for $x\le x_0$; for $x>x_0$, $\Psi_{\mathrm{rel}}(1-s_x)\le 0.000195 z^3$; and for $x<3\times 10^{-6}$, $s_x\le Tx$ gives $1-s_x>0.999$ and $\Psi_{\mathrm{rel}}(1-s_x)\le -0.0009$. Combining \eqref{eq:Fn-pointwise}, the rank saving, and \eqref{eq:rel-hyp} yields (\texttt{relative\_constants})
\begin{equation}\label{eq:rel-removed}
 \sum_{\substack{v\in\Lambda\\ X(v)<q_{\mathrm{rel}}}}\exp\Bigl(m\bigl[-B(X(v))+\Psi_{\mathrm{rel}}(1-s_{X(v)})\bigr]\Bigr)
 \le U\,e^{-0.000030 m z^3}.
\end{equation}

\emph{Contour, reconstruction, and absorption.} Note that $0<z\le 1$ (with no singularity at $z=1$, while \eqref{eq:rel-hyp} excludes $z\downarrow 0$ at fixed $m$). The bounds of Sections~\ref{subsec:horizontal}--\ref{subsec:ordinary-saddle} carry over to \eqref{eq:rel-params} (certified in \texttt{relative\_constants}):
\begin{itemize}
\item On the long horizontal segments, Proposition~\ref{prop:complex-gaussian} and \eqref{eq:horiz-gain} control the full Gaussian sum on $\Lambda$ by $e^{-0.0002 m}\Theta_\Lambda(1)\le U e^{-0.000188 m}$ via Lemma~\ref{lem:Fn-profile}. For the removed sum $h$, $\Re D<-0.26$, $\Re Z>0.5$, $\Re\Psi_{\mathrm{rel}}\le 0.011$, and $B(x)-x/2<0.231$ bound each atom's contribution by $e^{-m(B(x)+0.018)}$; summing via $\sum_{v\in\Lambda,\,X(v)\le 2}e^{-m B(X(v))}\le U e^{0.000010 m}$ (proved in Lemma~\ref{lem:Fn-profile}) absorbs the $e^{0.000010 m}$ loss and bounds the removed sum by $U e^{-0.01799 m}$. Both pieces are well below $U e^{-m L_{\mathrm{rel}}}$. On the right edge, $r_{\mathrm{rel}}>0.00095$, \eqref{eq:Fn-global} on $[x_{c,\mathrm{rel}},1]$, and $\alpha^m\langle\ind_{X\ge 1}e^{-m\alpha X}\rangle_{\Lambda^*}\le\Theta_\Lambda(1)$ (by Poisson for $\alpha\le 1$ and $\alpha^m e^{-m(\alpha-1)}\le 1$ for $\alpha>1$) bound the high part by $2Ue^{-0.0006 m}$.
\item On the short detour (where \eqref{eq:support-gain} uses $M$, motivating $N=M+U$), $H_1\sin(\pi u)-r_{\mathrm{rel}}u\ge 0.000389 z^2 u$ ($u\le u_{\mathrm{rel}}$) gives $E_1\ge e_1 z^2$ with $e_1=0.000389-1.62\cdot 0.0001-0.30(0.006)^2$, and both corner checks divided by $z^3$ exceed $0.34\times 10^{-6}$, proving the return bound $2Ne^{-m L_{\mathrm{rel}}}$.
\item To check the ordinary saddle, on
$[-0.0005 z^2,0.55]$ use $|\Psi_{\mathrm{rel}}'|<0.0016$.
In particular $\Psi_{\mathrm{rel}}'(-0.0005z^2)\le0.000390z^2$,
which brackets the zero-energy saddle on the left.
The rational term in the third derivative is bounded there by
$6(0.000090)(0.018)^2/(0.018-0.00051)^4$, since all four powers of
$z$ cancel. On $[0.55,0.975]$ the derivative is negative, of
magnitude $<0.00269$, and the energy shift is $<0.0032$ in
absolute value. At $0.975$,
$0.524(0.025)^2+0.00269/1.49<0.0035$ brackets the upper energy.
The curvature and Taylor bounds in Section~\ref{subsec:ordinary-saddle}
therefore apply, giving the first line of \eqref{eq:saddle-summary}
up to $x_{c,\mathrm{rel}}$. For the real prefactor, at negative $s$
use $D(s)\ge s^2/2$ and
$\Psi_{\mathrm{rel}}(s)\ge0.000300 z^2s$. At positive $s$ use
$D(s)\ge s^2/8$ and
$\Psi_{\mathrm{rel}}(s)\ge 0.000300 z^2s-H_1\pi^3s^3/6$.
This gives \eqref{eq:real-prefactor} with $\mathcal B_{\mathrm{rel}}$.
\end{itemize}
By \eqref{eq:cauchy-id} and \eqref{eq:rel-removed}, $\int_{x<x_{c,\mathrm{rel}}}K\dd\nu\le 10 N e^{-m L_{\mathrm{rel}}}$, so $\int_{x<x_{c,\mathrm{rel}}}e^{m A_x}\dd\nu\le 1000\sqrt{m}\,N e^{-m L_{\mathrm{rel}}}$. We reconstruct $t^m f(t)$ on $-0.0005 z^2\le u'\le 0.6$ as in Section~\ref{subsec:reconstruction}: since $Z(-0.0005 z^2)\le p-0.63\cdot 0.0005 z^2<p-0.0001 z^2=q_{\mathrm{rel}}$, the interval $[t_2,1/Z(-0.0005 z^2)]$ covers $[t_2,1/q_{\mathrm{rel}}]$. Every point $w$ on the return path satisfies $|w-u'|\ge 0.006 z-0.0005 z^2>0.005 z$, so the reciprocal return-path distance is at most $200/z\le 200 m^{1/3}$. The ordinary saddle line $\Re w=\sigma_x$ stays at distance $\ge 0.018 z-0.0005 z^2>0.017 z$ from the tilt pole $-d_{\mathrm{rel}}$, while on each untilted reflected line $\Re v=s_x<1$ the pole at $1+0.018 z$ stays at distance $\ge 0.018 z-m^{-2}>0.017 z$ (farther than the $m^{-2}$ pole bypass since $z>m^{-1/3}$); hence the rational tilt derivative is uniformly bounded by $a_{\mathrm{rel}}d_{\mathrm{rel}}^2/(0.017 z)^2<0.00011 z^2=O(z^2)$ along both moved contours. Applying the $100\log m$ bound per moved term (Section~\ref{subsec:reconstruction}) together with \eqref{eq:rel-removed}, discarding each reflected residue by positivity of centered weights, bounding each ordinary residue by $e^{m(A_x+\mathcal B_{\mathrm{rel}})}$, and bounding the small-parameter high tail ($t\le t_2$, $x>0.1$) by $e^{-0.001 m}\Theta_\Lambda(1)\le U e^{-0.000988 m}$ yields $M\le 10^8 m^{3/2}e^{-m(L_{\mathrm{rel}}-\mathcal B_{\mathrm{rel}})}(M+U)$ (\texttt{relative\_constants}). By \eqref{eq:rel-hyp}, $m(L_{\mathrm{rel}}-\mathcal B_{\mathrm{rel}}-1.5\times 10^{-7}z^3)\ge 2.9\log m>\log(2\cdot 10^8 m^{3/2})$, proving the first inequality in \eqref{eq:rel-conc}.

Finally, for $q_{\mathrm{rel}}\le X(v)\le 2$, \eqref{eq:Fn-pointwise} gives $F(v)\le em\max_{t>0}t^m e^{-mtX(v)}$. Covering $[1/2,1/q_{\mathrm{rel}}]$ by $\le 3\sqrt{m}$ mesh points of spacing $\le 1/\sqrt{m}$ loses at most $e^2$ by Taylor's theorem at the maximizer
$t=1/X(v)$, since $|(\log t-tX(v))''|\le4$ on the interval, bounding this range by $3e^3 m^{3/2}M\le 3e^3 m^{-3/2}U$. For $X(v)>2$, the shell coordinate $u$ of Section~\ref{subsec:Fn-complete} satisfies $u\ge D^2\log\pi-60/D>1.1 D^2$ (shell indices $j\ge D^2/7$), contributing at most $19\cdot 5^5\cdot 8^4/(4D^8)<0.0007/m$ times $U$. Combining both ranges yields the second inequality of \eqref{eq:rel-conc}, completing Theorem~\ref{thm:relative}.

%======================================================================
\section{An Asymmetric Fourier Pair for Intermediate Dimensions}\label{sec:asymmetric}
%======================================================================

Throughout Section~\ref{sec:asymmetric}, keep $D=m^{1/3}\ge 20$ (i.e.\ $n\ge 16\,000$), $\chi=\pi^2/36$, and the parameters $B_1=\log(100 D^2)$, $K_D=6.5+(13.5+B_1)/D<7.71$, and $R_{\mathrm{asym}}=\frac{\sqrt{n}}{\pi}e^{K_D D/n}$ from Theorem~\ref{thm:asymmetric}.

\subsection{Sign criterion and a positive kernel convex in squared radius}\label{subsec:convex-kernel}

We construct a radial function $g\ge 0$ strictly positive away from $0$ with $g(0)=0$ (while $\widehat g$ may change sign) such that the self-reciprocal radial function $J_{\mathrm{asym}}=g+\widehat g$ satisfies
\begin{equation}\label{eq:asym-sign}
\begin{gathered}
 J_{\mathrm{asym}}(r)<0,\qquad J_{\mathrm{asym}}'(r)>0\quad(r\ge R_{\mathrm{asym}}),\\
 \sum_{v\in L}J_{\mathrm{asym}}(v)=\sum_{v\in L}g(v)+(\det L)^{-1}\sum_{w\in L^*}g(w)>0,
\end{gathered}
\end{equation}
with $g,\widehat g,J_{\mathrm{asym}},r J_{\mathrm{asym}}'$ decaying faster than $|v|^{-n-\epsilon_n}$.

\emph{Deduction of transference from \eqref{eq:asym-sign}.} If a complementary product exceeded $R_{\mathrm{asym}}^2$, reciprocal scaling makes both minima $>R_{\mathrm{asym}}$. Choosing a common unit perpendicular $u$ to the two short-vector spans, every nonperpendicular vector on $L$ or $L^*$ has length $>R_{\mathrm{asym}}$, so Lemma~\ref{lem:deriv-id} applied to $J_{\mathrm{asym}}$ yields a nonpositive left-hand side against the strictly positive right-hand side $d\sum_L J_{\mathrm{asym}}(v)>0$, a contradiction. For covering, scaling makes $\lambda_1(L^*)>R_{\mathrm{asym}}$ and $\dist(t,L)>R_{\mathrm{asym}}$; then $\sum_{v\in L+t}J_{\mathrm{asym}}(v)<0$, whereas every nonzero dual weight $J_{\mathrm{asym}}(w)$ is negative, so Poisson gives $\sum_{L+t}J_{\mathrm{asym}}\ge\sum_L J_{\mathrm{asym}}>0$, again a contradiction.

The signs must hold on opposite sides of the Fourier transform.
On the original side we will take a difference of dilates, so
convexity in squared radius controls the cost of further differences.
On the Fourier side the same differences act in the opposite
direction. A one-dimensional estimate for the cumulative integral
of a signed density will control their sum.

To build $g$, set
\[
 h=1+\frac{8}{m},\qquad A=1+\frac{32}{m},\qquad
 L_-(z)=\frac{(1+D(h-1+z)/3)^{-12}}{h-1+z},
\]
keep $k_0=16$, $c=16/m$, and define the unnormalized radial kernel $F_{\mathrm{cvx}}$ and $M_+$ via
\begin{equation}\label{eq:Fcvx-def}
 \MT F_{\mathrm{cvx}}(z)=W_A(z)L_-(z)L_-(1-z),\qquad
 M_+(z)=M_0(z)\Bigl(1+\frac{D(h-z)}{3}\Bigr)^{-12}.
\end{equation}

\begin{lemma}[Squared-radius convexity and self-reciprocity of $F_{\mathrm{cvx}}$]\label{lem:Fcvx}
For every $D\ge 20$, $F_{\mathrm{cvx}}=\widehat F_{\mathrm{cvx}}$, and $x\mapsto F_{\mathrm{cvx}}(\sqrt{x})$ is positive, strictly decreasing, and strictly convex on $(0,\infty)$, with
\[
 F_{\mathrm{cvx}}(0)=2 e^{n C_A(0)}(1+Dh/3)^{-12}L_-(0)/h.
\]
\end{lemma}

\begin{proof}
We verify Proposition~\ref{prop:halfline} for $M_+$ on $-2/m\le x\le h$. Here $Q-t=2(h-x)$ and $d_x=2(h-x)$ on $[1,h]$, and the power $12$ in $(1+D(h-z)/3)^{-12}$ yields integrable derivatives through order three at $x=h$. When $\Delta_x=2t$, we have $t<0.34$, $mt\ge 14$, third-derivative bound $\le 1.6/t^2$, and variance $\le 1.08 m/t$, so \eqref{eq:DE-errors} holds (\texttt{asymmetric\_proof}).

When $\Delta_x=d_x$, set $z_0=D(h-x)$ and $\rho=3+z_0$; then $t\ge 1/3$ and $u_0\le h+c<1.01$. For $r=Dy\ge 0$, write the log remainders after the quadratic term as $A_0+iB_0$ for $M_0$ and $A_1-iB_1'$ for the Gamma factor, where $A_0,B_0,A_1,B_1'\ge 0$: explicitly, $B_0=m\int_0^\infty(yv-\sin(yv))K_x(v)v^{-2}\dd v$ with $K_x(v)=\frac{v/m}{1-e^{-v/m}}e^{-tv}-\frac{e^{-(A+x)v}}{1+e^{-v}}+\frac{e^{-Qv}}{1+e^{-v}}\ge 0$. Writing $I_{\mathrm{alt}}(a)=\int_0^\infty ve^{-av}/(1+e^{-v})\dd v$ and $C_0=\int v K_x(v)\dd v$, we have $|A_0+iB_0|\le C_0 r^3/6$ and $A_0\le(C_0-2I_{\mathrm{alt}}(Q))r^3/6$. For the Gamma factor with $u=r/\rho\ge 0$, $|A_1-iB_1'|\le 4u^3=24r^3/(6\rho^3)$ by integrating $-12iu^2/(1-iu)$, while $A_1=6(u^2-\log(1+u^2))\le 2u^3=12r^3/(6\rho^3)$ because $\frac{d}{du}(u^3/3-u^2+\log(1+u^2))=u^2(u-1)^2/(1+u^2)\ge 0$. When $B_0\ge B_1'$, $|(A_0+A_1)+i(B_0-B_1')|\le|A_0+iB_0|+A_1\le(C_0+12/\rho^3)r^3/6$; when $B_0<B_1'$, $|(A_0+A_1)+i(B_0-B_1')|\le A_0+|A_1-iB_1'|\le(C_0-2I_{\mathrm{alt}}(Q)+24/\rho^3)r^3/6$. Since $Q=h+c+z_0/D\le 1.01+z_0/20$ satisfies $12 Q^2\le 12\cdot 1.01^2(1+z_0/3)^2<3(3+z_0)^2\le\rho^3$, we have $2I_{\mathrm{alt}}(Q)\ge 1/Q^2\ge 12/\rho^3$, justifying the common cap $Cr^3/6$ with
\[
 C=C_0+\frac{12}{\rho^3}\le\frac{1.001}{t^2}+0.65+\frac{12}{\rho^3}
\]
(since $I_{\mathrm{alt}}(Q)-I_{\mathrm{alt}}(A+x)\le\pi^2/6-1+0.01/4<0.65$). With $V=(\log M_+)''(x)/D^2\le 2z_0/t+0.05+12/\rho^2$ and $B_{\mathrm{mod}}=(z_0-0.03)_+/1.01^2+12/\rho^2$ (strengthened to $z_0/1.01^2$ for $z_0\ge 7$), the modulus ratio is at most $(1+B_{\mathrm{mod}}r^2/12)^{-6}$. Indeed $m d_x\ge D^2 z_0$, and $0.03D^2\ge12$,
so the same Bernoulli estimate as in Section~\ref{subsec:kernel-Fn}
applies. Checking $140$ rational boxes $[j/20,(j+1)/20]\subset[0,7]$ plus $z_0\ge 7$ in \texttt{asymmetric\_proof} certifies
\[
 \frac{C\sqrt{\pi/2}}{6\pi(9 B_{\mathrm{mod}}/12)^{3/2}}<0.16,\qquad
 \frac{C\sqrt{V}}{3\pi B_{\mathrm{mod}}^2(10/12)(8/12)}<0.32,
\]
proving Proposition~\ref{prop:halfline} for $M_+$.

Putting $\ell_0=-2/m$, the half-line argument of Section~\ref{subsec:mellin-poles} shows that the inverse of $M_+(z)/((z-\ell_0)(h-z))$ is strictly positive everywhere. Writing $F_y(y)=F_{\mathrm{cvx}}(d_0 e^y)$, the Mellin transform of $F_y''-2F_y'$ is $n^2 z(z+1/m)\MT F_{\mathrm{cvx}}(z)$, which cancels the first two Gamma factors and leaves the positive inverse convolved with the positive negative-half-line kernels of $L_-(z)$ and $\prod_{j=3}^{15}(z+j/m)^{-1}$. Thus $F_y''-2F_y'>0$, equivalent to strict convexity of $F_{\mathrm{cvx}}(\sqrt{x})$. Decay at infinity gives positivity and strict decrease; shifting past $0$ to $-1/(2m)$ yields $F_{\mathrm{cvx}}(0)$, and symmetry of $\MT F_{\mathrm{cvx}}(z)/W_{\mathrm G}(z)$ proves $\widehat F_{\mathrm{cvx}}=F_{\mathrm{cvx}}$ by Gaussian pairing as in Section~\ref{subsec:Fn-complete}.
\end{proof}

\subsection{One-dimensional reference density and shift comparison}\label{subsec:ref-density}

Define the one-dimensional real signed density $f_{\mathrm{ref}}$ and its cumulative distribution $G_{\mathrm{ref}}$ by
\[
 \FT f_{\mathrm{ref}}(t)=e^{i\chi t^3}(1-it/3)^{-12},\qquad
 G_{\mathrm{ref}}(v)=\int_{-\infty}^v f_{\mathrm{ref}}(s)\dd s.
\]

\begin{lemma}[Certified bounds and shift comparison for $f_{\mathrm{ref}},G_{\mathrm{ref}}$]\label{lem:ref-density}
The reference density satisfies
\begin{equation}\label{eq:ref-bounds}
\begin{gathered}
 \sup_{v\ge 6.4}f_{\mathrm{ref}}(v)\le 0.014,\quad
 \sup_{v\ge 9}f_{\mathrm{ref}}(v)\le 0.0045,\quad
 \sup_{v\ge 14}f_{\mathrm{ref}}(v)\le 0.001,\quad
 \sup_{v\ge 24}f_{\mathrm{ref}}(v)\le 0.0002,\\
 -0.11\le G_{\mathrm{ref}}(v)\le 1.02,\qquad
 G_{\mathrm{ref}}(v)\ge 0.98\ (v\ge 6.4),\qquad
 G_{\mathrm{ref}}(v)\le 0.11\ (v\le 0).
\end{gathered}
\end{equation}
Moreover, with the dimension-independent list of pairs $(t_j,p_j)$ given by
\[
 (9,0.010),\ (14,0.004),\ (24,0.001),\ (48,0.0008),\quad (96\cdot 2^j,\,0.00075\cdot 8^{-j})\quad(j=0,1,\ldots),
\]
whose mass and first moment satisfy $S_p=\sum_j p_j<0.017$ and $M_p=\sum_j p_j t_j=0.3044$, we have for every $v\ge 6.4$ and every $L>0$:
\begin{equation}\label{eq:ref-shift}
 \frac{G_{\mathrm{ref}}(v+L)-G_{\mathrm{ref}}(v)}{L}\le\sum_j p_j\bigl(G_{\mathrm{ref}}(v)-G_{\mathrm{ref}}(v-t_j)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $J_j=\frac{1}{\pi}\int_0^\infty t^j(1+t^2/9)^{-6}\dd t$ ($0\le j\le 8$), so $J_0=189/512$, $J_1=9/(10\pi)$, and $J_{j+2}=9(j+1)J_j/(9-j)$. Then $|f_{\mathrm{ref}}|\le J_0$, $|f_{\mathrm{ref}}''|\le J_2$, and bounding the fourth derivative of $e^{-4it}\FT f_{\mathrm{ref}}(t)$ with $r=|t|$ via $A_1=3\chi r^2+4r/3$, $A_2=6\chi r+4/3$, $A_3=6\chi+8/9$, $A_4=8/9$ gives $\|\frac{d^4}{dt^4}(e^{-4it}\FT f_{\mathrm{ref}})\|_1<2\pi\cdot 515$, whence integration by parts yields
\begin{equation}\label{eq:ref-tail}
 |f_{\mathrm{ref}}(v)|\le\frac{515}{|v-4|^4}\qquad(v\ne 4).
\end{equation}
Comparing $f_{\mathrm{ref}}$ with the $\operatorname{Gamma}(12,3)$ density gives cumulative error $\le\chi J_2<0.11$, proving $G_{\mathrm{ref}}(v)\le 0.11$ for $v\le 0$.

On $[0,48]$, evaluate the truncated periodized Fourier sum at grid points $v_i=i/40$ ($0\le i\le 1920$) using frequencies $j/35$ ($0\le j\le 385$):
\[
 P_i=\frac{1}{70\pi}\left(1+2\sum_{j=1}^{385}\Re\bigl[e^{i\chi(j/35)^3-i v_i j/35}(1-ij/105)^{-12}\bigr]\right).
\]
By \eqref{eq:ref-tail} (period $70\pi$), aliasing costs $\le 4\cdot 515/(70\pi-44)^4$, omitted frequencies cost $\le 3^{12}/(11\pi\cdot 11^{11})$, and linear interpolation costs $\le J_2/(8\cdot 40^2)$. For fixed-point arithmetic at scale $S=10^{24}$: flooring each complex product adds norm error $\le\sqrt{2}/S$; in the degree-$26$ Taylor recurrence for $e^{iz}$ ($|z|<1$), step $n$ multiplies previous error by $\le 1/n$ and adds $<1/S$, so every term has error $<2/S$ and the $26$ terms plus tail $2/27!<2/S$ cost $<60/S$; each of $9$ squarings multiplies error by $\le 2+10^{-10}$ and adds $\le\sqrt{2}/S$, giving unit-exponential error $<100\cdot 3^9/S<3\times 10^{-18}$; replacing $\pi$ by $\pi_{\mathrm{lo}}$ in $\chi(j/35)^3$ ($j\le 385$) shifts the initial phase by $<3\times 10^{-13}$, and each of $1\,920$ unit rotations adds $<10^{-17}$ (including initial amplitude rounding in the slack), so every frequency term has error $<4\times 10^{-13}$; multiplying by $2\cdot 385/(70\pi_{\mathrm{lo}})=11/\pi_{\mathrm{lo}}$ and allowing $10^{-14}$ for denominator rounding gives fixed-point error $<10^{-11}$ (\texttt{signed\_reference}). Together these give uniform density error $<0.00004$. Integrate the linear
interpolant backwards from $48$, approximating the cumulative
integral there by one. The error even with a nearest-grid-point
extension is bounded by
$515/(3\cdot44^3)+48\cdot0.00004+J_0/80<0.009$. Checking all $1\,921$ integer grid values in \texttt{signed\_reference} certifies \eqref{eq:ref-bounds} on $[0,48]$, while \eqref{eq:ref-tail} covers $v\ge 48$.

For \eqref{eq:ref-shift}, the left-hand side is bounded by $\sup_{s\ge v}f_{\mathrm{ref}}(s)$. On the right-hand side, each difference $G_{\mathrm{ref}}(v)-G_{\mathrm{ref}}(v-t_j)$ is at least $0.98-0.11=0.87$ when $t_j\ge v$, and at least $0.98-1.02=-0.04$ otherwise. On the four intervals $[6.4,9],[9,14],[14,24],[24,48]$, this gives lower bounds $>0.01449,0.00539,0.00175,0.00084$, each exceeding the certified cap in \eqref{eq:ref-bounds} (both certified in \texttt{asymmetric\_proof}). On $[48,96]$, bounding the first three differences by \eqref{eq:ref-tail} gives $\frac{515}{44^4}+0.04\cdot 0.0008+\sum_{t_j\le 24}\frac{515 p_j t_j}{(44-t_j)^4}<0.87\cdot 0.00075\cdot\frac{8}{7}$. On $[X,2X]$ with $X=96\cdot 2^i$ ($i\ge 0$), moving the common $0.04\cdot 0.00075\cdot 8^{-i}$ term to the right reduces \eqref{eq:ref-shift} via \eqref{eq:ref-tail} to
\[
 \frac{515}{(X-4)^4}+\frac{515 M_p}{(X/2-4)^4}<\Bigl(\frac{0.87}{7}-0.04\Bigr)\cdot 0.00075\cdot 8^{-i},
\]
which holds at $i=0$ (\texttt{asymmetric\_proof}) and strengthens by more than a factor of $2$ upon doubling $X$ (the right-hand side divides by $8$ while each left-hand term divides by $>16$).
\end{proof}

\subsection{Passing from \texorpdfstring{$f_{\mathrm{ref}}$}{f\_ref} to finite dimension}\label{subsec:finite-ref}

Set $M_1(z)=\Gamma(1+mz)(m/e)^{-mz}e^{n C_A(z)}$, $\mu_1=(\log M_1)'(h)$, and $B_m(t)=e^{-it\mu_1/D}M_1(h+it/D)/M_1(h)$, and define $f_m,G_m$ by $\FT f_m(t)=B_m(t)(1-it/3)^{-12}$ and $G_m(v)=\int_{-\infty}^v f_m(s)\dd s$. We claim
\begin{equation}\label{eq:fm-approx}
 \mu_1-n\kappa\le 13.5,\qquad
 \|f_m-f_{\mathrm{ref}}\|_\infty\le\frac{4.52}{D^2},\qquad
 \|G_m-G_{\mathrm{ref}}\|_\infty\le\frac{3.26}{D^2}.
\end{equation}
Indeed, $\mu_1-n\kappa=m(\psi_0(m+9)-\log m)+2m(C_A'(h)-C_1'(1))\le 9-8+32\cdot 0.39<13.5$ (using $-2C_1''\ge 1$ on $[1,h]$ and $2\log 2-1+0.001(0.999^{-2}+1/4)<0.39$). Writing $D_{h,1},K_{h,1}$ for the kernels of Section~\ref{subsec:convex-kernel} applied to $M_1$ at $h$, we have $0\le D_{h,1}(v)\le(16ve^{-v}+16ve^{-2v})/m$, $0\le K_{h,1}(v)\le(2+v/m)e^{-v}$, and $|K_{h,1}(v)-2e^{-v}/(1+e^{-v})|\le(34ve^{-v}+40ve^{-2v})/m$. Writing $\log B_m(t)=-\alpha_m(t)+i\beta_m(t)$ ($t\ge 0$) gives $0\le\alpha_m(t)\le 10t^2/D^2$ and $|\beta_m(t)-\chi t^3|\le 78t^3/(6m)+0.101 t^5/D^2$, whence $|B_m(t)-e^{i\chi t^3}|\le D^{-2}(10t^2+0.65 t^3+0.101 t^5)$. Multiplying by $(1+t^2/9)^{-6}$ and inverting (and dividing by $t$ for $G_m$) gives $10J_2+0.65J_3+0.101J_5<4.52$ and $10J_1+0.65J_2+0.101J_4<3.26$ (\texttt{asymmetric\_proof}), proving \eqref{eq:fm-approx}.

With $y=\log(r/d_0)$, $u=(ny-\mu_1)/D$, and $\mathcal N=2n M_1(h)L_-(h)$, the Mellin transform of $-r F_{\mathrm{cvx}}'(r)$ is $\frac{2M_1(z)(1+D(h-z)/3)^{-12}}{h-z}L_-(z)$ on $0<\Re z<h$. Invert the one-sided convolutions on a vertical line $\Re z=x\in(0,h)$ \emph{before} taking the boundary value at $h$: the pole-free factor $M_1(z)(1+D(h-z)/3)^{-12}$ has integrable characteristic function at $\Re z=h$, so shifting its contour to $\Re z=h$ yields the inverse $h_m(y)=\frac{n}{D}M_1(h)e^{-nhy}f_m(u)$; convolving $h_m$ with the positive right-half-line kernel $n e^{-nhy}\ind_{y\ge 0}$ of $(h-z)^{-1}$ yields $n M_1(h)e^{-nhy}G_m(u)$ without crossing the pole; and finally convolving with the positive negative-half-line measure of $L_-(z)$ (normalized by its $e^{nh\cdot}$-tilted mass $L_-(h)$) introduces a random variable $Y\ge 0$ such that
\begin{equation}\label{eq:Fcvx-deriv}
 -r F_{\mathrm{cvx}}'(r)=\mathcal N e^{-nhy}\,\E[G_m(u+Y)],\qquad
 \frac{\mathcal N}{n h F_{\mathrm{cvx}}(0)}\ge\frac{0.98\cdot 8}{\sqrt{m}}h^{mh}T^{-8}.
\end{equation}
Here $|G_m|\le 1.03$ everywhere and $G_m\ge 0.97$ for $u\ge 6.4$ by \eqref{eq:ref-bounds} and \eqref{eq:fm-approx}, while the second estimate in \eqref{eq:Fcvx-deriv} uses $L_-(0)\le m/8$, $L_-(h)/(1+Dh/3)^{-12}>0.98$, $\Gamma(1+mh)\ge\sqrt{mh}(mh/e)^{mh}$, and $2(C_A(h)-C_A(0))\ge -(h-1)\log T$,
by the same rescaling as in Section~\ref{subsec:mellin-tail}.

\subsection{The signed Fourier pair and proof of Theorem~\ref{thm:asymmetric}}\label{subsec:proof-thm5}

Fix the scalar $L=0.1$, set $\beta_{\mathrm{damp}}=D(h-1)=8/D^2$, $c_j=L p_j e^{-\beta_{\mathrm{damp}} t_j}$, and $F_s(v)=F_{\mathrm{cvx}}(e^{s/n}v)$, and define
\begin{equation}\label{eq:g-asym-def}
 g=F_{B_1}-\Bigl(1+\sum_j c_j\Bigr)F_{B_1+LD}+\sum_j c_j F_{B_1+(L+t_j)D},\qquad
 J_{\mathrm{asym}}=g+\widehat g.
\end{equation}
Since $\widehat{F_s}=e^{-s}F_{-s}$, the largest tail factor for a transformed dilate with positive
parameter $s$ is $e^{(h-1)s}$ by \eqref{eq:Fcvx-deriv} and its
integral. For $s=B_1+(L+t_j)D$, multiplication by $c_j$ cancels
the $t_j$-dependence of this exponential exactly, leaving a
summable multiple of $p_j$. The original dilates decay even faster.
Both series converge in $L^1$ by scaling, and the same tail
comparison works for logarithmic derivatives. This gives the
required $O_n(r^{-nh})$ bounds, justifying Poisson summation and Lemma~\ref{lem:deriv-id}. We have $g(0)=0$; by strict squared-radius convexity of $F_{\mathrm{cvx}}$ (Lemma~\ref{lem:Fcvx}), for every $r>0$ each later difference $(F_{B_1+LD}-F_{B_1+(L+t_j)D})/(F_{B_1}-F_{B_1+LD})$ is at most $(e^{t_j/D^2}-1)/(1-e^{-L/D^2})$, and weighting by $c_j$ gives a sum at most $M_p/(1-L/(2D^2))<0.31$, whence $g(r)\ge 0.69\{F_{B_1}(r)-F_{B_1+LD}(r)\}>0$.

For $r\ge R_{\mathrm{asym}}$, setting $v=u+Y-B_1/D-L$ inside \eqref{eq:Fcvx-deriv} gives $v\ge 6.4$ by \eqref{eq:fm-approx} and the choice of $K_D$. Dividing $-r\widehat g'(r)$ by $\mathcal N e^{-nhy}e^{(h-1)(B_1+LD)}$ yields the expectation of
\[
 e^{-\beta_{\mathrm{damp}}L}G_m(v+L)-\Bigl(1+\sum_j c_j\Bigr)G_m(v)+L\sum_j p_j G_m(v-t_j).
\]
Replacing $e^{-\beta_{\mathrm{damp}}L}$ by $1$ and $c_j$ by $L p_j$ leaves an expression bounded above by $\frac{L}{D^2}(4.52+2S_p\cdot 3.26)$ via \eqref{eq:ref-shift}--\eqref{eq:fm-approx}; restoring those factors adds at most $-\beta_{\mathrm{damp}}L\{0.97(1-\beta_{\mathrm{damp}}L/2)-1.03 M_p\}$. Together these sum to $<-0.6 L/D^2$ (\texttt{asymmetric\_proof}). Meanwhile $|r g'(r)|/(\mathcal N e^{-nhy})\le 1.03(2+2LS_p)e^{-B_1}<0.021/D^2$. Since $0.6 L-0.021>0.03$, we conclude
\begin{equation}\label{eq:Jasym-deriv}
 -r J_{\mathrm{asym}}'(r)\le -\frac{0.03}{D^2}\mathcal N e^{-nhy}\qquad(r\ge R_{\mathrm{asym}}).
\end{equation}
Integrating \eqref{eq:Jasym-deriv} to infinity gives $J_{\mathrm{asym}}(r)<0$ for $r\ge R_{\mathrm{asym}}$, verifying \eqref{eq:asym-sign} and proving the transference bound in \eqref{eq:asym-bounds}.

For smoothing and translated counts, let $\Lambda$ have minimum $R_{\mathrm{asym}}$. Then $0<\sum_\Lambda J_{\mathrm{asym}}$ implies $\sum_{\Lambda\setminus\{0\}}(-J_{\mathrm{asym}})\le J_{\mathrm{asym}}(0)=\widehat g(0)\le e^{-B_1}F_{\mathrm{cvx}}(0)$. Integrating \eqref{eq:Jasym-deriv} and using \eqref{eq:Fcvx-deriv} (with $0.03 e^{B_1}/D^2=3$) gives, for $x=X(v)\ge X(R_{\mathrm{asym}})$,
\[
 \frac{-J_{\mathrm{asym}}(v)}{J_{\mathrm{asym}}(0)}\ge\frac{8}{\sqrt{m}}h^{mh}T^{-8}e^{-mh(1+\log x)}.
\]
Maximizing $h\log x-\alpha x$ bounds $e^{-m\alpha x}/(-J_{\mathrm{asym}}(v)/J_{\mathrm{asym}}(0))\le\sqrt{m}\,T^8\alpha^{-mh}/8$; setting $\alpha=(\sqrt{m}\,T^8/(8\delta))^{1/(mh)}$ ($2mh=n+16$) proves the smoothing bound in \eqref{eq:asym-bounds}. Finally, integrating \eqref{eq:Fcvx-deriv} and \eqref{eq:Jasym-deriv} shows $F_{\mathrm{cvx}}(r)\le(1.03 D^2/0.03)(-J_{\mathrm{asym}}(r))$ for $r\ge R_{\mathrm{asym}}$, whence $\sum_\Lambda F_{\mathrm{cvx}}\le(1+1.03/3)F_{\mathrm{cvx}}(0)$, while at $R_{\mathrm{asym}}$ ($X_R=X(R_{\mathrm{asym}})=p e^{K_D/D^2}$), \eqref{eq:Fcvx-deriv} gives $F_{\mathrm{cvx}}(R_{\mathrm{asym}})/F_{\mathrm{cvx}}(0)\ge\frac{6.5}{\sqrt{m}}e^{-m(1+\log X_R)}$. Applying the translated dilation inequality \eqref{eq:translated-dilation} to $F_{\mathrm{cvx}}$ (using $(1+1.03/3)/6.5<0.21$) yields \eqref{eq:asym-count}, completing Theorem~\ref{thm:asymmetric}.

%======================================================================
\section{Numerical Bounds, Prior Work, and Verification Scope}\label{sec:numerics}
%======================================================================

\subsection{Unified numerical bounds from dimension \texorpdfstring{$500$}{500} to \texorpdfstring{$10^{15}$}{10\textasciicircum 15}}\label{subsec:table}

Table~\ref{tab:unified} uses \eqref{eq:mellin-explicit} and
\eqref{eq:mellin-smooth} below $16\,000$, Theorem~\ref{thm:asymmetric}
up to $2\cdot10^7-1$, and Theorem~\ref{thm:main} with
Corollary~\ref{cor:geometric}(b) thereafter. The bounds apply in
both parities. Since $K_D/D^2$ decreases for $D\ge20$, the bound
$T_n^{\mathrm{full}}\le0.1032583410$ holds for all $n\ge16\,384$.
The change at $2\cdot10^7$ marks the first dimension in which our
contour estimates give a strict saving over $1/\pi^2$.
The table gives no lower bound on the dimension at which the true
supremum falls below this value.

\begin{table}[ht]
\centering
\caption{Certified upper bounds (rounded upward at the tenth decimal place) on $\mu(L)\lambda_1(L^*)/n$, $T_n^{\mathrm{full}}$, and $\eta_{0.1}(L)\lambda_1(L^*)/\sqrt{n}$ with $\lambda_1^*=\lambda_1(L^*)$.}\label{tab:unified}
\begin{tabular}{@{}rrrr@{}}
\toprule
Dimension $n$ & Covering $\mu\lambda_1^*/n$ & All pairs $T_n^{\mathrm{full}}$ & Smoothing $\eta_{0.1}\lambda_1^*/\sqrt{n}$ \\
\midrule
$500$ & $0.1393024758$ & $0.1567510111$ & $0.3733466365$ \\
$1{,}024$ & $0.1252645500$ & $0.1354416196$ & $0.3545693384$ \\
$4{,}096$ & $0.1124756082$ & $0.1164825703$ & $0.3364485771$ \\
$16{,}000$ & $0.1032917581$ & $0.1032917581$ & $0.3215575398$ \\
$16{,}384$ & $0.1032583410$ & $0.1032583410$ & $0.3215018376$ \\
$65{,}536$ & $0.1020443193$ & $0.1020443193$ & $0.3194877944$ \\
$1{,}000{,}000$ & $0.1014312293$ & $0.1014312293$ & $0.3184860098$ \\
$10{,}000{,}000$ & $0.1013442850$ & $0.1013442850$ & $0.3183465392$ \\
$19{,}999{,}999$ & $0.1013356659$ & $0.1013356659$ & $0.3183328233$ \\
\midrule
$20{,}000{,}000$ & $0.1013100428$ & $0.1013100428$ & $0.3182801684$ \\
$26{,}000{,}000$ & $0.1012989020$ & $0.1012989020$ & $0.3182626591$ \\
$40{,}000{,}000$ & $0.1012734372$ & $0.1012734372$ & $0.3182226439$ \\
$100{,}000{,}000$ & $0.1012463809$ & $0.1012463809$ & $0.3181801217$ \\
$300{,}000{,}000$ & $0.1012304654$ & $0.1012304654$ & $0.3181551076$ \\
$1{,}000{,}000{,}000$ & $0.1012209161$ & $0.1012209161$ & $0.3181400994$ \\
$3{,}000{,}000{,}000$ & $0.1012161414$ & $0.1012161414$ & $0.3181325954$ \\
$10^{12}$ & $0.1012161414$ & $0.1012161414$ & $0.3181325951$ \\
$10^{15}-1$ & $0.1012161414$ & $0.1012161414$ & $0.3181325951$ \\
$10^{15}$ & $0.1012161414$ & $0.1012161414$ & $0.3181325951$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to prior work}\label{subsec:prior}

\paragraph{Transference and counting.}
The dilation estimate \eqref{eq:translated-dilation} belongs to
the general tail method of Miller and Stephens-Davidowitz
\cite[Thms.~2.3 and 2.16]{MSD19}. For covering alone the coefficient
in~\cite{ASD19} is $G/(2\pi\sqrt e)$, with $G$ an asymptotic
centered count base. The estimate $G\le2^{0.401}$ arising from
\cite{KL78} gives $0.1275$ after rounding. Kominers~\cite[Thm.~1]{K26a}
bounds shortest contacts, and Hhan, Kim, Kim and Laarhoven
\cite[Thm.~A.1]{HKKL26} obtain $G\le\sqrt{2e/\pi}$ uniformly in the
radius. The latter implies $1/(\pi\sqrt{2\pi})$ by the same
comparison, and $1/\pi$ for fixed-error smoothing by Gaussian
integration. Kominers~\cite[Thms.~1 and 3]{K26b} also gives a tradeoff
between many contacts and the density of a section.

At $n=16\,384$ the positive kernel of~\cite{WP26} gives $0.10341463$
for covering and the endpoint pair. With \eqref{eq:deriv-id}, the
signed pair in Section~\ref{sec:asymmetric} treats all indices.
The strip profile and partial Poisson summation come from~\cite{PW26}.
The reflected saddle estimate permits a supremum over translates
before combining the two inequalities, a step also needed for the
negative constant in the phase test.

\paragraph{The two Airy problems.}
For the exterior Fourier sign radii and the Cohn--Elkies radius,
Lewis~\cite[Cor.~5.9]{L26} obtains
$r(n)^2/2=n/(2\pi^2)+A m^{1/3}+O(1)$ with $\pi^2 A=-\beta a_1$.
The quadrature and the equality case at the first node are already
present in~\cite[Thms.~A.11 and A.21]{L26}. In the present moment
problem, the strip estimate puts the law of the log radius in that
growth class. The extra factor $y-y_1$ in the first-moment test
leads to a square of the Airy quotient in \eqref{eq:law}. The
upper construction realizes the same limiting mean under simultaneous
positivity, radial monotonicity and Fourier invariance. This describes
asymptotic minimization of $\mathcal D_n$, without a claim about
attainment in any fixed dimension or a corresponding lattice lower bound.

\paragraph{Packing density.}
The linear-programming density bound of Cohn and Elkies
\cite[Thm.~3.1]{CE03} has limiting $n$th root $\sqrt{e/(2\pi)}$
by~\cite[Ch.~1, Thm.~1.1]{TenAdv26}. Zubrilina~\cite[Thm.~1]{Z26}
and Tanaka~\cite[Thms.~1.1 and 1.2]{T26} obtain strict asymptotic
improvements for unrestricted packings. The latter argument builds
on~\cite{PW26}. Since $\Delta_{\mathrm{lat},n}^{2/n}
=V_n^{2/n}\gamma_n/4$ for the optimal lattice packing density and
$nV_n^{2/n}\to2\pi e$, either strict result implies
$\limsup\gamma_n/n<1/\pi^2$. Our use of the lattice structure gives
the explicit finite-dimensional margins in Table~\ref{tab:main-rows}
and the bounds for translates and complementary minima.

\subsection{Scope of verification}\label{subsec:verification}

\paragraph{Analytic proofs and numerical bounds.}
The script \texttt{verify.py} uses rational arithmetic for the
horizontal segments, reflected saddle bounds, \eqref{eq:phase-cost},
Mellin parameter boxes, Fourier grid and rounding in
Tables~\ref{tab:main-rows} and~\ref{tab:unified}. Interpolation,
extension to larger dimensions and integral estimates are proved
above. High-precision evaluations are diagnostic.

\paragraph{Formalized statements.}
The separate Lean~4 development proves the bounds of
Theorem~\ref{thm:main}, including the simultaneous witness in
\eqref{eq:thm1-phase}, the ceilings and savings in Table~\ref{tab:main-rows},
the bounds of Corollary~\ref{cor:geometric}, and the conclusions
of Theorems~\ref{thm:allrank}--\ref{thm:asymmetric}, including both
limits in Theorem~\ref{thm:airy}. These are closed propositions with
the stated mathematical hypotheses. The formal statements use
pointwise bounds in place of some suprema. The intermediate
comparisons of the Rankin products with powers of $n\bar q/(2\pi)$,
the comparisons of the smoothing curves themselves and the ordering
of the two numerical Hermite ceilings are elementary deductions here.
The formalization does not assert every intermediate step of the
printed proofs or the whole of Table~\ref{tab:unified}.
Theorems~\ref{thm:third} and~\ref{thm:law} are proved analytically
and are outside the formalization.

\subsection*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.


\begin{thebibliography}{20}
\small\raggedright
\setlength{\itemsep}{3pt}

\bibitem{ASD19}
D.~Aggarwal and N.~Stephens-Davidowitz,
\emph{An improved constant in Banaszczyk's transference theorem},
preprint (2019), \href{https://arxiv.org/abs/1907.09020}{arXiv:1907.09020}.

\bibitem{B93}
W.~Banaszczyk,
\emph{New bounds in some transference theorems in the geometry of numbers},
Math. Ann. \textbf{296}(1) (1993), 625--635.
\href{https://doi.org/10.1007/BF01445125}{doi:10.1007/BF01445125}.

\bibitem{CE03}
H.~Cohn and N.~Elkies,
\emph{New upper bounds on sphere packings I},
Ann. of Math. (2) \textbf{157}(2) (2003), 689--714.
\href{https://doi.org/10.4007/annals.2003.157.689}{doi:10.4007/annals.2003.157.689}.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
\emph{Airy and Related Functions}, Chapter~9,
\href{https://dlmf.nist.gov/9.2}{\S9.2},
\href{https://dlmf.nist.gov/9.7}{\S9.7} and
\href{https://dlmf.nist.gov/9.9}{\S9.9}.

\bibitem{HKKL26}
M.~Hhan, J.~Kim, S.~Kim and T.~Laarhoven,
\emph{Superlattice methods for the shortest vector problem and discrete Gaussian sampling},
Cryptology ePrint Archive, \href{https://eprint.iacr.org/2026/2761}{Paper 2026/2761},
Appendix~A.

\bibitem{KL78}
G.~A.~Kabatiansky and V.~I.~Levenshtein,
\emph{On bounds for packings on a sphere and in space},
Problemy Peredachi Informatsii \textbf{14}(1) (1978), 3--25.
\href{https://www.mathnet.ru/eng/ppi1518}{Math-Net.Ru: ppi1518}.

\bibitem{K26a}
S.~D.~Kominers,
\emph{A Fourier consequence for lattice kissing numbers and average contacts},
preprint (2026), \href{https://hexagonmath.org/2610.00021}{hexagonmath.org/2610.00021}.

\bibitem{K26b}
S.~D.~Kominers,
\emph{Lattice kissing numbers and lattice packing density},
preprint (2026), \href{https://hexagonmath.org/2612.01474}{hexagonmath.org/2612.01474}.

\bibitem{LL09}
E.~Levin and D.~S.~Lubinsky,
\emph{On the Airy reproducing kernel, sampling series, and quadrature formula},
Integral Equations Operator Theory \textbf{63}(3) (2009), 427--438.
\href{https://doi.org/10.1007/s00020-009-1666-1}{doi:10.1007/s00020-009-1666-1}.

\bibitem{L26}
A.~Lewis,
\emph{Soft-edge extremal theory for Fourier sign uncertainty and the Cohn--Elkies bound},
preprint (2026), \href{https://hexagonmath.org/2612.00838}{hexagonmath.org/2612.00838}.

\bibitem{MR07}
D.~Micciancio and O.~Regev,
\emph{Worst-case to average-case reductions based on Gaussian measures},
SIAM J. Comput. \textbf{37}(1) (2007), 267--302.
\href{https://doi.org/10.1137/S0097539705447360}{doi:10.1137/S0097539705447360}.

\bibitem{MSD19}
S.~D.~Miller and N.~Stephens-Davidowitz,
\emph{Kissing numbers and transference theorems from generalized tail bounds},
SIAM J. Discrete Math. \textbf{33}(3) (2019), 1313--1325.
\href{https://doi.org/10.1137/18M1210186}{doi:10.1137/18M1210186}.

\bibitem{TenAdv26}
\emph{Exponential growth rate of the Cohn--Elkies sphere packing linear program},
Chapter~1 of \emph{Ten Advances in Mathematics and Theoretical Computer Science},
research report (2026), \href{https://doi.org/10.5281/zenodo.21865783}{doi:10.5281/zenodo.21865783}.

\bibitem{PW26}
Q.~Peng and P.~Wu,
\emph{Sphere packing and a strict asymptotic bound for the Hermite constant},
Zenodo preprint (2026),
\href{https://doi.org/10.5281/zenodo.25408059}{doi:10.5281/zenodo.25408059}.

\bibitem{R53}
R.~A.~Rankin,
\emph{On positive definite quadratic forms},
J. London Math. Soc. \textbf{28}(3) (1953), 309--314.
\href{https://doi.org/10.1112/jlms/s1-28.3.309}{doi:10.1112/jlms/s1-28.3.309}.

\bibitem{T26}
T.~Tanaka,
\emph{A strict asymptotic upper bound for unrestricted sphere packing},
preprint (2026), \href{https://hexagonmath.org/2612.05232}{hexagonmath.org/2612.05232}.

\bibitem{WP26}
P.~Wu and Q.~Peng,
\emph{A self-reciprocal Mellin--Fourier kernel for lattice transference and Gaussian smoothing},
Zenodo preprint (2026),
\href{https://doi.org/10.5281/zenodo.25529664}{doi:10.5281/zenodo.25529664}.

\bibitem{Z26}
N.~Zubrilina,
\emph{Beyond Cohn--Elkies},
preprint (2026), \href{https://arxiv.org/abs/2612.31342}{arXiv:2612.31342}.

\end{thebibliography}
\end{document}